\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,booktabs,mathrsfs}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\usepackage{tikz}
\hypersetup{pdftitle={Analytic test spaces and the derived Haydys-Witten quotient},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{cor}[prop]{Corollary}
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[prop]{Definition}
\newtheorem{example}[prop]{Example}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathbb H}
\newcommand{\OO}{\mathcal O}
\newcommand{\bp}{\bar\partial}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\Map}{\operatorname{Map}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\colim}{\operatorname*{colim}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\su}{\mathfrak{su}}
\newcommand{\Sol}{\mathbf{Sol}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\hofib}{\operatorname{hofib}}
\title{Analytic test spaces and the derived\\Haydys--Witten quotient}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We evaluate the Haydys--Witten equations and the unitary gauge action directly on derived real analytic test spaces. On the mapping torus of a holomorphic isometry of a polarized projective surface, we fix the determinant and consider irreducible solutions. Under a hypothesis on the action of a diagonalizable group, the resulting quotient is equivalent to the stable real analytic realization of an equivariant shifted cotangent stack. The equivalence preserves the real part of the Liouville form and its closed differential. We compare differential graded and simplicial analytic tests and prove that the quotient is Postnikov continuous if and only if every irreducible solution is infinitesimally rigid. On the completed quotient we construct a symplectic comparison with a local classical Batalin--Vilkovisky theory and prove a time support obstruction for comparisons fixing all degree-zero field variations modulo gauge. For finite-order return with projective fixed locus we express the degree in the symbol orientation as a trace with normalized monodromy. In a rank-two example on an Enriques surface the degree is eight. Monodromy acts by minus the identity on both ordinary and compactly supported hypercohomology. On the perverse sheaf itself the difference from this scalar is square-zero, with image of rank one at each of eight triple points. We compute the monodromy filtration and the endomorphism algebra of the sheaf.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

A derived solution of the Haydys--Witten equations consists of a field and a path from its residual to zero. Unitary gauges act on both. On the mapping torus of a holomorphic isometry we ask whether evaluating these data on analytic parameter spaces recovers the moduli of holomorphic pairs with transport, together with its shifted symplectic form.

The construction in \cite[Theorems C--E]{I} starts with finite charts and nilpotent coefficients and ends with a limit over truncations of the parameter space. Here we evaluate the section and gauge action on the parameter space itself. Theorem~\ref{thm:tests} compares two models of analytic parameters. Under~\eqref{eq:action}, Theorem~\ref{thm:kh} identifies the direct quotient with the stable real analytic realization of an equivariant shifted cotangent stack. Bounded charts determine maps out of this quotient. Recovering its values from the tower of truncations is a different question. Theorem~\ref{thm:post} shows that a single nonzero infinitesimal deformation obstructs such recovery on the full test site.

The same shifted cotangent description gives a phase rotation of the field. Theorem~\ref{thm:bv} compares its effect on the five-dimensional equations and on the variational system. Following the orientation around this circle relates the degree to monodromy in Theorem~\ref{thm:transport}. In Theorem~\ref{thm:enriques} normalized monodromy acts by minus the identity on hypercohomology, yet its action on the sheaf of vanishing cycles detects each triple point of the pair space. The \hyperlink{stack-guide}{list of notation} links the constructions to their definitions.

\subsection{The analytic tests}

Write $k=\R$ or $\C$. Analytic means real analytic or holomorphic, respectively. A coordinate open is an open subset of $k^d$ for some $d\geq0$. Spaces used as bases are topological spaces. Mapping spaces $\Map(-,-)$ and limits, colimits and fibres in derived categories are homotopical. Write $\times^h$ for a homotopy pullback when the chosen fibre matters. A hypersheaf is a sheaf of spaces satisfying descent for hypercovers, and $(-)^\#$ denotes hypersheafification. A stack on a test site is a contravariant hypersheaf for covers by open restrictions. We use $\hofib_y(g)=X\times_Y^h\{y\}$ for $g:X\to Y$. We fix sufficiently large universes throughout.

We grade complexes cohomologically. For $j\in\Z$ we use $C[j]^a=C^{a+j}$, with differential $(-1)^j d_C$. For homogeneous $a,b$ the tensor differential is $d(a\otimes b)=da\otimes b+(-1)^{|a|}a\otimes db$. We use Koszul signs throughout. In particular $ab=(-1)^{|a||b|}ba$ in a commutative differential graded (dg) algebra. A connective complex has no positive cohomology. On a base space $H^i(A)$ denotes the cohomology sheaf of a complex $A$. Write $R\Gamma$ for derived sections of complexes and $\Gamma$ for sections in sheaves of spaces. We use $(-)^\vee$ for the derived dual over the coefficient algebra. A complex is perfect if locally it is represented by a bounded complex of finite rank vector bundles.

\begin{definition}\label{def:dg}
A dg test is a pair $(Z,A)$ with $A$ a sheaf of nonpositive commutative dg $k$-algebras. Each stalk has a dg residue map $\varepsilon_z:A_z\to k$, with $A_z^0$ local and maximal ideal $\ker(\varepsilon_z^0)$. The value $\bar a(z)=\varepsilon_z(a_z)$ of $a\in A^0(V)$ is continuous on $V$. For every $a\in A^0(V)^d$ with $\bar a(V)\subset U\subset k^d$, $U$ open, there is a substitution homomorphism of $k$-algebras
\[
 \OO_{\rm an}(U)\longrightarrow A^0(V),\quad
 F\longmapsto F(a),\qquad x_i(a)=a_i,\qquad
 \overline{F(a)}=F\circ\bar a .
\]
Here $\OO_{\rm an}(U)$ consists of analytic scalar functions and $x_i$ are the coordinates. For analytic $G:U\to U'$ we apply substitution coordinatewise. We require $(H\circ G)(a)=H(G(a))$ for $H\in\OO_{\rm an}(U')$ and $F(a)|_W=F(a|_W)$ for $F\in\OO_{\rm an}(U)$ and $W\subset V$ open, with the same rule for restriction of the domain of $F$ around the image. An arrow over a continuous $u:Z'\to Z$ is given by a dg $k$-algebra map $u^{-1}A\to A'$ preserving substitutions and residues. Write $\mathsf D_k$ for the $\infty$-localization at arrows over homeomorphisms which are quasi-isomorphisms at every stalk.
\end{definition}

\begin{definition}\label{def:str}
Let $C_Z(U)$ be the discrete sheaf $V\mapsto C^0(V,U)$. An analytic structure $\OO$ on $Z$ is a finite-product-preserving functor from coordinate opens with analytic maps to hypersheaves on $Z$, equipped with a natural map to $C_Z$ such that
\begin{equation}\label{eq:open}
 \OO(U')\simeq\OO(U)\times_{C_Z(U)}C_Z(U')
                       \quad (U'\subset U\text{ open}).
\end{equation}
Write $\mathsf T_k$ for the category of tests $(Z,\OO)$ with these structures. The space of arrows over a continuous $u:Z'\to Z$ consists of natural transformations $\OO\to u_*\OO'$ over the map $C_Z\to u_*C_{Z'}$ given by precomposition with $u$. All these mapping spaces are taken in the $\infty$-categorical sense.
\end{definition}

For $n\geq0$ let $A_{\langle n\rangle}=\tau_{\ge -n}A$ be the quotient by the differential ideal generated in degrees below $-n$. Its term in degree $-n$ is $A^{-n}/d_A A^{-n-1}$. For $T=(Z,\OO)$ let $T_{\le n}=(Z,\tau_{\le n}\OO)$, with truncation of each value as a sheaf of spaces. A test is bounded if equivalent to one of its finite truncations.

A space is sober if every completely prime filter of opens is the neighbourhood filter of a unique point. For structured topoi we use local maps of structures, meaning that the naturality squares for open embeddings are pullbacks after inverse image.

\bookmark[level=3,dest=mainthm.1]{Theorem A}
\begin{mainthm}\label{thm:tests}
For $k=\R,\C$ there is an equivalence of sites
\[
 \Phi_k:\mathsf D_k\xrightarrow{\ \sim\ }\mathsf T_k,\qquad
 \Phi_k(Z,A_{\langle n\rangle})\simeq\Phi_k(Z,A)_{\le n}.
\]
It is over topological spaces and is compatible with open restrictions. The homotopy sheaves of the coordinate line based at zero are $H^{-i}(A)$ in degrees $i\geq0$. The equivalence is given by a simplicial analytic resolution with inverse normalized chains and shuffle product. Over sober spaces $\mathsf T_k$ identifies with the full subcategory of analytic structured topoi on hypercomplete sheaves on these spaces, for the pregeometry with open embeddings and open covers.
\end{mainthm}

Sections~\ref{sec:structures} and~\ref{sec:cells} prove Theorem~\ref{thm:tests}. We write $\Phi_k(A)$ for the coefficient structure on a fixed $Z$, so a coefficient map $A\to A'$ induces $\Phi_k(A)\to\Phi_k(A')$ and the corresponding arrow of tests goes in the opposite direction. The values of the structure determine the continuous residues by testing membership in all open subobjects. We keep actual continuous base maps when the base need not be sober.

Taroyan proves a normalization equivalence for Fermat theories in characteristic zero \cite[Theorem 3.21, see also Theorem 5.4]{Tar}. For complex algebras with entire functional calculus see Pridham \cite[Proposition 2.13]{Pri}. Here substitution by a germ is defined only on tuples whose prescribed values lie in its domain. We use one sort for each continuous value on each open of the base and treat changes of base before inverting stalkwise equivalences. A calculation on free cells compares the exterior differential in every weight at the same time as the functions. Section~\ref{sec:forms} identifies the resulting one-forms by their cotangent property. For the distinction between a real analytic pregeometry and the locally finitely presented spaces built from its geometric envelope see \cite[Definitions 4.1.7.1--2 and Remark 4.1.7.4]{Ste}. We do not assume coherence of the structure sheaf of an arbitrary real analytic zero set.

\subsection{The equation and its quotient}\label{sec:equation}

Let $S$ be a connected smooth complex projective surface. Fix a K\"ahler form $\omega$ in an ample integral class, an algebraic automorphism $f$ with $f^*\omega=\omega$ and a real number $L>0$. Use the complex orientation, $\vol_S=\omega^2/2$, $\Lambda_\omega=(\omega\wedge -)^*$ and $K_S=\bigwedge^2\Omega_S^1$. The differential of $f$ identifies $f^*K_S$ with $K_S$. For an integer $r\ge2$ fix a Hermitian holomorphic line $D$ on $S$ with Chern curvature satisfying $\Lambda_\omega F_D=0$, and a unitary holomorphic lift $\delta:D\to f^*D$. In formulas for coefficient complexes we also write $\delta$ for the internal differential, always with a complex as its domain.

Give the mapping torus
\[
 M_f=S\times[0,L]/\big((p,L)\sim(f(p),0)\big)
\]
its locally product metric. Glue $D$ by $\delta$ to obtain $D_f$ with its stationary connection $A_{D_f}$. Use Hermitian bundles $\mathcal E$ of rank $r$ on $M_f$ with a unitary identification $\det\mathcal E\simeq D_f$. Write $\su(\mathcal E)$ for the trace-free skew-Hermitian endomorphisms and $\mathrm{SU}(\mathcal E)$ for determinant-one unitary automorphisms. The subscript $h$ denotes the kernel of $\iota_{\partial_t}$ on forms. For spatial two-forms let $\beta^+=(\beta+*_S\beta)/2$, with $*_S$ the Hodge star for the given metric and orientation. We use $H^j$ on fields for the $L^2$ Sobolev space of order $j$ defined using a smooth reference connection. For an integer $\ell\ge4$ define the Sobolev manifolds and group
\[
\begin{aligned}
 \mathcal C_\ell&=\{A\text{ unitary of class }H^\ell:\det A=A_{D_f}\}
          \times H^\ell\Omega^{2,+}_h(M_f,\su(\mathcal E)),\\
 \mathcal F_{\ell-1}&=H^{\ell-1}(\Omega_h^1\oplus\Omega^{2,+}_h)(M_f,\su(\mathcal E)),\\
 \mathcal G_{\ell+1}&=H^{\ell+1}(M_f,\mathrm{SU}(\mathcal E)).
\end{aligned}
\]
This order puts products and the change of gauge in the Sobolev algebra range in dimension five. In a cut write $\nabla_A=\nabla_{A_S}+\dd t\,(\partial_t+c)$ for its spatial and time components. Thus $\nabla_{A,t}B=\partial_tB+[c,B]$. Write $F_A=\nabla_A^2$ and let $d_{A_S}^*$ be the spatial $L^2$ adjoint of the covariant exterior derivative. In a spatial orthonormal frame set
$Q(B)_{ij}=\tfrac14\sum_{a=1}^4[B_{ia},B_{ja}]$.
Use the Haydys--Witten section $s:\mathcal C_\ell\to\mathcal F_{\ell-1}$ in the normalization of \cite[(5.28)--(5.29), (5.36)]{W}, cf.~\cite[(37) in the preprint]{Hay},
\begin{equation}\label{eq:hw}
 s(A,B)=\big(\iota_{\partial_t}F_A-d_{A_S}^* B,\,
      \nabla_{A,t}B-2(F_{A_S}^+-Q(B))\big).
\end{equation}
Its outputs are trace free because $F_D$ is anti-self-dual. The coefficient metric is $-\tr(\xi\zeta)$, and the squared norm of a spatial variation $(a,b)$ is $\int_S(|a|^2+|b|^2/2)\vol_S$. We integrate this metric in time and use the ordinary metric for the time component. Gauges act on the right by $(\nabla_A,B)\cdot g=(g^{-1}\nabla_Ag,g^{-1}Bg)$. An arrow $q:v\to w$ satisfies $w\cdot q=v$ and acts on the underlying bundle by $q$. For witnesses we use the same convention, $\eta_v=q^{-1}\eta_w q$. Thus scalar arrows act on the bundle by the given scalar. A smooth solution is irreducible if the stabilizer is $\mu_r\id$, $\mu_r=\{\zeta\in\C:\zeta^r=1\}$.

Given a real structure and an analytic Banach manifold $M$, set
\begin{equation}\label{eq:plots}
 E_{\OO}(M)=\colim_{(U\overset{p}{\longrightarrow}M)}\OO(U)
\end{equation}
in hypersheaves on $Z$. The parameters $U$ are finite-dimensional real coordinate opens, $p$ is analytic and an arrow to $p'$ is an analytic $a$ with $p=p'a$. Writing $E=E_{\OO}$, define
\begin{equation}\label{eq:direct}
 \mathcal Q(\OO)=
  \left[\big(E(\mathcal C_\ell)\times^h_{E(\mathcal F_{\ell-1})}\{0\}\big)^{\rm irr}
                              /E(\mathcal G_{\ell+1})\right].
\end{equation}
The map to the output is induced by $s$. A point of the homotopy fibre includes a path from the residual to zero. For a right action on $X$ by a group object $J$, the brackets denote the geometric realization
\[
 [X/J]=\left|[q]\longmapsto X\times J^q\right|
\]
in hypersheaves, with faces given by the action, multiplication and omission of the last factor. The arrow convention above labels a step $v\to v\cdot g$ by $g^{-1}$. We require every residue orbit to contain a smooth irreducible solution and take the coproduct over bundle types in hypersheaves. The stack value $\mathcal Q(T)$ is $\Gamma(Z,\mathcal Q(\OO))$. Throughout, writing a functor on $\OO$ alone refers to its hypersheaf on $Z$. In the smooth setting see \cite[Theorems 1.0.2--3]{SteEll} for elliptic representability and \cite[Example 1.0.8]{SteEll} for a discussion of gauge slices. Here the specific local operation we need is cancellation of an invertible row of the analytic section.

\subsection{The comparison and its two extensions}\label{sec:twocomp}

For the comparison with algebraic geometry impose the following action hypothesis throughout. A complex diagonalizable algebraic group $G$ of finite type acts on $S$ with a linearized ample line bundle and a linearization of $D$. In its maximal compact group $G_c$ there is an element $a_0$ such that
\begin{equation}\label{eq:action}
 \overline{\Z a_0}=G_c,\qquad
 (a_0|_S,T^D_{a_0})=(f,\delta).
\end{equation}
Here we use additive group notation and transport $T_g:E\to g^*E$ with $T_{g+g'}=g^*T_{g'}\circ T_g$. Write $G^0$ for the identity component and $d=|G/G^0|$. Choose $w\in G^0$ with $rdw=da_0$ and put $e=a_0-rw$. The group and distinguished lift used in \cite[Theorem B]{I} are
\[
 H=G^0\times\Z/(rd),\qquad
  H\longrightarrow G,\quad(g,j)\longmapsto rg+je,\qquad b=(w,1).
\]
Since $de=0$ this map is well defined and $b$ maps to $a_0$. Use the induced action on $S,D$. The cover allows the scalar ambiguity of determinant-preserving lifts. The hypotheses include both finite return and a dense rotation of a torus.

Write $\mathrm{Bun}^H_j(S)$ for the derived stack of $H$-linearized rank $j$ vector bundles, with trivial $H$-action on test bases. Set
\begin{equation}\label{eq:Y}
 \mathbf B=\hofib_D\big(\det:\mathrm{Bun}^H_r(S)\to\mathrm{Bun}^H_1(S)\big),
 \qquad \mathbf Y=T^*[-1]\mathbf B.
\end{equation}
The fibre includes an identification $\alpha:\det E\simeq D$. Let $\mathbb L$ denote the cotangent complex representing derivations and $\mathbb T=\mathbb L^\vee$ the tangent complex. For a derived affine $V$ and $x\in\mathbf B(V)$ our convention is
\[
 \hofib_x\big(T^*[n]\mathbf B(V)\to\mathbf B(V)\big)
 =\Map_{\OO_V}\big(\OO_V,x^*\mathbb L_{\mathbf B}[n]\big).
\] For $n=-1$, Proposition~3.2 of~\cite{I} identifies the fibre with the derived equivariant fields $\Phi:E\to E\otimes K_S$ with $\tr\Phi=0$. The identification uses the Serre trace given by Dolbeault integration. The degree $-1$ Liouville form is $\lambda_{\mathbf Y}(v)=\xi(d\pi(v))$ at $(x,\xi)$ for the projection $\pi$ to $\mathbf B$. Its closed exterior derivative is the canonical shifted symplectic form \cite[Theorem 2.2]{Cal}.

For torsion-free sheaves $A$ of positive rank write $\mu(A)=\int_S c_1(A)\wedge\omega/\operatorname{rk}A$. At a complex point let $T_b:E\to f^*E$ be the transport at $b$. Stability means
\[
 \left.
 \begin{gathered}
  A\subset E,\quad 0<\operatorname{rk}A<r,\quad E/A\text{ torsion-free},\\
  \Phi(A)\subset A\otimes K_S,\qquad T_b(A)=f^*A
 \end{gathered}\ \right\}
 \quad\Longrightarrow\quad \mu(A)<\mu(E)=0
\]
for every coherent $A$. Write $s$ as a superscript for the condition of stability at each residue. On a real structure $\OO$ let $\OO_{\C}(U)=\OO(U_{\R})$ for complex $U$, with $U_{\R}$ obtained by separating the real and imaginary coordinates. On an open $V\subset Z$ write $R_V=\OO_{\C}(\C)(V)$ for the connective $\C$-algebra obtained by restricting its operations to polynomials. A point of $\mathbf Y(\Spec R_V)$ restricts at each $z\in V$ along the residue $R_V\to\C$. Define
\begin{equation}\label{eq:Ydir}
 Y_{\rm dir}(\OO)=\left[V\longmapsto\mathbf Y(\Spec R_V)^s\right]^\# .
\end{equation}
The expression $Y_{\rm dir}(T)$ denotes its sections on $Z$. To evaluate an algebraic form on this realization we apply the form to each affine point and impose the analytic relations
$\dd F(x)=\sum_i(\partial_iF)(x)\,\dd x_i$
on a free resolution. Denote the result for the Liouville form by $\lambda_{\mathbf Y}^{\an}$. We use the closed lifts of Section~\ref{sec:forms}. Before completion, a cochain representing a closed two-form of degree $-1$ in a finite range of weights has components $x_i$ of form degree $2+i$ and internal degree $-1-i$, with
\[
 (-1)^{2+i}\delta x_i+\dd x_{i-1}=0,\qquad x_{-1}=0 .
\]
We complete each finite complex in cohomological degree before passing to the limit in weight, as in~\eqref{eq:completed}. The exterior derivative of a one-form $\lambda$ carries the lift $(\dd\lambda,0,\ldots)$. Symplecticity means that $x_0$ induces an equivalence $\mathbb T\to\mathbb L[-1]$ on the perfect cotangent charts.

\bookmark[level=3,dest=mainthm.2]{Theorem B}
\begin{mainthm}\label{thm:kh}
For the data above satisfying \eqref{eq:action}, on the whole site $\mathsf T_{\R}$ there is a natural equivalence
\[
 \gamma:\mathcal Q\xrightarrow{\ \sim\ }Y_{\rm dir}.
\]
On ordinary points, cutting in temporal gauge gives the holomorphic structure $\bp_{A_S(0)}$, the field $B(0)^{2,0}/\sqrt2$ and the end identification. The equivalence preserves central arrows. The stationary degree $-1$ one-form of \cite[Theorem E]{I} on bounded tests extends to a one-form $\lambda_5$ on $\mathcal Q$, with compatible identifications
\[
 \lambda_5\simeq\gamma^*\operatorname{Re}\lambda_{\mathbf Y}^{\an},
 \qquad
 \omega_5:=\dd\lambda_5\simeq
       \gamma^*\operatorname{Re}(\dd\lambda_{\mathbf Y}^{\an})
\]
of primitives and of closed $(-1)$-shifted symplectic forms. Relative to the given comparisons on bounded tests the space of extensions is contractible.
\end{mainthm}

For any contravariant test functor $F$ write $F^{\mathrm P}(T)=\lim_{n\geq0}F(T_{\le n})$ and let $\eta_F:F\to F^{\mathrm P}$ be restriction along $T_{\le n}\to T$. On a bounded test this tower is eventually constant. Write $\Sol_I$ and $Y_I$ for the solution functor and the stable algebraic realization of \cite[Theorem C]{I}, respectively. Thus $\Sol_I$ uses closed simplices of fields with a witness for the equation on nilpotent charts, then the nilpotent quotient tower, extension from finite charts on bounded tests and the good truncation tower. The functor $Y_I$ uses termwise sections on each good truncation, with hypersheafification before taking the tower limit.

At an ordinary irreducible solution $x$, write $\mathcal D_x$ for the infinitesimal gauge action and $P_x=\dd s_x$ for the linearization. The space of infinitesimal deformations and its real dimension are
\[
 V_x=H^0(\mathbb T_{\mathcal Q,x})
     =\ker P_x/\operatorname{im}\mathcal D_x,\qquad
 d_x=\dim_{\R}V_x .
\]
In particular, the condition $d_x=0$ tests deformations over the dual numbers. For example, the equation $t^2=0$ has an isolated ordinary zero and a one-dimensional space of first-order lifts at that zero. Write $B\mu_r$ for the stack of torsors for the locally constant group $\mu_r$.

\bookmark[level=3,dest=mainthm.3]{Theorem C}
\begin{mainthm}\label{thm:post}
Under the hypotheses of Theorem~\ref{thm:kh}, there are natural equivalences on real dg tests
\[
 \mathcal Q^{\mathrm P}\circ\Phi_{\R}\simeq\Sol_I,\qquad
 Y_{\rm dir}^{\mathrm P}\circ\Phi_{\R}\simeq Y_I .
\]
They identify $\gamma^{\mathrm P}$ and its comparison of closed lifts with the comparisons of \cite[Theorems C--E]{I}. On a test for which $\OO\to\lim_n\tau_{\le n}\OO$ is an equivalence, both direct values agree with their Postnikov extensions. For every hypersheaf $F$ with $\eta_F$ an equivalence, precomposition gives
$\Map(\mathcal Q^{\mathrm P},F)\simeq\Map(\mathcal Q,F)$.

On the full real test site the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\setlength{\itemsep}{1pt}
\item The comparison $\eta_{\mathcal Q}$ is an equivalence.
\item There exists a natural equivalence $\mathcal Q\simeq\mathcal Q^{\mathrm P}$.
\item Every ordinary irreducible solution $x$ satisfies $d_x=0$.
\item Every such $x$ has an open neighbourhood in $\mathcal Q$ equivalent to $B\mu_r$.
\end{enumerate}
These are also the conditions for an equivalence after completing just one side of Theorem~\ref{thm:kh}.
\end{mainthm}

The proof uses two properties of a finite-dimensional slice. Its derived zero locus is bounded, so the comparison on bounded tests extends by descent. At the centre of a minimal slice the derivative of the reduced equation vanishes. A single split square-zero test therefore detects every positive $d_x$, even at an obstructed point. Section~\ref{sec:correspondence} computes the discrepancy, and Corollary~\ref{cor:enr-germ} gives two different values of $d_x$ at the same underlying bundle.

\subsection{Rotation of the field and monodromy}\label{sec:applications}

The circle acts on the holomorphic pair by $(E,\Phi)\mapsto(E,a\Phi)$, $|a|=1$. On the shifted cotangent stack this action multiplies the Liouville form by $a$. It lets us compare the real forms selected by two descriptions of the equation. We also follow the square root used to orient the vanishing cycles along one full turn.

Write the five-dimensional fields in a cut as $(y,x,c)$ with
\[
 y=(\bp_{A_S},B^{2,0}/\sqrt2),\qquad
 x=\tfrac12\Lambda_\omega B,\qquad v=(y,c).
\]
Here $x$ denotes the scalar component of $B$. On irreducible ordinary solutions it vanishes. Section~\ref{sec:bv} constructs a first-order classical Batalin--Vilkovisky (BV) system on $v$ with phase $a$, action~\eqref{eq:bvaction} and vector field~\eqref{eq:bvvector}. Write $\mathcal B_a$ for the Postnikov extension of its solution stack with irreducible reduction. On these extensions we use the completed forms of~\eqref{eq:completed} and test nondegeneracy on perfect cotangent charts of the bounded restriction. Lemma~\ref{lem:completion} extends $\omega_5$ to $\mathcal Q^{\mathrm P}$.

\bookmark[level=3,dest=mainthm.4]{Theorem D}
\begin{mainthm}\label{thm:bv}
Under the hypotheses of Theorem~\ref{thm:kh}, there is an equivalence of derived stacks with closed $(-1)$-shifted symplectic forms
\[
 F_1\colon(\mathcal B_1,\omega_{\rm BV})
       \xrightarrow{\ \sim\ }(\mathcal Q^{\mathrm P},\omega_5)
\]
whose ordinary field map is $(y,c)\mapsto(y,0,c)$.

At a smooth irreducible solution consider a chain map from the BV complex~\eqref{eq:bvaug} at phase $1$ to the Haydys--Witten complex at $(y,0,c)$. Suppose it sends every degree-zero field variation $(w,b)$ to $(w,0,b)$ modulo infinitesimal gauge. Its degree-one map $J$ has full time support. For any disjoint nonempty open intervals $I,O$ in the time circle there exists a smooth input $u$ supported over $I$ with $(Ju)|_{O}\ne0$.
\end{mainthm}

The local field equations admit a pointwise comparison that rotates $\Phi$. Keeping the fields fixed requires a different comparison. Propositions~\ref{prop:bvphase} and~\ref{prop:bvoperator} construct it. The support assertion, proved in Proposition~\ref{prop:bvsupport}, uses the prescribed map on all variations, including those that do not solve the linearized equation.

For the degree, suppose $f$ has finite order $m$, take $G=\langle f\rangle$ and require the $m$-fold determinant transport to be the identity. Fix $c_2(E)$ and impose slope stability on $(E,\Phi)$ before choosing a lift of $f$. Assume, as in Section~\ref{sec:mono}, that the selected $f$-invariant open stack of pairs is a $\mu_r$-gerbe over a quasi-projective scheme $X$ of finite type with projective fixed scheme $i:F=X^f\hookrightarrow X$. Sum over all determinant-compatible lifts, weighting each by $1/r$. Write $N_{\rm cov}$ and $N_I$ for the resulting Haydys--Witten degrees in the complex-covector and symbol orientations, respectively.

Let $\mathcal P$ be the perverse sheaf of vanishing cycles on $X$ with the cotangent orientation. Put $\chi_0=\chi(S,\End_0 E)$, where $\End_0$ denotes trace-free endomorphisms. On a critical chart with potential $W$ on $U$ we normalize monodromy by $\tau=(-1)^{\dim_\C U}M_W$, with $M_W$ positive transport around the target. The action $f^*$ uses the lift to the orientation induced by cotangent pullback. Write $\operatorname{Str}(T\mid C)=\sum_j(-1)^j\tr(H^j(T))$ for a bounded complex $C$ with finite-dimensional cohomology.

\bookmark[level=3,dest=mainthm.5]{Theorem E}
\begin{mainthm}\label{thm:transport}
Under these finite-order hypotheses, a full counterclockwise turn of the Higgs field preserves the real Fredholm orientations. On any phase-invariant analytic open of $X$, transport of $\mathcal P$ along the rotation is
\[
 \rho=(-1)^{\chi_0}\tau^{-1}.
\]
For every $j\in\Z$ the action of $\tau$ on $\HH^j(F,i^*\mathcal P)$ is $(-1)^{\chi_0}\id$. If $X$ is invariant under all unit phases, the same holds on $\HH^j(X,\mathcal P)$ and $\HH_c^j(X,\mathcal P)$. In all cases, for every $q\in\Z$,
\[
 \begin{aligned}
 \operatorname{Str}(f^*\tau^q\mid R\Gamma_c(X,\mathcal P))
    &=(-1)^{q\chi_0}\operatorname{Str}(f^*\mid R\Gamma_c(X,\mathcal P)),\\
 N_I(f;X)&=\operatorname{Str}(f^*\tau\mid R\Gamma_c(X,\mathcal P)).
 \end{aligned}
\]
\end{mainthm}

The calculation combines the lift of the phase path to the square root of the determinant with inverse target monodromy. Propositions~\ref{prop:phase-real}, \ref{prop:phase-transport} and~\ref{prop:phase-trace} prove Theorem~\ref{thm:transport}, using the degree formula of \cite[Theorem~G]{I}. The scalar action on hypercohomology leaves open the question of the action on $\mathcal P$ itself.

\bookmark[level=3,dest=mainthm.6]{Theorem F}
\begin{mainthm}\label{thm:enriques}
There is an Enriques surface with an involution $h$ and rank-two data~\eqref{eq:kum-data} for which the stable bundle space $M$ is a cycle of eight projective lines. The pair space $X$ is obtained by attaching an affine Higgs line at each node $q_i$. At each triple point there is a critical chart
\[
 W=pxy,\qquad h(x,y,p)=(x,-y,-p).
\]
Four alternate projective lines form $X^h$. With all compatible lifts,
\[
 N_{\rm cov}(h;X)=-8,\qquad N_I(h;X)=8 .
\]
Normalized monodromy acts by $-\id$ on both ordinary and compactly supported hypercohomology of $\mathcal P$. In the category of perverse sheaves on $X$, put $N=\tau+\id_{\mathcal P}$ and $\mathscr S=\bigoplus_{i=1}^8\C_{\{q_i\}}$, the sum of the rank-one skyscraper sheaves. For the normalization $\nu:\widetilde X\to X$ one has
\[
 N^2=0,\qquad
 \operatorname{im}N\simeq\mathscr S,\qquad
 \ker N/\operatorname{im}N\simeq \mathrm{IC}_X\simeq\nu_*\C_{\widetilde X}[1].
\]
Here $\mathrm{IC}_X$ is the intersection complex with constant coefficients, normalized to be perverse.
\end{mainthm}

The degree calculation uses the projective fixed scheme even though $X$ itself is noncompact. Proposition~\ref{prop:enr-support} computes the two graded groups and the map forgetting supports. Its rank in degrees $-1,0,1$ is $1,0,1$, respectively. To recover $N$ we vary the linear function $ap+b(x+y)$ in a second vanishing cycle functor. The two parameter loops in Proposition~\ref{prop:node-jordan} give unipotent matrices of infinite order. Section~\ref{sec:node-sheaf} identifies the first loop with the action induced by $-\tau$ and shows that $\mathcal P$ is indecomposable with a nine-dimensional endomorphism algebra (Corollary~\ref{cor:node-end}).

\section{Analytic structures and strict simplicial models}\label{sec:structures}

We start the proof of Theorem~\ref{thm:tests} with a question about composition. In a structure with values in spaces, all analytic substitutions commute with restrictions up to coherent homotopy. We need a single simplicial model in which all these identities hold strictly, including the identities for changes of base. The restriction on the domain of a substitution depends only on the continuous values of its inputs. Recording those values makes substitution an operation in a theory with finite products.

\subsection{Free analytic presheaves}

Write~$\mathcal S$ for the $\infty$-category of spaces and~$\mathcal E_k$ for the category of coordinate opens and analytic maps over~$k$. Work first over a fixed space~$Z$. Let~$\mathcal A_Z$ be the category of product-preserving functors from~$\mathcal E_k$ to presheaves of spaces on~$Z$, equipped with a map to~$C_Z$ satisfying~\eqref{eq:open}. We require the value on the empty open of~$Z$ to be terminal. Morphisms are maps over~$C_Z$. For~$X\in\mathcal A_Z$, an open~$V\subset Z$ and~$g\colon V\to U$ continuous, let~$X(U)(V)_g$ be the fibre of $X(U)(V)\to C_Z(U)(V)$ over~$g$. We call $X(k)$ the line of~$X$.

A generator on~$V$ with prescribed value~$g\colon V\to k$ will be indexed by the pair~$(V,g)$. For a finite list~$L=((V_i,g_i))_{1\le i\le m}$ of such pairs, possibly empty, and an open~$W\subset Z$, put
\begin{equation*}
 I_W=\{1\le i\le m\mid W\subset V_i\},\qquad
 g_W=(g_i|_W)_{i\in I_W}\colon W\longrightarrow k^{I_W}\,.
\end{equation*}
Define a discrete presheaf structure by the formula
\begin{equation}\label{eq:freegerm}
 P_L(U)(W)=\colim_{N\supset g_W(W)}\Hom_{\rm an}(N,U)\,.
\end{equation}
Here~$N$ runs through open neighbourhoods in~$k^{I_W}$, ordered by shrinking, and~$\Hom_{\rm an}$ denotes the set of analytic maps. For~$W=\varnothing$ we allow~$N=\varnothing$. An analytic map $U\to U'$ acts by postcomposition. Restriction to~$V\subset W$ uses the projection~$k^{I_V}\to k^{I_W}$, so it ignores the newly available variables. The value of a representative~$F$ is~$F\circ g_W$. Shrinking to a common neighbourhood gives preservation of finite products. If the values lie in an open~$U'\subset U$, shrinking to~$F^{-1}U'$ gives~\eqref{eq:open}.

\begin{lem}\label{lem:freemarked}
For each finite list~$L$ and every~$X\in\mathcal A_Z$, evaluation on the coordinates is an equivalence
\begin{equation}\label{eq:freemarked}
 \Map_{\mathcal A_Z}(P_L,X)\simeq
             \prod_{1\le i\le m} X(k)(V_i)_{g_i}\,.
\end{equation}
\end{lem}

\begin{proof}
Fix an inclusion~$V\subset W$. In the analytic variable, maps from~$P_L(-)(W)$ to~$X(-)(V)$ with the prescribed values on~$V$ form the limit of~$X(N)(V)_{g_W|_V}$ as $N$ varies. Indeed, each term in~\eqref{eq:freegerm} is corepresented by~$N$, and Yoneda identifies its prescribed residue on~$V$ with~$g_W|_V$. By~\eqref{eq:open} the coordinate projections give a natural equivalence of this diagram with the constant diagram on
\begin{equation*}
 \prod_{i\in I_W}X(k)(V)_{g_i|_V}\,.
\end{equation*}
The neighbourhood category is filtered and has contractible nerve. These equivalences respect both restriction in~$V$ and precomposition with restriction in~$W$.

Take the end over the restriction arrows~$W\to V$ in the opposite of the poset of opens, using the formula for natural transformations in~\cite[Prop.~5.1]{GHN}. One can compute the end of the displayed expression directly. For each~$i$, the presheaf represented by~$V_i$ takes value a singleton on~$W$ precisely when~$i\in I_W$, and otherwise has empty value. Give this presheaf the map to~$C_Z(k)$ specified by~$g_i$. The expression is thus the integrand for maps over~$C_Z(k)$ from the coproduct of these representables to~$X(k)$. Yoneda on the opens of~$Z$ gives~\eqref{eq:freemarked}.
\end{proof}

Let~$\mathcal P_Z\subset\mathcal A_Z$ be the full subcategory spanned by the~$P_L$. The lemma shows that its mapping spaces are discrete and that concatenation represents finite coproducts. We use the small ordinary model with lists as objects and these sets of maps as morphisms. Write~$\operatorname{Fun}^{\times}$ for the full subcategory of functors preserving finite products.

By a \emph{strict simplicial analytic presheaf} we mean a functor on~$\mathcal E_k$ with values in presheaves of simplicial sets over the prescribed discrete values. The product maps and the maps in~\eqref{eq:open} are required to be isomorphisms, with a singleton on the empty base open. For a strict simplicial sheaf we also require ordinary sheaf descent in each simplicial degree. The operations on the line include the polynomial operations, giving a simplicial commutative $k$-algebra. We use \emph{objectwise} for evaluation at every pair~$(U,V)$ of coordinate and base opens.

\begin{prop}\label{prop:markedtheory}
Restricted Yoneda induces an equivalence
\begin{equation*}
 \mathcal A_Z \xrightarrow{\ \sim\ }
       \operatorname{Fun}^{\times}(\mathcal P_Z^{\rm op},\mathcal S)\,.
\end{equation*}
Consequently~$\mathcal A_Z$ is presented by strict simplicial analytic presheaves with prescribed continuous values, localized at objectwise weak equivalences.
\end{prop}

\begin{proof}
Let~$Y(X)(P)=\Map_{\mathcal A_Z}(P,X)$. Knowing the fibres of the line over all~$(V,g)$ detects equivalences on the line. Products and~\eqref{eq:open} then detect equivalences on every coordinate open. Thus~$Y$ is conservative. Sifted colimits in~$\mathcal A_Z$ are computed objectwise, since they commute with finite products in spaces and pullback over a fixed space preserves colimits. By~\eqref{eq:freemarked}, $Y$ preserves them.

For a product-preserving~$M\colon\mathcal P_Z^{\rm op}\to\mathcal S$, let~$\int M$ be its category of elements. Its objects are pairs $(P,x)$ with $x\in M(P)$, and a morphism to $(Q,y)$ consists of $f\colon P\to Q$ and a path from $x$ to $M(f)y$. The coproduct of~$(P,x)$ and~$(Q,y)$ has underlying object~$P\amalg Q$ and point corresponding to~$(x,y)$ under~$M(P\amalg Q)\simeq M(P)\times M(Q)$. The empty list gives the initial object in the same way. Thus the diagonal of $\int M$ is final, having coproduct as a left adjoint. In particular $\int M$ is sifted and we may set
\begin{equation*}
 \Lambda M=\colim_{(P,x)\in\int M}P\,.
\end{equation*}
Mapping the colimit into $X$ gives $\Lambda\dashv Y$ by the Yoneda formula $M\simeq\colim_{(P,x)\in\int M}Y(P)$. Since $Y$ preserves this sifted colimit, the unit $M\to Y\Lambda M$ is an equivalence. Conservativity now gives the other equivalence.

Apply the strictification theorem of Bergner for a small category with finite products~\cite[Prop.~5.5.9.2 and Cor.~5.5.9.3]{HTT} to~$\mathcal P_Z^{\rm op}$. The strict models are product-preserving functors~$B$ to simplicial sets. In the following formula write~$B(V,g)$ for the value at a one-term list. For~$U\subset k^d$ the associated simplicial presheaf has value
\begin{equation*}
 \coprod_{g\in C_Z(U)(V)}\ \prod_{j=1}^d B(V,g_j)\,,
 \qquad g=(g_1,\ldots,g_d)\,.
\end{equation*}
A map~$P_{((V,h))}\to P_L$ is an analytic germ in the available variables with value~$h$ on~$V$. Thus all operations in the theory act by substitution and restriction, with composition given by composition of germs. Conversely, a strict presheaf with these operations yields the product diagram by taking its fibres over the prescribed values. Substitution agrees on equal germs by restriction of the coordinate domain. The empty base open causes no exception, since its one-term list represents the initial object. Under~\eqref{eq:freemarked} this reconstruction induces the comparison of the strictification theorem. A weak equivalence at every list is precisely an objectwise weak equivalence of the reconstructed presheaves.
\end{proof}

\subsection{Descent and changes of base}

For a continuous map~$u\colon Z'\to Z$ write~$u_*^{\rm res}\colon\mathcal A_{Z'}\to\mathcal A_Z$ for the direct image with the residue on~$Z$ prescribed. On presheaves it has the formula
\begin{equation}\label{eq:respush}
 (u_*^{\rm res}X')(U)(V)=
 X'(U)(u^{-1}V)\times_{C_{Z'}(U)(u^{-1}V)} C_Z(U)(V)\,.
\end{equation}
The map from the last factor is precomposition with~$u$. The same formula applies to strict models. In particular an arrow of tests $(Z',X')\to(Z,X)$ over~$u$ amounts to a coefficient map $X\to u_*^{\rm res}X'$. For $v\colon Z''\to Z'$ the two pullbacks identify $u_*^{\rm res}v_*^{\rm res}$ with $(uv)_*^{\rm res}$.

\begin{prop}\label{prop:strictstructures}
Consider tests consisting of a space and a strict simplicial sheaf of analytic algebras with continuous values. Use coefficient maps into~$u_*^{\rm res}$ for the arrows over~$u$. Localization at homeomorphisms with stalkwise weak equivalences on the line gives~$\mathsf T_k$ over the category of topological spaces.
\end{prop}

\begin{proof}
First work with presheaves and objectwise weak equivalences. The assignment~$(V,g)\mapsto(u^{-1}V,g\circ u)$ induces a coproduct-preserving functor $\mathcal P_Z\to\mathcal P_{Z'}$. On a germ, it restricts the prescribed image and ignores any extra variables available after inverse image. These rules commute with composition. Precomposition along this functor gives~\eqref{eq:respush}, including on the strict models. In particular it preserves objectwise equivalences.

In the direction of tests the total category is the Grothendieck construction with fibres the opposites of the coefficient categories and transitions~$u_*^{\rm res}$. Mark the isomorphisms in the base and the arrows over them which are objectwise weak equivalences on coefficients. These markings are saturated. Indeed, passage from simplicial sets to spaces commutes with~\eqref{eq:respush} because the base of the pullback is discrete. It therefore defines a functor of total categories. An arrow in the target is invertible precisely when it lies over a homeomorphism and its coefficient map is an equivalence. The inverse image of this class consists exactly of the marked arrows. The cocartesian lift of~$u$ out of $(Z',X')$ uses the identity of $u_*^{\rm res}X'$ and is marked when $u$ is a homeomorphism. All transitions preserve the markings in their fibres, and homeomorphisms give equivalences on fibres. The localization theorem for marked cocartesian fibrations~\cite[Def.~2.1.1 and Prop.~2.1.4]{Hin} applies. It gives the localized fibres and the transitions induced by~\eqref{eq:respush}. Since our comparison respects those transitions and is an equivalence on each fibre by Proposition~\ref{prop:markedtheory}, it is an equivalence of total categories.

Next put $X^\#(U)=X(U)^\#$, hypersheafifying in the base variable. Left exactness and the fact that~$C_Z$ is a discrete sheaf show that~$X^\#$ still satisfies~\eqref{eq:open} and preserves products. The functor~$u_*^{\rm res}$ takes hypersheaves to hypersheaves. Indeed an open hypercover pulls back to an open hypercover, and the remaining pullback in~\eqref{eq:respush} is a limit of hypersheaves. For each~$u$ and each hypersheaf structure~$B$ on~$Z'$ we obtain
\begin{equation*}
 \Map_{\mathcal A_Z}(X^\#,u_*^{\rm res}B)
   \simeq\Map_{\mathcal A_Z}(X,u_*^{\rm res}B)\,.
\end{equation*}
In the direction of tests the displayed spaces describe arrows from $(Z',B)$ to $(Z,X^\#)$ and $(Z,X)$, respectively. Thus hypersheafification is right adjoint to the full inclusion of hypersheaf tests. Its counit is the test arrow $(Z,X^\#)\to(Z,X)$. These counits give the localization at stalkwise equivalences over identities. Indeed they are stalkwise equivalences, and every such equivalence is inverted since stalks detect equivalences of hypersheaves on a space. Arrows over homeomorphisms reduce to this case by transport. It suffices to test them on the line by products and~\eqref{eq:open}. Only preservation of hypersheaves by $u_*^{\rm res}$ was needed in this step.

To see that the two localizations together invert precisely the required class on strict presheaves, fix $Z$. By the simplicial model structure and presentation of~\cite[Prop.~5.5.9.1 and Cor.~5.5.9.3]{HTT} and the localization comparison of~\cite[Prop.~1.3.5]{Hin}, each arrow in the localized fibre is represented, up to equivalences at its ends, by a strict map between cofibrant and fibrant models. If the arrow is a stalkwise equivalence then so is that map, since filtered colimits of simplicial sets compute stalks also after passage to spaces. Thus inverting strict stalkwise equivalences already inverts all the counits above.

Finally, on strict simplicial presheaves take ordinary sheafification in every simplicial degree. Substitution on the resulting sections is defined on local representatives and glues by the restriction rule. The unit is a stalkwise equivalence and sheafification of a sheaf is the identity. For a strict map $X\to u_*^{\rm res}X'$, compose with the map to $u_*^{\rm res}$ of the sheafification of $X'$. The result factors uniquely through the sheafification of $X$ because~\eqref{eq:respush} preserves ordinary sheaves. This proves naturality over every~$u$. These two functors thus give inverse equivalences after stalkwise localization. Each stalk of each simplicial degree is local, since a germ of nonzero residue admits an inverse by substitution of~$x\mapsto 1/x$. The resulting comparison with $\mathsf T_k$ takes objectwise realization followed by hypersheafification, both of which commute with open restriction.
\end{proof}

\paragraph{The role of the residue.}
We relate the preceding description to the open-embedding pregeometry of~\cite[Def.~4.1.7.1]{Ste} and its holomorphic counterpart. Here $\Sh(Z)^\wedge$ denotes the $\infty$-topos of hypersheaves of spaces on $Z$. A structure in this description preserves products and pullbacks along open embeddings. For every open cover $U=\bigcup_{i\in I} U_i$ it also requires $\coprod_{i\in I}\OO(U_i)\to\OO(U)$ to be an effective epimorphism, equivalently to admit lifts of sections locally up to homotopy. Formula~\eqref{eq:open} gives the pullbacks since $C_Z$ preserves them. A section with residue $g\colon V\to U$ lifts on the opens $g^{-1}U_i$. Conversely, a structure on the hypercomplete topos~$\Sh(Z)^\wedge$ satisfying these requirements determines its own residue.

In fact, for~$x\in\OO(U)(V)$ and an open~$U'\subset U$ put
\begin{equation*}
 \chi_x(U')=V\times_{\OO(U)}\OO(U')\,,
\end{equation*}
where~$V$ denotes the subterminal object of the open. The self-pullback of an open embedding shows that~$\OO(U')\to\OO(U)$ is a monomorphism. Thus~$\chi_x(U')$ is an open of~$V$. Pullbacks give finite intersections and the cover condition gives arbitrary unions, including the empty union. For each $z\in V$ the opens~$U'$ with~$z\in\chi_x(U')$ therefore form a completely prime filter. Since the coordinate open $U$ is Hausdorff and hence sober, this filter determines a unique point~$g_x(z)\in U$. Its inverse images of opens are precisely~$\chi_x(U')$, so~$g_x$ is continuous. The assignment is constant along paths of sections and is natural under analytic maps by pullback of target opens. This constructs the map to~$C_Z$. A lift to~$\OO(U')$ exists exactly when the value lies in~$U'$ and is then unique up to contractible choice, proving~\eqref{eq:open}. For a structure map over $u\colon Z'\to Z$, let $x'$ be the image of $x$ on $u^{-1}V$. Naturality gives $u^{-1}\chi_x(U')\subset\chi_{x'}(U')$ for all~$U'$. Every neighbourhood of $g_x(u(z'))$ thus contains $g_{x'}(z')$. Since points of~$U$ are closed, $g_{x'}=g_x\circ u$ and the displayed inclusion is an equality. This is precisely locality, namely that the squares for open embeddings are cartesian after inverse image.

For sober~$Z$, geometric morphisms~$\Sh(Z')^\wedge\to\Sh(Z)^\wedge$ are classified by continuous maps~$Z'\to Z$. Indeed, the inverse image on subterminals preserves finite intersections and arbitrary unions, giving a continuous map by sobriety. Conversely one uses ordinary inverse image followed by hypercompletion, by~\cite[Prop.~6.5.2.13]{HTT}. An inverse image preserves colimits and is determined, including its space of identifications, by restriction to the generating opens. This follows by precomposition with the localization from presheaves and Yoneda. Maps between subterminals have empty or contractible mapping spaces. Adding a local structure map gives exactly the coefficient maps into~\eqref{eq:respush} by adjunction. Thus on sober bases the tests form the full subcategory of structured topoi with these underlying hypercomplete topoi. For arbitrary bases we retain the continuous map as part of a test arrow.

\section{Normalization and free analytic cells}\label{sec:cells}

Normalization gives a dg algebra from a simplicial analytic algebra. In the opposite direction a negative-degree variable can give several ordinary coordinates in one simplicial degree. The free analytic algebra allows convergent functions of these coordinates. We will compare the two constructions by eliminating the extra coordinates one degree at a time. We carry along the differentials of the coordinates to identify the comparison on forms.

\subsection{Resolutions with local generators}

Let $\Delta$ be the category of finite ordinals $[q]=\{0,\ldots,q\}$, $q\ge0$, and weakly increasing maps. We use simplicial objects indexed by $\Delta^{\rm op}$. Faces $d_i$ omit the vertex $i$ and degeneracies $s_i$ repeat it. For a strict simplicial sheaf of analytic algebras write $B_q$ for its line in degree $q$. The normalization of this line is the complex
\begin{equation*}
 (NB)^{-q}=N_qB=\bigcap_{i=1}^{q}\ker(d_i\colon B_q\to B_{q-1}),
       \qquad \delta=d_0\quad(q>0),\qquad N_0B=B_0\,.
\end{equation*}
We use the same notation for simplicial $k$-modules. For local sections~$x\in N_a B$ and~$y\in N_b B$, $a,b\ge0$, use the shuffle multiplication
\begin{equation*}
 x*y=\sum_{(\mu,\nu)}\operatorname{sgn}(\mu,\nu)\,
     (s_{\nu_b}\cdots s_{\nu_1}x)(s_{\mu_a}\cdots s_{\mu_1}y)\,,
\end{equation*}
where~$(\mu,\nu)$ runs through permutations of~$0,\ldots,a+b-1$ consisting of two increasing blocks of lengths~$a,b$. Empty strings act by the identity. We use the Dold--Kan equivalence~\cite[Tag~019G]{Stacks} with inverse~$\Gamma_{\rm DK}$. Projection to the quotient by degenerate simplices identifies this normalization with the one used for the shuffle and Alexander--Whitney chain maps in~\cite[\S2.3, (2.4)--(2.6)]{SS}. The shuffle is symmetric and associative, and gives the displayed formula in the subcomplex convention. Indeed every positive face of a shuffle term either acts on a positive face of a factor or cancels with the term for the adjacent transposition.

The analytic calculus on~$B_0$ supplies the degree-zero calculus of~$NB$. The residue kills boundaries since its target is a constant simplicial object. Normalization uses only finite kernels in each degree and thus commutes with stalks. The normalized homology of a simplicial vector space computes its homotopy groups, so normalization detects the weak equivalences of Proposition~\ref{prop:strictstructures}. For $u\colon Z'\to Z$ and $B'$ on~$Z'$, normalization of~\eqref{eq:respush} gives
\[
 (Nu_*^{\rm res}B')^{-q}=
 \begin{cases}
 u_* B'_0\times_{u_*C_{Z'}(k)}C_Z(k), & q=0,\\
 u_*N_q B', & q>0 .
 \end{cases}
\]
Indeed a positive face forces the continuous component of a normalized simplex to vanish. We denote this dg direct image by $u_*^{\rm res}NB'$. By adjunction a coefficient map $A\to u_*^{\rm res}NB'$ is exactly a map $u^{-1}A\to NB'$ as in Definition~\ref{def:dg}.

\paragraph{Local labels.}
For a dg test~$(Z,A)$ construct an augmented algebra~$\epsilon\colon P'(A)\to A$ as follows. For every open~$V\subset Z$ and every~$a\in A^0(V)$ introduce a degree-zero variable~$X_{V,a}$ on~$V$ with the value of~$a$, and send it to~$a$. Take~\eqref{eq:freegerm} on finite sublists of these variables, pass to the filtered colimit and sheafify. On restriction to~$W\subset V$, the label~$(V,a)$ is retained, so that~$X_{V,a}|_W$ is independent of~$X_{W,a|_W}$ for~$W\ne V$.

Here $r$ will index homological degree, independently of the rank in Section~\ref{sec:intro}. For each $r\ge1$ write $P_0$ for the algebra on the generators already adjoined in degrees $0$ through $1-r$. Take all triples on opens $V\subset Z$
\begin{equation}\label{eq:paircell}
 (V,b,v),\qquad b\in P_0^{1-r}(V),\quad \delta b=0,\quad
 v\in A^{-r}(V),\quad\epsilon b=\delta v\,.
\end{equation}
Adjoin an independent graded commutative generator~$x$ on~$V$ for each triple, with~$|x|=-r$, $\delta x=b$ and~$\epsilon x=v$, and sheafify. For~$r=1$ the prescribed value of~$b$ is zero because $\epsilon b$ is a boundary. We call any algebra obtained in this order a \emph{free algebra}, allowing arbitrary lists of local generators with closed differentials in the preceding algebra, of residue zero when $r=1$. A free resolution is such an algebra whose augmentation is a stalkwise quasi-isomorphism.

The augmentation~$P'(A)\to A$ is a stalkwise quasi-isomorphism. Every degree-zero section lifts. A closed negative section~$v$ lifts using~$(V,0,v)$, and a closed section whose image is a boundary becomes a boundary by~\eqref{eq:paircell}. For germs one shrinks~$V$ to realize the relevant equalities. The resulting stalks are free in the graded sense over the union of the convergent germ algebras on the finite sets of degree-zero generators present at the point.

For an arrow over~$u\colon Z'\to Z$, write $f_V\colon A(V)\to A'(u^{-1}V)$ for the map on sections. Send $X_{V,a}$ to $X_{u^{-1}V,f_V(a)}$ and the generator of~\eqref{eq:paircell} to the one labelled by $(u^{-1}V,\widetilde f_V(b),f_V(v))$, where $\widetilde f_V$ is the map constructed on the preceding algebra. These rules respect identities and composition. Identifying the labels on restriction gives an augmentation-preserving map~$P'(A)\to P(A)$ to the resolution of~\cite[\S6.2]{I}. It is a quasi-isomorphism by the two augmentations.

\paragraph{Simplicial generators.}
We construct a strict simplicial sheaf $LP$ and a map $j_0\colon P\to NLP$ together. Start with the constant simplicial algebra on the degree-zero part of $P$ and the identity map. Let~$k[r]$ denote one copy of~$k$ in cohomological degree~$-r$, or homological degree~$r$. In this construction $S$ and $D$ denote the sphere and disk complexes
\begin{equation*}
 S=k[r-1],\qquad D=(k\xrightarrow{\id}k)
       \ \text{in homological degrees }r,r-1\,,
\end{equation*}
with $S$ included as the bottom term of~$D$. For a simplicial vector space~$W$, write~$F_sW$ for the free simplicial analytic algebra on~$W$ with zero prescribed values. In each degree one takes independent coordinates on a basis, with the coordinate of a linear combination given by that same linear combination of the coordinates. For generators on an open~$V$ the labels have domain~$V$.

To attach~$x$ on $V$ with~$\delta x=b$, form the ordinary pushout of strict simplicial sheaves along
\begin{equation*}
 F_s\Gamma_{\rm DK}S\longrightarrow F_s\Gamma_{\rm DK}D\,,
\end{equation*}
mapping the bottom generator to $j_0(b)$. This is possible by Dold--Kan since $j_0(b)$ is a cycle and has zero residue. The new normalized simplex $j_0(x)$ then satisfies
\[
 d_0j_0(x)=j_0(b),\qquad d_i j_0(x)=0\quad (1\le i\le r).
\]
The shuffle product extends these assignments to the graded algebra and the face equations give compatibility with $\delta$. The quotient~$\Gamma_{\rm DK}D/\Gamma_{\rm DK}S$ is~$\Gamma_{\rm DK}(k[r])$, so a complementary basis in degree~$q$ consists of the degeneracies of the top generator indexed by the surjections~$[q]\twoheadrightarrow[r]$. Consequently each~$(LP)_q$ is the sheafification of a free presheaf on local labels. Indeed, in each simplicial degree the pushout substitutes prescribed expressions for the bottom variables, leaving all complementary coordinates free with their full analytic calculus.

Specifying the images of these generators in the order of attachment gives a natural bijection of strict coefficient maps
\begin{equation}\label{eq:freeadjunction}
 \Hom(LP,B)\cong\Hom(P,NB)\,.
\end{equation}
It sends $f$ to $Nf\circ j_0$. In degree zero this is evaluation, and in each subsequent degree the face equations express exactly the prescribed differential. Over a base map $u$ replace $B$ by $u_*^{\rm res}B$ and use $Nu_*^{\rm res}=u_*^{\rm res}N$. For a coefficient map $P\to u_*^{\rm res}P'$ between free objects, define its image under $L$ by composing with $u_*^{\rm res}j_0$ and using~\eqref{eq:freeadjunction}. Uniqueness gives compatibility with composition and naturality of~$j_0$.

Write~$\Omega^1_{\rm an}(P)$ for the sheaf of $P$-modules generated by symbols~$\dd a$ of internal degree $|a|$ for homogeneous local sections $a$. Impose $k$-linearity, $\dd(ab)=(\dd a)b+a\,\dd b$ and, for every analytic $F\colon U\to k$ on $U\subset k^h$ and tuple of degree-zero sections with residue in $U$, the chain rule
\begin{equation*}
 \dd F(a_1,\ldots,a_h)=\sum_{i=1}^h(\partial_i F)(a_1,\ldots,a_h)\dd a_i\,.
\end{equation*}
Put~$\Omega^p_{\rm an}(P)=\bigwedge_P^p\Omega^1_{\rm an}(P)$ for~$p\ge0$, with $\Omega^0_{\rm an}(P)=P$. Write $\bullet$ for the form weight. Extend $\dd$ as a derivation of weight one with $\dd^2=0$. Before shifting, products have sign~$(-1)^{ij+pq}$ on interchanging terms of internal degrees~$i,j$ and weights~$p,q$. The internal differential satisfies~$\delta\dd=\dd\delta$. Use the same conventions in each simplicial degree. Extending~$j_0$ by the rule~$\dd a\mapsto \dd j_0(a)$ and multiplication gives
\begin{equation}\label{eq:unitforms}
 j_p\colon \Omega^p_{\rm an}(P)\longrightarrow N\Omega^p_{\rm an}(LP)\,,
       \qquad p\ge 0\,.
\end{equation}
The shuffle on the right and the analytic chain rule in degree zero make these maps multiplicative and compatible with both differentials. For a coefficient map over $u$ with section maps $f_V$, pull back each symbol by $\dd a\mapsto\dd f_V(a)$ on $u^{-1}V$. Thus the form comparisons are natural also for changes of base.

\subsection{The comparison in each weight}

\begin{prop}\label{prop:unitforms}
For every free algebra~$P$ constructed by the preceding attachments and every~$p\ge0$, the map~$j_p$ in~\eqref{eq:unitforms} is a stalkwise quasi-isomorphism.
\end{prop}

\begin{proof}
Work at a stalk. Each expression involves only finitely many generators. Adjoin to this list the generators occurring in their differentials, repeating until the list is closed under taking differentials. This process terminates since at each stage a differential involves only generators of smaller homological degree. We may pass to the filtered colimit over such finite lists, since normalization and the generators and relations for each weight commute with this colimit. For a finite list we induct on the greatest homological degree~$r$ of a generator, attaching all generators of that degree at once. For~$r=0$ the assertion is the constant simplicial calculation.

\emph{The first degree.}
Write~$a$ for the ordinary coordinates, $e$ for the column of generators of degree~$-1$, and~$\delta e=c(a)$, with~$c$ zero at the centre. The degeneracies in degree~$q$ give~$q$ columns of coordinates~$y_1,\ldots,y_q$. In fact the surjection corresponding to~$y_i$ jumps from~$0$ to~$1$ at~$i$. Thus~$d_0$ substitutes~$y_1=c(a)$, the inner faces identify adjacent columns, and~$d_q$ sets~$y_q=0$, with the remaining columns renumbered in order. Degeneracies skip a column. The map~$j_0$ sends~$e$ to~$y_1$ in simplicial degree one.

Introduce independent degree-zero coordinates~$T$ of the same size, centred at zero. Replace the first substitution by~$y_1=T$ and adjoin a constant simplicial column~$z$ of internal degree~$-1$ with~$\delta z=T-c(a)$. Denote this simplicial dg algebra by~$C_\bullet$. In the total complex $\operatorname{Tot}$ a term of internal degree $i$ and simplicial degree $q$ has degree $i-q$. Use the differential~$d_0+(-1)^q\delta$ on normalized forms, with zero simplicial differential at~$q=0$. Multiply by the shuffle with the additional sign $(-1)^{i q'}$ when the second term has simplicial degree $q'$. The map
\begin{equation}\label{eq:diskcomparison}
 \Omega^\bullet_{\rm an}(P)\longrightarrow
        \operatorname{Tot}N\Omega^\bullet_{\rm an}(C_\bullet),
 \qquad a\longmapsto a,\qquad e\longmapsto y_1-z
\end{equation}
extends by the exterior differential. The total differential of~$y_1-z$ is~$T-(T-c(a))=c(a)$.

First compute internal homology. Set~$T'=T-c(a)$, an analytic change of coordinates. The internal complex on functions is the Koszul complex of the coordinates~$T'$, with projection~$T'=z=0$. They form a regular sequence since setting the first coordinates to zero leaves the convergent power series ring in the others. The new differentials satisfy~$\delta\dd z=\dd T'$. On monomials with a positive number of factors~$\dd z,\dd T'$, the derivation sending~$\dd T'$ to~$\dd z$ and killing the other generators, divided by this number, contracts the complex. Indeed its anticommutator with~$\delta$ counts these factors. Here division uses characteristic zero. The projection is therefore a quasi-isomorphism in each weight and its composite with~\eqref{eq:diskcomparison} is~$j_p$ in weight~$p$.

Now compute simplicial homology first. Augment at~$T=0$ with target the algebra on~$a,z$ and its forms. In each internal degree the augmentation has an extra degeneracy given by
\begin{equation*}
 F(a,T,y_1,\ldots,y_q,z)\longmapsto
       F(a,y_1,y_2,\ldots,y_{q+1},z)\,,
\end{equation*}
extended to forms by substitution. The zeroth face recovers~$F$ and the other faces commute with the substitution after shifting their indices by one. On the augmentation use the inclusion independent of~$T$. These identities contract the alternating face complex in each internal degree, hence also give exactness after normalization by Dold--Kan. What remains has~$\delta z=-c(a)$, and the projection of~\eqref{eq:diskcomparison} is the isomorphism~$e\mapsto-z$ with its exterior differential. Both computations converge, since only finitely many $z$ and at most $p$ factors $\dd z$ can occur in weight $p$. This proves the assertion in degree one without replacing convergent functions in the~$y_i$ by polynomials.

\emph{Higher degrees.}
Let~$r\ge2$, let~$P_0$ be the old algebra, and take~$S,D$ to be direct sums of the spheres and disks above, one for each new generator. Write~$T=F_{\rm dg}S$ and~$J=F_{\rm dg}D$, where~$F_{\rm dg}$ is the free graded commutative algebra with differential induced from the generating complex. All these generators have strictly negative degrees. Writing $\amalg$ for the ordinary coproduct of the indicated algebras and $\amalg_T$ for the pushout over $T$, the two attachments are
\begin{equation*}
 P=P_0\amalg_T J,\qquad LP=LP_0\amalg_{LT}LJ\,.
\end{equation*}
Use the two-sided simplicial bar constructions augmented to these ordinary pushouts. In outer degree~$l\ge0$ the two terms are
\begin{equation}\label{eq:diskbars}
 P_0\amalg T^{\amalg l}\amalg J,\qquad
 LP_0\amalg (LT)^{\amalg l}\amalg LJ\,.
\end{equation}
An empty string of middle slots contributes no generators. The end faces use the attaching maps into the two ends, inner faces fold consecutive slots, and degeneracies insert the unit. The second coproduct uses analytic germs in the variables of all slots. By~\eqref{eq:freeadjunction} it is~$L$ applied to the first. Apply forms of weight~$p$ and normalize in the inner simplicial direction on the right. The units give a map between the augmented diagrams. We verify that the two augmentations are quasi-isomorphisms after totalization, and that the units in every outer degree are quasi-isomorphisms.

For the first augmentation, forget the internal differential temporarily and split~$D=S\oplus W$ as graded vector spaces. For the second, split~$(\Gamma_{\rm DK}D)_q=(\Gamma_{\rm DK}S)_q\oplus W_q$ in each inner simplicial degree~$q$. In either case move the bottom variables in the last disk to a new final middle slot, leaving the complementary variables in the disk and all preceding slots fixed. This gives an extra degeneracy $h_l$ at the right end. The last face returns the moved variables to the disk, and every earlier face commutes with the move, using at the augmentation the section which keeps only~$P_0$ and the complementary variables. Explicitly $d_{l+1}h_l=\id$ and $d_i h_l=h_{l-1}d_i$ for $0\le i\le l$, with $h_{-1}$ the section. These substitutions act on forms as well, so $(-1)^{l+1}h_l$ contracts the augmented alternating face complex. Thus each augmented outer complex is exact, in each internal degree on the left and each inner simplicial degree on the right. The splittings need not respect the inner operators. On the right we can then normalize in the inner direction since normalization is exact.

To compare the units in~\eqref{eq:diskbars}, project the last disk to zero on each side, for fixed~$l$. On the left the derivation sending each bottom generator to the corresponding top generator and killing the top extends to forms by commuting with~$\dd$. Its anticommutator with~$\delta$ counts all disk variables and their differentials. Division on the positive eigenspaces contracts the kernel of the projection. On the right~$\Gamma_{\rm DK}D$ admits a linear simplicial homotopy between the identity and zero. Indeed, let $h$ send bottom to top and top to zero, so $\delta h+h\delta=\id_D$. Let $k[\Delta^1]$ be the free simplicial vector space on the interval, with basis the maps $[q]\to[1]$ in degree $q$. On $D\otimes Nk[\Delta^1]$ the chain map to $D$ has endpoint values zero and the identity and sends $x\otimes[0,1]$ to $(-1)^{|x|}h(x)$, where $[0,1]$ denotes the oriented edge modulo degeneracies. In the kernel convention its representative is $[0,1]-s_0[0]$. Precompose with the Alexander--Whitney map
\begin{equation*}
 N(\Gamma_{\rm DK}D\otimes k[\Delta^1])\longrightarrow
             D\otimes Nk[\Delta^1]
\end{equation*}
and apply Dold--Kan. For each~$[q]\to[1]$ this homotopy acts by linear substitution on the disk variables, fixing the other variables. This defines a simplicial homotopy on analytic germs and on their forms. Both projections are consequently quasi-isomorphisms. The remaining unit is the one for~$P_0$ with~$l$ groups of closed generators in homological degree~$r-1$. It is a quasi-isomorphism by induction. Naturality under the two projections proves the same for the original unit in each outer degree.

Outer normalization and totalization preserve these comparisons. Both homological degrees are nonnegative, so each total degree contains only finitely many terms. The comparison of the two augmentations now gives the assertion for~$P$.
\end{proof}

\subsection{The inverse functor and polynomial simplices}

In this subsection $G$ denotes the functor $A\mapsto LP'(A)$. Taking weight zero in Proposition~\ref{prop:unitforms} gives natural stalkwise quasi-isomorphisms
\begin{equation}\label{eq:unitzig}
             A\longleftarrow P'(A)\xrightarrow{j_0}NG(A)\,.
\end{equation}
Consequently~$G$ preserves weak equivalences, since~$N$ detects them. For each strict simplicial algebra~$B$, the augmentation~$P'(NB)\to NB$ corresponds by~\eqref{eq:freeadjunction} to~$G(NB)\to B$. Its normalization composed with~$j_0$ is the augmentation, hence~$G(NB)\to B$ is a weak equivalence. All arrows are natural in the total categories, including over changes of base. These comparisons exhibit~$G$ and~$N$ as inverses after localization. Composing~$G$ with the equivalence of Proposition~\ref{prop:strictstructures} defines~$\Phi_k$. For an open $W\subset Z$, the comparison $G(A)|_W\to G(A|_W)$ comes from restricting the labels. Applying $N$ identifies it with an equivalence by~\eqref{eq:unitzig}, as $N$ commutes with restriction. Thus $\Phi_k$ respects open restrictions and their covers.

On the line the homotopy sheaves of~$\Phi_k(A)$ at zero are~$H^{-i}(A)$ for~$i\ge0$. Translation gives the other base points. For~$n\ge0$ the projection to the good truncation~$\tau_{\ge -n} A$ therefore induces the $n$-truncation on the line. By products and~\eqref{eq:open} it does so on every coordinate open, since the residue condition selects whole components locally. This proves the categorical and truncation assertions of Theorem~\ref{thm:tests}.

To compare with the nilpotent calculations in~\cite[\S4.2]{I}, we identify the strict structure given by closed polynomial simplices. Suppose that~$A$ is bounded and~$I=\ker(A\to H^0A)$ satisfies~$I^h=0$ for some~$h\ge1$. For $q\ge0$ write
\begin{equation*}
 \Omega_{\rm poly}(\Delta^q)=
    k[t_0,\ldots,t_q,\dd t_0,\ldots,\dd t_q]/
       \bigl(\textstyle\sum_{i=0}^q t_i-1,\sum_{i=0}^q\dd t_i\bigr)
\end{equation*}
for polynomial simplex forms, with~$|t_i|=0$, $|\dd t_i|=1$, $0\le i\le q$, and differential~$t_i\mapsto \dd t_i$. The symbols~$\dd t_i$ here belong to the simplex differential. A map $\theta\colon[m]\to[q]$ in $\Delta$ induces the pullback $t_i\mapsto\sum_{0\le j\le m,\,\theta(j)=i}t_j$ for $0\le i\le q$, extended by the differential. For a simplex form $\omega$ and a local section $v$ of $A$ use
\[
 \partial(\omega\otimes v)=\dd\omega\otimes v+(-1)^{|\omega|}\omega\otimes\delta v.
\]
Let $Z^0$ denote the kernel of $\partial$ in degree zero, and let $\tau_{\le0}$ retain $Z^0$ and all strictly negative degrees. Sheafifying degreewise, set
\begin{equation*}
 C_q=\tau_{\le0}\bigl(\Omega_{\rm poly}(\Delta^q)\otimes_k A\bigr),
   \qquad S_q=C_q^0=Z^0\bigl(\Omega_{\rm poly}(\Delta^q)\otimes_k A\bigr)\,.
\end{equation*}
Modulo~$I$, a closed element of degree zero is constant on the simplex since all its polynomial partial derivatives vanish. For a tuple $x$ of $d$ local sections of $S_q$, take $a$ to be its evaluation at a vertex. This is a lift in $(A^0)^d$ of the constant tuple modulo $I$. The residue of $x$ is $\bar a$. For an analytic function $F$ on a neighbourhood of the residue image, set
\[
 F(x)=\sum_{\substack{\alpha\in\Z_{\ge0}^{d}\\|\alpha|<h}}
        \frac{(\partial^\alpha F)(a)}{\alpha!}(x-a)^\alpha,
 \qquad |\alpha|=\sum_{i=1}^d\alpha_i,\quad
 \alpha!=\prod_{i=1}^d\alpha_i!.
\]
Here $\partial^\alpha$ is the coordinate derivative of multi-index $\alpha$, and $(x-a)^\alpha=\prod_{i=1}^d(x_i-a_i)^{\alpha_i}$. Every term is closed. At each stalk the analytic Taylor remainder of order $h-1$ belongs to the $h$th power of the difference ideal in the two tuples of variables. Indeed the convergent series in their differences has only terms of degree at least $h$. Evaluating this identity in $A^0$ for two lifts shows that the coefficients at either lift are related by Taylor translation. Since $I^h=0$, the binomial formula gives the same $F(x)$ at both centres. The same computation for composition of Taylor polynomials gives the substitution law. In particular the operations commute with all simplicial pullbacks, including those changing the chosen vertex.

\begin{lem}\label{lem:simplex}
With these hypotheses~$S_\bullet$ represents~$\Phi_k(A)$ naturally in~$A$.
\end{lem}

\begin{proof}
There are strict dg algebra maps
\begin{equation}\label{eq:simplex}
 A\longrightarrow\operatorname{Tot}NC_\bullet
                 \longleftarrow NS_\bullet\,,
\end{equation}
given by constants and inclusion of the zeroth row. The multiplication uses the signed total shuffle of~\eqref{eq:diskcomparison}. Degree zero is entirely at~$\Delta^0$, so both maps preserve the analytic calculus.

Taking internal homology first, the inclusion of constants is a quasi-isomorphism in each simplicial degree. Indeed the affine homotopy from a vertex to the identity gives a chain homotopy by integrating the coefficient of $\dd s$ on the left over $0\le s\le1$, where $s$ is the homotopy parameter. This integrates polynomials over either field and remains valid after good truncation. Exactness of normalization now proves the assertion for the left arrow.

Taking simplicial homology first, each strictly negative internal degree $i$ consists of unrestricted polynomial forms with coefficients. As in~\cite[\S4.2]{I}, for $\lambda\colon[q]\to[1]$ use the map
\begin{equation*}
 C_q^i\longrightarrow C_q^i,\qquad
 \xi\longmapsto\left(\sum_{\substack{0\le j\le q\\\lambda(j)=1}} t_j\right)\xi .
\end{equation*}
Pullback along $\theta$ replaces $\lambda$ by $\lambda\theta$. The two constant choices of $\lambda$ give zero and the identity, so these maps are a simplicial contraction. This argument uses no compatibility with $\partial$ and applies before imposing the cycle condition. The only remaining row is $S_\bullet$ in internal degree zero, giving the assertion for the right arrow. Both filtrations converge by the first-quadrant bound in homological degrees. Thus~\eqref{eq:simplex} identifies $NS_\bullet$ and $A$ as dg tests, and the inverse equivalence just proved identifies $S_\bullet$ with $\Phi_k(A)$.
\end{proof}

\section{Analytic differentials and realification}\label{sec:forms}

A comparison of closed forms must keep track of the exterior differential and of its interaction with the internal differential. We construct both operations on a common resolution. This also identifies the term of weight one as the analytic cotangent complex.

\subsection{Forms on a structure}

For a space $X$ write $k[X]$ for the normalized chains on a simplicial model over $k$, with chain degree $i$ placed in cohomological degree $-i$. For a coordinate open $U$ let $\Omega^p_{\rm an}(U)$ be the space of analytic $p$-forms with coefficients in $k$, in degree zero. For a structure $\OO$ on $Z$ set
\begin{equation}\label{eq:coend}
 \mathcal D^p(\OO)=
 \left[V\longmapsto
   \int^{U\in\mathcal E_k} k[\OO(U)(V)]\otimes_k\Omega^p_{\rm an}(U)
 \right]^\#,\qquad p\geq 0 .
\end{equation}
The integral denotes the realization of the two-sided bar construction. Its term in simplicial degree $q$ is
\[
 \bigoplus_{U_0\to\cdots\to U_q}
   k[\OO(U_0)(V)]\otimes_k\Omega^p_{\rm an}(U_q).
\]
The outer faces use the action on points and pullback of forms, the inner faces compose arrows and the degeneracies insert identities. Sheafification of complexes is taken up to stalkwise quasi-isomorphism. The exterior differential $\dd$ acts on the last factor. The product pairs chains by the shuffle map and pairs forms on $U$ and $U'$ by $\operatorname{pr}_1^*\alpha\wedge\operatorname{pr}_2^*\beta$ on $U\times U'$. Together with $\OO(U\times U')\simeq\OO(U)\times\OO(U')$ this construction gives the graded product, with its associativity and symmetry, naturally in $\OO$. In particular $\dd$ commutes with the internal differential before shifts.

\begin{prop}\label{prop:forms}
For a dg test $A$, let $P(A)$ be the resolution with labels identified on restriction as in \cite[\S6.2]{I}, and let $P'(A)$ retain the original open of each label. There is a natural comparison of graded mixed objects, a quasi-isomorphism in each weight,
\begin{equation}\label{eq:formscomparison}
\begin{aligned}
 \Omega^\bullet_{\rm an}(P(A))
 &\longleftarrow \Omega^\bullet_{\rm an}(P'(A))
 \longrightarrow N\Omega^\bullet_{\rm an}(LP'(A))\\
 &\hspace{38mm}\simeq \mathcal D^\bullet(\Phi_k A).
\end{aligned}
\end{equation}
Here $L$ is the free construction of Section~\ref{sec:cells}, $N$ denotes normalization and $\bullet$ denotes form weight.
\end{prop}

\begin{proof}
Taking a stalk commutes with the colimits in \eqref{eq:coend}. Hence the formula carries stalkwise equivalences of presheaves of structures to quasi-isomorphisms. For a finite list of marked variables, use \eqref{eq:freegerm}. The linearized co-Yoneda formula gives the filtered colimit of ordinary forms as the neighbourhood of the marked image shrinks. These are precisely the free analytic differentials with the chain rule. An arbitrary list is the filtered union of its finite sublists. This also computes the forms after sheafifying the free presheaf.

Each level of $LP'(A)$ is of this kind. Formula \eqref{eq:coend} preserves geometric realizations since these are computed objectwise before hypersheafification and chains preserve colimits. Normalization computes the realization of the resulting simplicial vector spaces, with multiplication given by the shuffle map. This proves the last identification. The right-pointing arrow is \eqref{eq:unitforms}, a quasi-isomorphism by Proposition~\ref{prop:unitforms}. The left arrow forgets the original open in a label. On stalks it is a quasi-isomorphism between triangular free resolutions by their augmentations, and hence induces a quasi-isomorphism on forms by the disk and cylinder argument of \cite[\S6.2]{I}. All maps preserve $\dd$ on the generators and therefore on all forms.
\end{proof}

\subsection{The cotangent property}

Write $R=\OO(k)$ with its algebra structure obtained by restriction to polynomial operations. We regard it as a sheaf of connective commutative $k$-algebras. Weight zero in~\eqref{eq:formscomparison} identifies $\mathcal D^0(\OO)$ with $R$. For a connective $R$-module $M$ write $\Omega^\infty M$ for its underlying space object, with sections $\Map_k(k,R\Gamma(V,M))$ on $V$. Define a split square-zero structure by
\[
 (\OO\ltimes M)(U)=\OO(U)\times(\Omega^\infty M)^d
 \quad (U\subset k^d),\qquad
 F(x,m)=(F(x),DF(x)m)
\]
for analytic $F:U\to U'$. Here $(DF(x)m)_b=\sum_a (\partial_a F_b)(x)m_a$, so multiplication on the line sends $((x,m),(y,n))$ to $(xy,xn+ym)$. The residue is that of $x$. The chain rule gives composition. For a strict simplicial algebra $B$ presenting the line with its analytic operations and a simplicial $B$-module, these are levelwise operations, and normalization gives
\[
 N(B\ltimes M)=NB\ltimes NM
\]
with the shuffle action. To see that this calculation applies to derived modules, first use free modules. For such modules the normalized action comparison is the shuffle quasi-isomorphism
$NB\otimes_k NV\to N(B\otimes_k V)$ for a simplicial $k$-module $V$. For an arbitrary module use the augmented simplicial resolution by iterating the free-module and forgetful functors. After forgetting the action this resolution has an extra degeneracy given by the adjunction unit. Its realization recovers the given module. The free comparisons pass to this realization by the diagonal theorem for bisimplicial modules. These verifications apply stalkwise. Equivalently, one may resolve a connective dg module by successively adjoining free module generators to lift cycles and kill the kernel in homology. The comparison on each successive free quotient is the same shuffle map.

For a map $\alpha:P\to\OO$ of coefficient structures, let $\operatorname{Der}_\alpha(P,M)$ be the fibre at $\alpha$ of
$\Map(P,\OO\ltimes M)\to\Map(P,\OO)$ in the category of structures over the fixed residue sheaf. Its elements include a specified identification with $\alpha$ on projection.

\begin{prop}\label{prop:cot}
There are natural equivalences
\[
 \operatorname{Der}_{\id}(\OO,M)\simeq
 \Map_R(\mathcal D^1(\OO),M),\qquad
 \mathcal D^p(\OO)\simeq \bigwedge_R^p\mathcal D^1(\OO).
\]
The mapping space is in sheaves of modules on $Z$, and the exterior powers are derived. Thus the analytic cotangent complex is $\mathbb L_{\OO}=\mathcal D^1(\OO)$.
\end{prop}

\begin{proof}
For $P$ free on labels $(V_i,g_i)$ let $j_i:V_i\hookrightarrow Z$ be the inclusions. By \eqref{eq:freemarked} and sheafification the space of lifts is
\[
 \prod_i \Omega^\infty R\Gamma(V_i,M)
 \simeq
 \Map_R\left(\bigoplus_i(j_i)_!(R|_{V_i}),M\right).
\]
Here $(j_i)_!$ is extension by zero, left adjoint to restriction. The representing module is the free module of differentials extended along $\alpha$. The transition induced by $F$ on lifts is $DF$, dual to the pullback on generator differentials. Keeping the label of a generator on its original open is essential in this computation.

Write $\OO$ as the realization of the free simplicial structure $B_\bullet=LP'(A)$ and put $R_q=B_q(k)$. Use the structure maps $B_q\to\OO$ from the realization cocone. In each degree the module of generator differentials is stalkwise free and the lift calculation is natural under all face and degeneracy maps by the chain rule. Mapping out of the realization and taking the fibre over $\id$ therefore gives the limit of the lift spaces. Consequently the representing module is
\begin{equation}\label{eq:cotcoeq}
 \left|\,q\longmapsto R\otimes_{R_q}^{\mathbf L}
                      \Omega^1_{\rm an}(R_q)\,\right|.
\end{equation}
To identify its underlying complex, form the realization of the pairs
$(R_q,\Omega^1_{\rm an}(R_q))$. It is computed on each entry, since tensor products preserve colimits in each variable and the diagonal for a sifted colimit is final. The module in the resulting pair is \eqref{eq:cotcoeq}, by the extension of scalars adjunction for maps to a fixed pair over $R$. Its underlying complex is therefore the weight-one realization in \eqref{eq:formscomparison}. The functor taking tensor powers over the variable algebra also commutes with these realizations, by the two-sided bar construction and the same diagonal argument. The alternating idempotent in characteristic zero then computes derived exterior powers. On the free terms it gives the ordinary exterior powers on every stalk, which are precisely the higher weights in~\eqref{eq:coend}.
\end{proof}

In a dg presentation the cotangent module is
$\Omega^1_{\rm an}(P'(A))\otimes_{P'(A)} A$.
Indeed the differentials of the generators give a triangular basis on each stalk. Filtering the monomials in their differentials by the sum of the absolute degrees gives graded-free quotients with only the coefficient differential. This justifies ordinary tensor for this base change. To retain the exterior differential we use \eqref{eq:formscomparison} before base change.

\subsection{Closed lifts and change of scalars}

We make explicit the two completions used in \cite[\S\S1,6.2]{I}. With the graded mixed convention of \cite[Remarks 1.6 and 1.17]{PTVV}, put $E(p)=\mathcal D^p[p]$ with internal differential $(-1)^p\delta$. For $x$ of unshifted internal degree $i$ and $y$ of weight $q$, the shifted product is $x\star y=(-1)^{iq}xy$. The exterior derivative now has degree $-1$ and raises weight by one. For $l\geq0$ put
\begin{equation}\label{eq:window}
 C_{\le l}(p)^m=\prod_{i=0}^l E(p+i)^{m-2i},
 \qquad (Dx)_i=d_E x_i+\dd x_{i-1},\qquad x_{-1}=0 .
\end{equation}
Here $\delta$ is the internal differential on the unshifted complex. The two differentials anticommute after shifting, since the sign of $\delta$ changes at each step in weight. In total degree $m$ the internal degree of $x_i$ before shifting is $m+p-i$. A closed $p$-form of degree $j$ takes values in the space associated to
\begin{equation}\label{eq:completed}
 \left(\lim_l\lim_a \tau_{\ge -a}C_{\le l}(p)\right)[j-p],
 \qquad a,l\geq 0.
\end{equation}
For an ordinary $p$-form use $l=0$. By the space associated to a complex we mean the mapping space from the constant rank-one $k$-module into the complex in derived sheaves, also on each open by restriction. Thus a closed two-form of degree $-1$ uses the shift $[-3]$. The exterior derivative of a one-form has the specified closed lift $(\dd x,0,\ldots)$. Indeed $x\mapsto(\dd x,0,\ldots)$ defines a chain map $E(p)\to C_{\le l}(p+1)[-1]$. The shift sends the cutoff $-a$ on the source to $-a-1$ on the unshifted target, a cofinal change in the limit. The natural comparison from $(\lim_l C_{\le l}(p))[j-p]$ to~\eqref{eq:completed} is induced by the good truncations in each finite range. We use the target of this map for forms on tests. The Postnikov extension of a stack, in contrast, takes a limit over truncations of the \emph{test}. Lemma~\ref{lem:completion} relates the two operations. These constructions are functorial under pullback, using the comparison from the inverse image of a limit to the limit of the inverse images.

By filtering a finite window by weight, Proposition~\ref{prop:forms} gives a quasi-isomorphism on that window. Applying the limits in \eqref{eq:completed} proves the comparison for closed forms. No infinite product has been moved through a stalk. On a stack, a form means a homotopy coherent assignment to test points, that is, a map to the corresponding space-valued functor of tests. The assignment satisfies hyperdescent since the calculations commute with restriction to opens. Nondegeneracy of a closed two-form of degree $-1$ means that contraction with its leading term gives an equivalence $\mathbb T\to\mathbb L[-1]$ on the perfect cotangent charts, where $\mathbb T=\mathbb L^\vee$.

\begin{prop}\label{prop:scalars}
There is a natural map from the derived algebraic forms of $R$, obtained by retaining only polynomial operations, to the analytic forms. Let $A$ be a real dg test. For a real structure $\OO$, put $\OO_{\C}(U)=\OO(U_{\R})$, where $U_{\R}\subset\R^{2d}$ is the real coordinate open underlying $U\subset\C^d$. There are natural equivalences
\[
 \Phi_{\C}(A\otimes_{\R}\C)\simeq(\Phi_{\R}A)_{\C},\qquad
 \mathcal D^\bullet_{\R}(\OO)\otimes_{\R}\C
   \simeq\mathcal D^\bullet_{\C}(\OO_{\C}).
\]
They are compatible with the map from algebraic forms and with \eqref{eq:window}--\eqref{eq:completed}.
\end{prop}

\begin{proof}
In \eqref{eq:coend} restrict to affine spaces with polynomial maps and polynomial differential forms. Inclusion gives the comparison. The polynomial coend computes algebraic derived forms, since a simplicial free polynomial resolution gives the usual differentials termwise by co-Yoneda. Such a resolution is obtained by the free algebra resolution of the underlying simplicial algebra, with its split augmentation after forgetting the operations. Equivalently, the proof of \eqref{eq:unitforms} works with polynomial division by the first disk coordinate and otherwise unchanged. Apply a polynomial free resolution to the underlying algebra of $P'(A)$. Evaluation sends each generator differential to the analytic differential of its value. This identifies the comparison with the chain rule map of \cite[\S6.2]{I}, including its exterior differential.

On $A\otimes_{\R}\C$ the rule for a holomorphic function $F$ on $U$ is
\[
 F(x+iy)=(\operatorname{Re} F)(x,y)+i(\operatorname{Im} F)(x,y)
 \quad\text{for }(\bar x,\bar y)\in U_{\R}.
\]
Both functions on the right are real analytic. The same rule applied levelwise to a strict simplicial presentation $B$ gives $B\oplus iB$, the line of the complex structure obtained by restriction along $U\mapsto U_{\R}$. Normalization commutes with this finite sum and with its shuffle multiplication. A free real analytic germ at a real centre complexifies to the free holomorphic germ in the same number of variables, by separating real and imaginary Taylor coefficients. This assertion passes to arbitrary lists at a stalk by finite sublists. The label map
\[
 P'_{\R}(A)\otimes_{\R}\C\longrightarrow P'_{\C}(A\otimes_{\R}\C)
\]
commutes with the augmentations. On stalks the two sides are free resolutions of the same complex algebra, so it induces a quasi-isomorphism in every weight as in Proposition~\ref{prop:forms}. The chain rule maps agree on generator differentials. Finite sums commute with the two limits.
\end{proof}

For a complex stack $X$ its realification has value $X(\OO_{\C})$ on $\OO$. We take real parts of forms using the real linear projection in Proposition~\ref{prop:scalars}. Write $R'=R\otimes_{\R}\C$ and let $\operatorname{Res}$ forget the complex scalars. For a perfect complex $V$ over $R'$ the resulting map of $R$-modules is an equivalence
\[
 \operatorname{Res}\big(\mathbf R\mathcal{H}om_{R'}(V,R')\big)
 \longrightarrow \mathbf R\mathcal{H}om_R(\operatorname{Res} V,R),
 \qquad \varphi\longmapsto \operatorname{Re}\circ\varphi .
\] Indeed the trace pairing used here is $(z,w)\mapsto\operatorname{Re}(zw)$, with matrix $\operatorname{diag}(1,-1)$ in the basis $1,i$. The assertion follows on free modules and then on perfect complexes. This explains why realification preserves the required nondegeneracy.

\section{The two functors on analytic tests}\label{sec:functors}

We first describe the quotient near an irreducible orbit and the algebraic realization near a point of a test. Both descriptions will allow us to pass from the stalk of a family to a test on a single point. We then compare the two functors on bounded tests. The local description of the quotient will also determine how this comparison extends to unbounded tests.

\subsection{The analytic gauge quotient}

Fix a real test $T=(Z,\OO)$ and the gauge action of Section~\ref{sec:intro}. For a real analytic Banach manifold $M$ write $C_Z(M)(V)=C^0(V,M)$ on opens $V\subset Z$. In the left Kan extension $E=E_{\OO}$ of \eqref{eq:plots}, a parameter $p\colon U\to M$ contributes the composite
\[
 \OO(U)\longrightarrow C_Z(U)\xrightarrow{p\circ -} C_Z(M).
\]
These maps define the residue $E(M)\to C_Z(M)$. Denote the category of parameters and their factorizations by $\mathcal P(M)$. The constructions commute with open restriction. For a test arrow over $u\colon Z'\to Z$ one pulls the parameter values back by the given structure map. Inverse image followed by hypercompletion preserves colimits and finite limits, so these maps also give pullbacks of the zero loci and quotients in \eqref{eq:direct}.

\begin{lem}\label{lem:extension}
The functor $E$ preserves finite products. For an open $W\subset M$ of a real analytic Banach manifold it satisfies
\[
 E(W)\simeq E(M)\times_{C_Z(M)}C_Z(W).
\]
In particular analytic coordinate changes, open covers and changes of output trivialization can be applied to the homotopy zero locus in \eqref{eq:direct}.
\end{lem}
\begin{proof}
For a coordinate open the identity parameter is terminal, so $E(U)\simeq\OO(U)$. In particular $E(*)$ is terminal. For two manifolds $M,N$ consider
\[
 \mathcal P(M)\times\mathcal P(N)\longrightarrow\mathcal P(M\times N),
 \qquad(p,q)\longmapsto p\times q .
\]
This is right adjoint to taking the two projections of a parameter with its domain unchanged. In fact a factorization through $p\times q$ is a pair of factorizations through $p$ and $q$. The product functor is therefore final. The claim follows from $\OO(U\times V)\simeq\OO(U)\times\OO(V)$ and preservation of colimits by products in each variable in an $\infty$-topos.

Pulling the colimit back along $C_Z(W)\to C_Z(M)$ gives the term $\OO(p^{-1}W)$ at $p$, by \eqref{eq:open}. The restriction $\mathcal P(M)\to\mathcal P(W)$ sending $p$ to $p|_{p^{-1}W}$ is right adjoint to the inclusion by composition, so is again final. The pullback formula follows. A residue locally lands in a member of any open cover by continuity. Finally an invertible change of output trivialization over the input sends the graph of the section and the zero section to the new graph and zero section. Applying $E$ gives an isomorphism of the resulting pullback diagrams by the product formula.
\end{proof}

For a test $K$ write $h_K(T')=\Map_{\mathsf T_{\R}}(T',K)$. The stack $B\mu_r$ is the hypersheafification of the one-object groupoid with automorphism group $\mu_r$. A saturated open of configurations is an open invariant under all gauges. It cuts out an open of the quotient by requiring the residues to lie in it.

\begin{prop}\label{prop:chart}
The irreducible quotient $\mathcal Q$ is covered by saturated opens with the following presentation. For each open there are integers $d,m\ge0$, a ball $U\subset\R^d$ and an analytic map $\kappa=(\kappa_j)_{1\le j\le m}\colon U\to\R^m$. Write $i\colon Z_\kappa=\kappa^{-1}(0)\hookrightarrow U$ and let $\OO_U$ denote the ordinary analytic structure sheaf. The open is equivalent to
\begin{equation}\label{eq:chart}
 B\mu_r\times h_{K_\kappa},\qquad
 K_\kappa=\Phi_{\R}\bigl(Z_\kappa,i^{-1}\OO_U[e_1,\ldots,e_m]\bigr),
 \qquad |e_j|=-1,\quad \delta e_j=\kappa_j .
\end{equation}
The variables are graded commutative and $K_\kappa$ is bounded by $m$. On the opens of $T$, the functor $h_{K_\kappa}$ is the homotopy fibre of $\OO(\kappa)\colon\OO(U)\to\OO(\R^m)$ at zero. For $o\in Z$, let $\OO_o$ be the structure on $\{o\}$ obtained by taking stalks and evaluating residues at $o$. Then restriction gives an equivalence
\[
 \mathcal Q(\OO)_o\xrightarrow{\ \sim\ }\mathcal Q(\OO_o).
\]
\end{prop}

\begin{proof}
Let $x$ be a smooth irreducible solution and put $\mathcal G=\mathcal G_{\ell+1}$, $\overline{\mathcal G}=\mathcal G/\mu_r$. Write $\mathcal D_x$ for the derivative at the identity of $g\mapsto x\cdot g$, $\mathcal D_x^*$ for its formal adjoint in the metric of Section~\ref{sec:intro}, and $P_x=Ds_x$ for the derivative of the section. By \cite[Lemmas 2.3 and 2.4, including the proof of the latter]{I}, $\mathcal D_x^*\mathcal D_x$ is invertible, $P_x\mathcal D_x=0$, and $(P_x,\mathcal D_x^*)$ is elliptic. In particular the action map on a small open $\Sigma$ about $x$ in $x+\ker\mathcal D_x^*$ gives analytic coordinates near $(x,1)$. After shrinking $\Sigma$ we get an analytic isomorphism
\[
 \Sigma\times\overline{\mathcal G}\longrightarrow \Sigma\cdot\mathcal G,
 \qquad (y,\bar g)\longmapsto y\cdot g .
\]
Indeed, otherwise gauges identifying points of arbitrarily small slices could be chosen outside the identity neighbourhood modulo the centre. Gauge compactness in \cite[Lemma 2.3]{I} gives a subsequence converging to a stabilizer of $x$, a contradiction. The map is a local analytic diffeomorphism everywhere by translation. Its image is open, and stabilizers there are exactly the centre.

The output transported back by $g$ is independent of the lift of $\bar g$ since scalar gauges act trivially by conjugation. Thus in these coordinates the section is pulled back from $\Sigma$. The covering $\mathcal G\to\overline{\mathcal G}$ is locally a product with $\mu_r$, with analytic local sections. Lemma~\ref{lem:extension} carries these products and their open overlaps to products and overlaps in hypersheaves. It follows that $E(\mathcal G)\to E(\overline{\mathcal G})$ is a $\mu_r$-torsor. The action on the second factor is transitive locally with stabilizer $\mu_r$ at the identity. Including this object and its stabilizer into the action groupoid is fully faithful and locally essentially surjective. Its quotient is therefore $B\mu_r$, and the action on the slice and the transported witness is trivial.

The restriction of $P_x$ to the slice is Fredholm. Indeed the gauge summand in the source of $(P_x,\mathcal D_x^*)$ maps isomorphically onto the second output, with zero first output. Let $K$ and $F'$ be the kernel and image on the slice. Choose a closed complement of $K$ there, a projection $\operatorname{pr}_K$ along it and a splitting $\mathcal F_{\ell-1}=C\oplus F'$ with $C\simeq\R^m$. The map
\[
 y\longmapsto (a,b)=
   \bigl(\operatorname{pr}_K(y-x),\operatorname{pr}_{F'}s(y)\bigr)
\]
has invertible derivative at $x$. In its inverse coordinates on a product of balls $U\times W\subset K\times F'$ centred at zero the section is $(q(a,b),b)$. Define $R(a,b)\colon F'\to C$ by integrating the derivative in the second variable. The output transformation
\[
 R(a,b)=\int_0^1 D_bq(a,tb)\,\dd t,\qquad
 (v,w)\longmapsto(v-R(a,b)w,w)
\]
is analytic and invertible, and carries the section to $(\kappa(a),b)$ with $\kappa(a)=q(a,0)$. By Lemma~\ref{lem:extension}, the fibre of $E(W)\to E(F')$ at zero is terminal. This leaves exactly the claimed finite-dimensional fibre. Every zero in the slice is smooth by elliptic regularity for the gauge-fixed equation \cite[proof of Lemma 2.4]{I}. Conversely every allowed orbit meets a slice of this kind by \eqref{eq:direct}.

To see representability, fix a continuous map $h\colon Z\to Z_\kappa$. The coefficient algebra in \eqref{eq:chart} is free in the sense of Section~\ref{sec:cells}. In degree zero use the ambient coordinates with values prescribed by $i$. Their sheaf of germs from \eqref{eq:freegerm} is $i^{-1}\OO_U$, as is seen at every stalk. By the unit in \eqref{eq:unitforms} its simplicial free model has in simplicial degree $q\ge0$ these coordinates and $q$ blocks of $m$ variables of residue zero. The blocks correspond to the surjections $[q]\twoheadrightarrow[1]$. By \eqref{eq:respush} and \eqref{eq:freemarked}, mapping this level over $h$ into $\OO$ gives
\[
 X_h\times Y_0^q,\qquad
 X_h=\Gamma(Z,\OO(U))_{ih},\qquad Y_0=\Gamma(Z,\OO(\R^m))_0 ,
\]
where subscripts fix the continuous residue. This is the cosimplicial space of paths in $Y_0$ with endpoints $0$ and $\kappa(u)$ for $u\in X_h$. Indeed the two constant simplices in $(\Delta^1)_q$ give the endpoints and its $q$ nonconstant simplices index the free blocks. Precomposition of simplices either selects a block or evaluates an endpoint, by $d_1e_j=0$ and $d_0e_j=\kappa_j$ on the simplicial generators. Totalizing therefore gives
\[
 X_h\times^h_{Y_0\times Y_0} \Map(\Delta^1,Y_0),
 \qquad u\longmapsto(0,\kappa(u)),
\]
using endpoint evaluation on the path space. Reversal gives the path from the residual to zero in \eqref{eq:direct}. Any tuple with such a path has continuous residue in $i(Z_\kappa)$ and so determines $h$ uniquely. Taking the disjoint union over $h$ proves the formula on $T$ and on every open restriction.

For the stalk assertion, a continuous residue germ in a given saturated open at $o$ lies there after shrinking. The construction of $\OO_o$ respects \eqref{eq:open} for this same reason. Taking stalks preserves the finite limits in the fibre formula and gives the ordinary classifying space of $\mu_r$ on the central factor. The resulting comparison is thus an equivalence on every member of the common cover by residue opens, proving the assertion.
\end{proof}

In one such chart any other saturated open imposes an open condition on $Z_\kappa$, by evaluating its membership on the slice at $(a,0)$. Thus finite intersections are obtained by open restriction of the first chart. These are intersections inside the quotient, so the transition maps and all their compatibilities are inherited from that quotient. In a change of slices one may keep all lifts to $\mathcal G$ of the transition in $\overline{\mathcal G}$. Their composition is gauge multiplication. No global trivialization of the central gerbe is needed.

The same argument applies to any other extension to analytic Banach manifolds equipped with the same values and residues on coordinate opens, a natural residue map, finite product preservation and the open pullback formula. The universal property of the left Kan extension gives a map from $E$ to that extension. It is an equivalence on the chart expressions because the residual finite-dimensional fibre and the stabilizer are unchanged. Hence it induces an equivalence of the quotients.

\subsection{Analytification and the calculation at a stalk}\label{sec:realization}

Let $\mathrm{CAlg}_{\C}$ denote the $\infty$-category of connective commutative $\C$-algebras, with opposite the category of derived affine $\C$-schemes. For a real test $T=(Z,\OO)$ and an open $V\subset Z$, put
\[
 R_V=\Gamma(V,\OO_{\C}(\C)),\qquad
 R_o=\colim_{V\ni o}R_V\quad(o\in Z),
\]
with restriction maps in the filtered colimit. We take sections in spaces with the polynomial operations, equivalently the connective part of derived sections. In general the sections of a dg model taken term by term need not compute $R_V$.

For a presheaf $F$ on derived affine $\C$-schemes put
\begin{equation}\label{eq:analytification}
 \mathscr A(F)(T)=\Gamma\left(Z,\big[V\longmapsto F(\Spec R_V)\big]^\#\right).
\end{equation}
The formula is natural in $T$. Indeed it is precomposition with $T\mapsto\Spec R_Z$ followed by hypersheafification on the test site. To verify the latter assertion, first observe that ordinary sheafification restricts to sheafification on the opens of $T$. Covering sieves are generated up to refinement by families of opens, and their iterated intersections are the same on the two sites. Thus the successive gluing steps use the same covering families and matching diagrams. On sheaves this restriction preserves finite limits and local surjectivity on components. By applying the latter criterion also to all iterated diagonals it preserves infinitely connected maps, in particular the map to hypercompletion. It also preserves hypercomplete objects, since every open hypercover is still a hypercover on the test site. This proves the assertion. The same reasoning applies to the site of bounded tests and to complex tests. On complex tests use the line of the given structure, so restriction along complexification recovers \eqref{eq:analytification}.

Write $h_B(\Spec R)=\Map_{\mathrm{CAlg}_{\C}}(B,R)$ for $B,R\in\mathrm{CAlg}_{\C}$. Colimits in the target below are taken in hypersheaves on the test site.

\begin{prop}\label{prop:analytification}
The functor $\mathscr A$ preserves colimits and finite limits. Up to contractible choice it is the colimit-preserving extension from affine representables of
\[
 h_B\longmapsto
   \left(T\longmapsto\Gamma\left(Z,\big[V\longmapsto
           \Map_{\mathrm{CAlg}_{\C}}(B,R_V)\big]^\#\right)\right).
\]
It factors through hypersheafification for the derived \'etale topology on the affine site.
\end{prop}

\begin{proof}
Precomposition preserves limits and colimits, and hypersheafification is a left exact localization. The extension assertion follows by writing a presheaf as a colimit of representables.

The ring $\pi_0 R_o$ is local with residue $\C$ at every $o\in Z$. Indeed the real and imaginary parts of a lift with nonzero residue have invertible sum of squares. Given an \'etale cover of an affine and a map into that affine from $\Spec R_V$, fix $o\in V$. After base change, choose a member with a point over the residue at $o$, possible since $\C$ is algebraically closed. In standard \'etale coordinates the equations have invertible Jacobian in the unknowns there. Regard the finitely many coefficients as parameters. The holomorphic implicit function theorem gives a solution near their residual tuple. By Theorem~\ref{thm:tests} and Proposition~\ref{prop:scalars} we may evaluate these functions on degree-zero lifts at the stalk and reduce modulo boundaries. This gives a solution over $\pi_0R_o$ independent of the lifts. Indeed on shrinking the coordinate neighbourhood the difference of two evaluations is a sum of coordinate differences times analytic divided differences. The required open conditions persist by the residue criterion for units.

Finite presentation now gives a lift over $\pi_0 R_W$ for a smaller open $W\ni o$. The equivalence between \'etale algebras over a connective algebra and over its zeroth homotopy ring \cite[Theorem 7.5.0.6]{HA} supplies the derived lift with contractible choices over the specified ordinary lift. This proves local surjectivity on components, hence effective epimorphy. For a hypercover by coproducts of affines, matching objects at each level involve only finite limits and are preserved. The relative covering condition can be checked after pullback to representables mapping to these matching objects, since the representables generate by colimits. Hence the images are hypercovers, whose realizations are equivalences in the hypercomplete target. This proves the factorization.
\end{proof}

The proof explains the role of the implicit function theorem in this real version of the sheafification formula. For the complex and non-Archimedean analytic settings compare \cite[Lemma 3.7, Corollary 3.8 and Theorem 3.10 in the preprint]{HP}. For the rest of the paper the target of interest is $\mathscr A(\mathbf Y)$ with the stable residue condition of Section~\ref{sec:intro}. Write $\mathbf Y(R)$ for $\mathbf Y(\Spec R)$.

\begin{prop}\label{prop:stalk}
Let $Y_{\rm dir}$ denote this stable realization. For every point $o$ the following two natural maps are equivalences,
\begin{equation}\label{eq:stalk}
 Y_{\rm dir}(\OO)_o\longrightarrow\mathbf Y(R_o)^s,\qquad
 \mathbf Y(R_o)^s\longrightarrow
       \lim_{n\geq0}\mathbf Y(\tau_{\leq n}R_o)^s .
\end{equation}
The second limit is taken after passing to the one-point test.
\end{prop}

\begin{proof}
We first omit stability. We will use the same family of smooth charts twice, comparing the \v Cech nerves of two different effective epimorphisms. This avoids commuting an inverse limit with either a stalk or a geometric realization.

By \cite[Proposition 3.2 and its proof]{I}, $\mathbf B$ is a derived Artin stack locally almost of finite presentation with affine diagonal and perfect cotangent complex. For a family $E$ over $S\times V$ with $V$ derived affine, put $p\colon S\times V\to V$. Write $\End_0 E$ for trace-free endomorphisms, $Rp_*$ for derived pushforward and $(-)^H$ for the invariant direct summand. The complex of fields is
\[
 D_E^H=\big(Rp_*(\End_0 E\otimes K_S)\big)^H
\]
of Tor amplitude contained in $[0,2]$. Its dual is connective. The relative spectrum of the symmetric algebra on the dual represents the field, so $\mathbf Y\to\mathbf B$ is affine with perfect relative cotangent complex. Thus $\mathbf Y$ has affine diagonal. Pull a smooth affine atlas of $\mathbf B$ back to $\mathbf Y$ and write its members as $U_i\to\mathbf Y$. For $q\ge0$ and a list of indices $i_0,\ldots,i_q$ the mixed intersection
\[
 U_{i_0\ldots i_q}=U_{i_0}\times_{\mathbf Y}\cdots\times_{\mathbf Y}U_{i_q}
\]
is affine and smooth over $\mathbf Y$. Its classical truncation is finitely presented over $\C$, and its cotangent complex over $\C$ is perfect by transitivity. Its coordinate algebra is therefore compact in connective commutative $\C$-algebras by \cite[Definition 7.2.4.26 and Theorem 7.4.3.18(1)]{HA}.

Consider a representative $y_V\in\mathbf Y(R_V)$. Choose $U_i$ through the residual point over $o\in V$ with a specified lift there. Its pullback $W_i$ along $y_V$ is smooth and affine over $\Spec R_V$, the latter by the affine diagonal. Over $\pi_0 R_o$ choose lifts of the free coordinates in a smooth presentation, then solve the \'etale part as in Proposition~\ref{prop:analytification}. By finite presentation this gives a section over $\pi_0 R_W$ after shrinking to $W\ni o$.

This section lifts over $R_W$ without any further shrinking. Write $R_{W,n}=\tau_{\le n}R_W$. For $n>0$, $R_{W,n}\to R_{W,n-1}$ is a square-zero extension by $(\pi_n R_W)[n]$ by \cite[Corollary 7.4.1.28 and Remark 7.4.1.29]{HA}. For a partial lift $u\colon\Spec R_{W,n-1}\to W_i$ over $\Spec R_V$, the obstruction lies in
\[
 \pi_0\Map_{R_{W,n-1}}\bigl(u^*\mathbb L_{W_i/\Spec R_V},
                                      (\pi_n R_W)[n+1]\bigr)=0 .
\]
Indeed the relative cotangent module is finite projective by smoothness. Choose lifts and their identifications successively. Connective algebras converge to their Postnikov limits, and mapping out of the coordinate algebra of $W_i$ preserves these limits.

It follows that
\[
 \coprod_i\colim_{V\ni o} U_i(R_V)
       \longrightarrow\colim_{V\ni o}\mathbf Y(R_V)
\]
is surjective on connected components. The same reasoning applies over $R_o$ itself. These maps are effective epimorphisms of spaces. Filtered colimits commute with finite limits, so in each simplicial degree their \v Cech nerves compare by the maps
$\colim_{V\ni o}U_{i_0\ldots i_q}(R_V)\to U_{i_0\ldots i_q}(R_o)$.
They are equivalences by compactness. Realizing proves the first assertion without the stability condition.

For the second assertion let $(y_n)_{n\ge0}$ be a compatible point of the limit. Choose one $U_i$ through the residue of $y_0$ and lift $y_0$ over $\pi_0 R_o$ by the same smooth coordinates. The preceding obstruction calculation lifts it successively in the compatible smooth affine pullbacks along $y_n$. Consequently
\[
 \coprod_i U_i(R_o)\longrightarrow
     \lim_n\mathbf Y(\tau_{\le n}R_o)
\]
is again an effective epimorphism. Put $R_{o,n}=\tau_{\le n}R_o$. For a fixed string of indices in this \v Cech nerve, commuting the finite pullback and the tower limit gives
\[
 \lim_{n\ge0}\bigl(U_{i_0}(R_{o,n})\times_{\mathbf Y(R_{o,n})}
    \cdots\times_{\mathbf Y(R_{o,n})}U_{i_q}(R_{o,n})\bigr)
   \simeq U_{i_0\ldots i_q}(R_o),
\]
since the mixed intersection is affine. Comparison with the nerve over $\mathbf Y(R_o)$ proves the second assertion.

Finally, on ordinary charts evaluation of the linearization at $b$ gives a family of triples by \cite[Theorem B]{I}. Stability is an analytic open condition on this family by \cite[Lemma 2.8 and its proof]{I}, as one sees by locally lifting to the indicated \'etale atlas around a stable point. The residues of the finitely many local coordinates on the chosen smooth chart vary continuously. Thus stability at $o$ gives stability after shrinking, and in the tower it depends only on $y_0$. This proves both statements with the indicated restrictions.
\end{proof}

\subsection{Comparison on bounded tests}\label{sec:bounded}

Let $\mathsf T^{\rm b}_{\R}$ denote the full subcategory of tests whose structures are $n$-truncated for some finite $n$. At bound $n\ge0$ the good dg truncation is left adjoint on coefficients to the inclusion of strict objects in degrees $[-n,0]$. A strict map to such an object kills all lower degrees and the boundaries coming from degree $-n-1$, so it factors uniquely through the quotient. In the direction of tests the adjunction is reversed. Both functors preserve weak equivalences, so their unit and counit still exhibit the adjunction after localization. Truncating a strict object already in the range is the identity, giving full faithfulness of the inclusion. Allowing the bound to increase gives the full bounded subcategory, since any two bounded objects are in a common bound and localization commutes with this filtered union. Thus Theorem~\ref{thm:tests} identifies this subcategory with the bounded localization used in \cite{I}.

Use $\Sol_I$ and $Y_I$ for the two functors in \cite[Theorem C]{I}. We record exactly how that theorem enters here.

\begin{prop}\label{prop:bounded}
On a bounded dg test $(Z,A)$ there are natural equivalences of hypersheaves on $Z$
\begin{equation}\label{eq:bounded}
 \mathcal Q(\Phi_{\R} A)\simeq\Sol_I(A)
 \xrightarrow{\ \sim\ }Y_I(A)\simeq Y_{\rm dir}(\Phi_{\R} A).
\end{equation}
The middle equivalence is that of \cite[Theorems C and D]{I}.
\end{prop}

\begin{proof}
For the last comparison, $Y_I$ on bounded tests uses termwise sections of $A\otimes_{\R}\C$ before hypersheafifying. These map to the connective derived sections and induce the same algebra at a stalk. This follows by using the zigzag \eqref{eq:unitzig} on the underlying polynomial algebras and taking stalks before and after sheafification. Equivalently, the presheaf of termwise sections maps to its localization at stalkwise quasi-isomorphisms, whose value on a given open is the connective derived section algebra. The two stalk computations, \cite[\S4.1]{I} and Proposition~\ref{prop:stalk}, identify the comparison as an equivalence. This argument does not assert equality of the two section algebras on each open.

For the first comparison, we start with a bounded finite chart as in \cite[\S4.1]{I}. Its degree-zero algebra is locally a quotient of analytic functions on a ball by finitely many equations, its negative terms are finitely presented over degree zero, and it is restricted to the common zero set of the equations and the degree-zero boundaries. First suppose that $J=\ker(A\to H^0 A)$ is nilpotent. Use the closed polynomial simplex presentation \eqref{eq:simplex}. For an analytic parameter $p\colon U\to M$ evaluation on a closed tuple gives a closed $M$-valued simplex in the sense of \cite[\S1]{I}. In an affine coordinate neighbourhood one uses an analytic lift of the reduction, followed by the finite Taylor expansion in $J$. Changing the lift gives the same value by Taylor composition. A tuple need only land in $U$ on residues. The assertion is local there. This construction commutes with parameter maps and with the gauge action.

Here are the coefficient and sign conventions for the comparison. In a local presentation $A^0=\OO_B/\mathfrak a$ on a ball $B$, all ambient sheaves being restricted to the chart, put $\mathcal A_F=\OO_B(F)/\mathfrak a\OO_B(F)$ for a real Banach space $F$. Here $\OO_B(F)$ denotes analytic $F$-valued functions. For $a\in\Z$ and $q\ge0$ set
\[
 P^a_q(F)=
 \bigl(\Omega_{\rm poly}(\Delta^q)\otimes_{\R} A\bigr)^a
                  \otimes_{A^0}\mathcal A_F,\qquad
 Z^a_q(F)=\ker\bigl(\partial\colon P^a_q(F)\to P^{a+1}_q(F)\bigr),
\]
where $\partial(\xi\otimes u)=\dd_\Delta\xi\otimes u+
(-1)^{|\xi|}\xi\otimes\delta u$ before extension by $\mathcal A_F$. The operator $\dd_\Delta$ is the simplex differential. Exactness for the finite coefficient modules and the Taylor rule for changing lifts are proved in \cite[\S4.2, especially Lemma 4.2]{I}. Thus ambient evaluations, local exponential coordinates for the gauges and the preceding parameter maps agree on overlaps. In particular they yield a product-preserving comparison from $E$ to the closed simplex model by the colimit in \eqref{eq:plots}. It is an equivalence on coordinate opens by Lemma~\ref{lem:simplex}.

For the output $F=\mathcal F_{\ell-1}$ consider the simplicial map
\[
 -\partial\colon P^{-1}_\bullet(F)\longrightarrow Z^0_\bullet(F).
\]
At each stalk this is a Kan fibration with contractible source. A contraction multiplies a form in degree $q$ by $\sum_{0\le i\le q,\ \lambda(i)=1}t_i$ for an order-preserving map $\lambda\colon[q]\to[1]$. To lift a horn, first extend the prescribed forms using the Kan property of a simplicial vector space. The error is closed and vanishes on the horn. Linear contraction to the vertex opposite the missing face preserves every face in the horn. Integration along it gives a polynomial primitive vanishing on the horn, so one can correct the extension. At a vertex the image consists of boundaries, hence the image is precisely the component of zero.

Consequently the pullback along the closed section computes the homotopy zero locus, with closed input $v$ and witness $\eta$ satisfying
\[
 \partial v=0,\qquad \partial\eta=-s(v).
\]
For a path parameter $t$ the corresponding closed path from $s(v)$ to zero is
$(1-t)s(v)+\dd t\,\eta$. This follows by applying the total differential with the path forms on the left. Equivalently this formula gives a map from the contractible fibration above to paths ending at zero, over evaluation at the initial endpoint, by setting $s(v)=-\partial\eta$. Polynomial paths give simplicial homotopies by pullback along simplices. In the coordinates of \eqref{eq:chart} the reversed path has expression $t\kappa-\dd t\,\eta$, so $e_j$ corresponds to $-\eta_j$.

Closed gauges act by conjugation on $\eta$ and on this path. The comparison therefore gives a natural zigzag on quotients before any slice is chosen. The diagonal nerve of \cite[\S1.2]{I} computes the realization of the same simplicial action groupoid. In a saturated open the Taylor model admits every coordinate change and inverse used in Proposition~\ref{prop:chart}, by composition of analytic substitutions. The output transformation is closed when evaluated on a closed input, so it carries a witness to the transformed witness. Both quotients reduce to the same finite-dimensional fibre times $B\mu_r$, on which the comparison is an equivalence. This proves the nilpotent case.

Next take a general bounded finite chart and put $A_p=A/J^p$ for $p\ge1$. The map
\[
 \mathcal Q(\Phi_{\R}A)\longrightarrow
      \lim_{p\ge1}\mathcal Q(\Phi_{\R}A_p)
\]
is an equivalence by \cite[Proposition 4.1]{I}. Indeed this functor is compatible with open restrictions and inverts quasi-isomorphisms by Theorem~\ref{thm:tests}. Locally the cited proof interleaves the powers with a decreasing sequence of acyclic differential ideals. The two subsequences are coinitial for limits and the quotients by the acyclic ideals are equivalent to $A$. Each $A_p$ has $H^0 A_p=H^0 A$ with nilpotent augmentation ideal. Applying the preceding comparison levelwise identifies the limit with $\Sol_I(A)$. The map is natural because its definition uses only the powers of $J$.

Finally, for a strict bounded test $(Z,A)$ write $T_V=(V,A|_V)$ for $V\subset Z$ open. As in \cite[\S5.3]{I}, form the hypersheafification of
\[
 V\longmapsto \colim_{T_V\to C}\mathcal Q(\Phi_{\R} C),
\]
where $C$ ranges over bounded finite tests, the arrows are strict and a factorization $T_V\to C'\to C$ acts by pullback from $C$ to $C'$. Here the value at a test denotes sections on its entire base. This extension is equivalent to $\Sol_I(A)$ by the finite comparison. It maps to $\mathcal Q(\Phi_{\R} A)$ by pullback.

At $o\in Z$, the germ calculation of \cite[\S5.3]{I} replaces the index by the filtered category of pointed chart germs $(C,c)$ receiving the test germ, and the values by their stalks at $c$. In detail, shrinking the chart at $c$ is itself a refinement. Products give common refinements, and parallel maps are equalized by imposing equality on the finitely many generators and on their differentials. One may first truncate each coefficient chart at the bound of $A$. Every coefficient germ is then represented using one generator and its differential, and equality of two representatives can be imposed by a further finite quotient. Thus the filtered colimit of the coefficient germs is $A_o$. The line comparison of Theorem~\ref{thm:tests} identifies the colimit of their structures with $\Phi_{\R}(A_o)$, since filtered colimits commute with homology and \eqref{eq:open} selects the appropriate residues. By Proposition~\ref{prop:chart}, over each saturated open the quotient of a germ uses only finite limits of these values and the fixed factor $B\mu_r$. The refinement maps preserve the residue, so one may restrict to that open throughout the colimit. Filtered colimits commute with these limits, proving the stalkwise equivalence and hence \eqref{eq:bounded}.
\end{proof}

\section{The correspondence on unbounded tests}\label{sec:correspondence}

The two uses of boundedness in the argument have different roles. Bounded presenting objects determine maps \emph{out of} the quotient. Convergence on one-point tests lets us decide whether such a map is an equivalence. Neither assertion requires convergence of a Postnikov tower on an arbitrary topological space.

\subsection{Extending a map and detecting an equivalence}

Let $i_{\rm b}\colon\mathsf T^{\rm b}_{\R}\hookrightarrow\mathsf T_{\R}$ be the inclusion and write $i_{\rm b}^*$ for restriction of functors. Write $\Map(X,F)$ for the space of natural transformations of hypersheaves of spaces on the test site.

\begin{lem}\label{lem:detect}
Suppose $X$ belongs to the subcategory generated under colimits by hypersheafifications of representables of bounded tests. Then for every hypersheaf $F$ the map
\begin{equation}\label{eq:mapout}
 \Map(X,F)\longrightarrow\Map(i_{\rm b}^*X,i_{\rm b}^*F)
\end{equation}
is an equivalence. In particular this assertion holds for $X=\mathcal Q$.
\end{lem}

\begin{proof}
Restriction to bounded tests preserves colimits. Indeed a colimit is formed objectwise and then hypersheafified, and on a bounded test all opens are still bounded. As explained after \eqref{eq:analytification}, the hypersheafification on these opens is unchanged by restriction. For the hypersheafification of a bounded representable, both sides are evaluation at the representing test by Yoneda and full faithfulness of the inclusion. Mapping out converts colimits into limits, which proves the first assertion.

By Proposition~\ref{prop:chart}, every member of the saturated open cover has this property. Indeed the group nerve presents \eqref{eq:chart} as the realization of
\[
 [q]\longmapsto\coprod_{(g_1,\ldots,g_q)\in\mu_r^q}h_{K_\kappa}.
\]
The outer faces delete the first or last entry, inner faces multiply neighbours and degeneracies insert the identity. The chart factor is unchanged. A finite intersection of members of the cover is open in the first member and is determined by ordinary residues. In that member restrict the bounded chart to the corresponding open, or cover the open by smaller such restrictions. These terms still have the property. The \v Cech realization of the cover gives the claim for $\mathcal Q$.
\end{proof}

\begin{proof}[Proof of the stack assertion in Theorem~\ref{thm:kh}]
Apply Lemma~\ref{lem:detect} to the comparison \eqref{eq:bounded}, transported across $\Phi_{\R}$. We obtain a natural map
$\gamma\colon\mathcal Q\to Y_{\rm dir}$ with contractible space of extensions of the given map. On ordinary points it gives the cut and field specified in the theorem, by \cite[Theorems A--C]{I}. The nilpotent comparison of Proposition~\ref{prop:bounded} acts identically on scalar gauge arrows and the correspondence of \cite[Theorem C]{I} retains these arrows. This gives the stated identification of the centre, also for families since the scalar action can be checked on the charts and their bounded overlaps.

For a one-point test $P=(\{o\},\OO_o)$ the values of its structure are spaces and converge to their Postnikov limits. To use this for $\mathcal Q$, work over the ordinary groupoid of residue solutions and gauges. Every stage maps there, compatibly with truncation. Restriction to a saturated open of that groupoid is a pullback, so it commutes with the tower limit. In this open the fibre formula of \eqref{eq:chart} is a finite limit, and the tower of central factors is constant. Thus $\mathcal Q(P)\simeq\lim_n\mathcal Q(P_{\le n})$. On the other side the polynomial algebra of the complexified line of $P_{\le n}$ is $\tau_{\le n}R_o$ by finite product preservation of truncation. Proposition~\ref{prop:stalk} therefore gives convergence of $Y_{\rm dir}$ on $P$. Since $\gamma(P_{\le n})$ is an equivalence for every $n\ge0$, naturality gives the same conclusion for $\gamma(P)$.

For general $T=(Z,\OO)$ and $o\in Z$, pull back along the natural arrows $P\to T|_V$ for $V\ni o$. Taking the colimit over these neighbourhoods gives the vertical maps in the commutative square
\[
\begin{array}{ccc}
 \mathcal Q(\OO)_o &\xrightarrow{\ \gamma_o\ }& Y_{\rm dir}(\OO)_o\\
 \big\downarrow &&\big\downarrow\\
 \mathcal Q(\OO_o)&\xrightarrow{\ \gamma(\OO_o)\ }&Y_{\rm dir}(\OO_o).
\end{array}
\]
The vertical maps are equivalences by Propositions~\ref{prop:chart} and~\ref{prop:stalk}. We have just proved that the lower map is an equivalence. Thus $\gamma$ is a stalkwise equivalence of hypersheaves on $Z$, as required.
\end{proof}

The same reasoning applies to comparisons between Sobolev orders and choices of reference frames with prescribed bounded comparison as in \cite[Theorem D]{I}. Each gauge quotient satisfies \eqref{eq:mapout}, so the compositions, the homotopies comparing them with identities and the higher compatibilities extend along the same equivalences of mapping spaces. The assertion is relative to the specified comparison on bounded tests. It imposes no contractibility condition on the space of self-equivalences of the quotient.

\subsection{The primitive and the closed lift}

\begin{proof}[Proof of the form assertion in Theorem~\ref{thm:kh}]
The spaces of forms in Section~\ref{sec:forms} provide targets for \eqref{eq:mapout}. We first use \eqref{eq:completed}. Recall the bounded comparison of \cite[Theorems D and E, (6.4)]{I}. In a stationary frame on the cut, the reference bundle has Dolbeault operator $\bp_0$ and gluing $h\colon E\to f^*E$. The spatial variables are invariant under $u\mapsto h^{-1}f^*u\,h$. They consist of a trace-free perturbation $\beta$ of total degree one and an $\End_0 E\otimes K_S$-valued field $\Psi$ of total degree zero. Total degree adds the simplex, coefficient and Dolbeault degrees, with $K_S$ of degree zero. Put $D'=\partial+\bp_0+\beta$ with the signs for the tensor differential, so $(D')^2=0$ and $[D',\Psi]=0$. On ordinary metric representatives the pair is $(\bp_{A_S},B^{2,0}/\sqrt2)$. For a split square-zero extension, dots denote the components in its ideal at fixed time in a frame extended from the base. The functional on the stationary representatives is
\begin{equation}\label{eq:primitive}
 \lambda_5(\dot\beta,\dot\Psi)=
 \frac1L\operatorname{Re}\int_0^L\int_S
          \tr\bigl(\Psi\,\dot\beta(t)\bigr)\,\dd t.
\end{equation}
Multiply with test coefficients on the left and integrate the component of Dolbeault degree two, including the witness components. This leaves total simplex and coefficient degree $-1$. Stationarity makes the integrand independent of $t$. Descent for changes of frame and the exact correction on passing to critical coordinates are those of \cite[\S\S6.3--6.4, (6.6)]{I}. Applying the functional to the universal substitution $a\mapsto(a,\dd a)$ on the free resolution, as in \cite[\S6.2, (6.2)]{I}, gives the bounded one-form.

Write $\lambda_{\mathbf Y}$ for the tautological one-form, and $\lambda_{\mathbf Y}^{\rm an}$ for its evaluation followed by the chain rule map of Proposition~\ref{prop:scalars}. This evaluation is defined on \eqref{eq:analytification} by first applying the form to each affine point and then using hypersheafification. In detail, for $V\subset Z$ let $\underline{R_V}$ denote the constant algebra sheaf on $V$. The counit $\underline{R_V}\to\OO_{\C}(\C)|_V$ induces the map on algebraic forms before applying the analytic chain rule. For the comparison from termwise sections in Proposition~\ref{prop:bounded} the composite is evaluation of those sections, by the same adjunction. By \eqref{eq:formscomparison} and Proposition~\ref{prop:scalars}, the comparison of \cite[Theorem E]{I} gives a path on bounded tests from \eqref{eq:primitive} to the pullback of $\operatorname{Re}\lambda_{\mathbf Y}^{\rm an}$ by \eqref{eq:bounded}. Apply \eqref{eq:mapout} to degree $-1$ one-forms, closed two-forms and the exterior derivative between them. The equivalences of mapping spaces are natural in the target. In particular they identify path spaces between the specified endpoints and commute with $x\mapsto(\dd x,0,\ldots)$. Hence the primitive, the path and its closed lift extend together up to contractible choice. In particular
\[
 \omega_5=\dd\lambda_5\simeq\gamma^*\operatorname{Re}
                            (\dd\lambda_{\mathbf Y}^{\rm an})
\]
holds with the homotopies in all weights.

For completeness, the comparison also determines the forms without Postnikov completion of the individual windows. It suffices to compare the two targets on the representing objects of the cover in Lemma~\ref{lem:detect}, including all intersections. Write $R$ for the dg algebra in \eqref{eq:chart}, $i$ for its zero-set inclusion and $\Omega^1_U$ for the ordinary sheaf of analytic one-forms. There the analytic cotangent complex is the total module
\begin{equation}\label{eq:chartcot}
 \left[\bigoplus_{j=1}^m R\,\dd e_j\longrightarrow
             R\otimes_{i^{-1}\OO_U} i^{-1}\Omega^1_U\right],
       \qquad \dd e_j\longmapsto\dd\kappa_j .
\end{equation}
The generators on the left have degree $-1$, and both terms keep the coefficient differential. This follows either by the free calculation of Proposition~\ref{prop:cot} or by prescribing lifts of the coordinates and the null homotopy. The central torsor is unchanged by a split square-zero extension since the underlying space is unchanged. Thus it contributes no infinitesimal term. On these charts $R$ lies in degrees $[-m,0]$ and a weight $p$ exterior power of \eqref{eq:chartcot} lies in degrees $[-m-p,0]$. In total degree $q$ the $i$th summand of~\eqref{eq:window} has internal degree $q+p-i$ in weight $p+i$. Thus
\[
 -m-p-i\le q+p-i\le0,\quad 0\le i\le l
 \qquad\Longrightarrow\qquad -m-2p\le q\le l-p .
\]
In particular each finite window is bounded. Its map to the completion in cohomological degree is therefore an equivalence on these tests. Taking the limit over windows and then mapping out of the cover gives the asserted comparison. The argument uses this property of the presenting charts alone.

It remains to check nondegeneracy. The complex \eqref{eq:chartcot} is perfect and its dual represents the tangent on the chart. Under $\gamma$, naturality on split square-zero extensions identifies these variations with those of $Y_{\rm dir}$. To see the algebraic calculation explicitly, let $y$ be the associated family, let $M$ be a connective module over the chart and put $M_{o,\C}=M_o\otimes_{\R}\C$ at a point $o$. Write $y_o$ for the induced point of $\mathbf Y(R_o)$. By \eqref{eq:stalk} for the extension and its base, the stalk of the space of marked lifts is
\[
 \hofib_{y_o}\bigl(\mathbf Y(R_o\ltimes M_{o,\C})\to\mathbf Y(R_o)\bigr)
   \simeq \Map_{R_o}\bigl(y_o^*\mathbb L_{\mathbf Y},M_{o,\C}\bigr).
\]
Stability is unchanged on the extension. The identification is the algebraic cotangent property and respects changes of representative. In particular the leading pairing on an ordinary point is the one of \cite[Theorem E and \S6.2]{I}. Indeed on two split summands their projections are analytic derivations by the first Taylor formula, so the comparison of forms preserves evaluation on the two variations. The real pairing is perfect by the duality after Proposition~\ref{prop:scalars}.

The cone of contraction $\mathbb T\to\mathbb L[-1]$ on the chart is perfect and has zero fibre over every residue field. At each stalk first tensor with $H^0R$ over $R$. A perfect complex over the resulting local ring with zero residue fibre vanishes, as one sees by cancelling unit entries of a finite free representative. Reduction to $H^0R$ detects vanishing here, since the highest nonzero cohomology of a bounded-above module over a connective algebra survives this reduction. This proves the equivalence on the chart and hence nondegeneracy.
\end{proof}

\subsection{The second extension from bounded tests}

For a hypersheaf $F_0$ on the bounded site and any test $T=(Z,\OO)$ let
\[
 (\mathcal R F_0)(T)=\lim_{n\geq0} F_0(T_{\le n}),
 \qquad T_{\le n}=(Z,\tau_{\le n}\OO).
\]
For a hypersheaf $F$ on all tests put $F^{\mathrm P}=\mathcal R i_{\rm b}^*F$. The maps $T_{\le n}\to T$ induce the comparison $\eta_F\colon F\to F^{\mathrm P}$. We call $F$ Postnikov continuous if $\eta_F$ is an equivalence.

\begin{lem}\label{lem:completion}
The functor $\mathcal R$ is fully faithful and right adjoint to $i_{\rm b}^*$. The targets for forms and closed forms using \eqref{eq:completed} are Postnikov continuous.
\end{lem}
\begin{proof}
Truncation commutes with open restriction, so the formula defines a hypersheaf. We exhibit the two directions of the equivalence
\[
 \Map(G,\mathcal R F_0)\simeq\Map(i_{\rm b}^*G,F_0)
\]
for a hypersheaf $G$ on all tests. Restrict to bounded tests and use the equivalence $i_{\rm b}^*\mathcal R F_0\simeq F_0$ given by the eventually constant tower. Conversely a transformation $\alpha\colon i_{\rm b}^*G\to F_0$ gives the cone
\[
 G(T)\longrightarrow G(T_{\le n})\xrightarrow{\alpha(T_{\le n})}F_0(T_{\le n})
 \qquad(n\ge0).
\]
Restriction of this cone recovers $\alpha$. For the other composite, restriction of $(\mathcal R F_0)(T)$ to $T_{\le n}$ identifies with the $n$th projection, since $(T_{\le n})_{\le m}\simeq T_{\le\min(n,m)}$. Naturality along all $T_{\le n}\to T$ thus identifies the reconstructed cone with the original one. This works with any parameter space. It proves the right Kan extension formula, and the equivalence of the counit gives full faithfulness. In particular $(\mathcal R F_0)^{\mathrm P}\simeq\mathcal R F_0$ via the comparison.

For forms choose a dg presentation $A$ of the test and let $A_{\langle n\rangle}=\tau_{\ge -n} A$ for $n>0$. The resolutions $P'(A)$ and $P'(A_{\langle n\rangle})$ have identical labels and differentials in degrees strictly greater than $-n$. The inductive rule for adding a generator uses only its own degree in the input algebra and higher degrees of the earlier resolution. All generator degrees are nonpositive. A monomial containing a generator of degree $\le -n$ or its exterior differential therefore has degree $\le -n$. Thus the same agreement holds for free forms in any fixed weight, including the exterior maps. In \eqref{eq:window} the unshifted degree in summand $i$ of total degree $m$ is $m+p-i$. For fixed $p,l,a\ge0$ choose $n$ so that $-a-1+p-l>-n$. For $0\le i\le l$ and $m\ge-a-1$ the unshifted degree is then greater than $-n$. By \eqref{eq:formscomparison} the projection therefore gives an equivalence on the finite windows after $\tau_{\ge -a}$, with the extra term accounting for boundaries. It follows that
\[
 \lim_n\lim_l\lim_a\tau_{\ge-a} C_{\le l}(p)(A_{\langle n\rangle})
     \simeq\lim_l\lim_a\tau_{\ge-a} C_{\le l}(p)(A).
\]
Only limits were interchanged. Apply the prescribed shifts and mapping space functor, taking $l=0$ alone for a single weight.
\end{proof}

\begin{proof}[Proof of the comparison assertions of Theorem~\ref{thm:post}]
By Theorem~\ref{thm:tests}, taking the inverse limit of \eqref{eq:bounded} on good truncations gives the comparisons $\mathcal Q^{\mathrm P}\circ\Phi_{\R}\simeq\Sol_I$ and $Y_{\rm dir}^{\mathrm P}\circ\Phi_{\R}\simeq Y_I$ with their actual transition maps. In particular $\gamma^{\mathrm P}$ is the limit of the bounded comparisons of \cite[Theorem C]{I}. The comparison of primitives gives the same identification of their closed lifts by Lemma~\ref{lem:completion}. If the structure itself is the limit of its truncations, apply \eqref{eq:chart} over each common saturated open to identify $\mathcal Q$ with $\mathcal Q^{\mathrm P}$ there. Theorem~\ref{thm:kh} gives the same conclusion for $Y_{\rm dir}$. For a Postnikov continuous target $F\simeq\mathcal R i_{\rm b}^*F$ the adjunction of Lemma~\ref{lem:completion} identifies precomposition by $\eta_{\mathcal Q}$ with precomposition by its restriction, an equivalence on bounded tests. This proves the first equivalence in
\begin{equation}\label{eq:postmapping}
 \Map(\mathcal Q^{\mathrm P},F)
    \longrightarrow\Map(\mathcal Q,F)
    \longrightarrow\Map(i_{\rm b}^*\mathcal Q,i_{\rm b}^*F).
\end{equation}
The second follows from Lemma~\ref{lem:detect}, even without continuity of $F$.
\end{proof}

\subsection{Infinitesimal deformations and Postnikov completion}\label{sec:rigid}

\begin{proof}[Proof of the criterion in Theorem~\ref{thm:post}]
It suffices to test the canonical map $\eta_{\mathcal Q}$. Indeed, any
natural equivalence $e\colon\mathcal Q\xrightarrow{\sim}\mathcal Q^{\mathrm P}$
satisfies
\[
 e^{\mathrm P}\eta_{\mathcal Q}\simeq\eta_{\mathcal Q^{\mathrm P}}e .
\]
The right side is an equivalence by Lemma~\ref{lem:completion}, as is
$e^{\mathrm P}$. This argument allows $e$ to permute the ordinary points.
By $\gamma$ and $\gamma^{\mathrm P}$, the same criterion decides whether
the two sides of Theorem~\ref{thm:kh} are naturally equivalent when only
one of them is completed.

Choose a smooth representative $x$ of an irreducible solution. No smoothness of the moduli space at its class is assumed. Use the chart constructed in the proof
of Proposition~\ref{prop:chart}. Its coordinates range over a ball about
zero in $K=\ker P_x\cap\ker\mathcal D_x^*$. The derivative of the reduced
equation is the projection of $P_x|_K$ to the cokernel, so
$\kappa(0)=0$ and $D\kappa(0)=0$. By~\eqref{eq:chartcot} the tangent
complex at $x$ is $[K\xrightarrow{0}C]$ in degrees zero and one, where
$C$ is the cokernel on the slice. Thus the slice identifies $K$ with $V_x$, and
Theorem~\ref{thm:kh} identifies $C$ with $V_x^\vee$ by the shifted
symplectic pairing. In particular the numbers of coordinates and
equations are both $d_x$.

Suppose first that $V_x=0$ for every $x$. Each of these saturated opens
is then $B\mu_r$. For any test $T=(Z,\OO)$, work in hypersheaves on $Z$
and pull back the cover of $\mathcal Q(\tau_{\le0}\OO)$ by these opens
along reduction. Membership in a saturated open depends only on the
residues, so each pullback to $\mathcal Q(\OO)$ or to any
$\mathcal Q(\tau_{\le n}\OO)$ gives the same stack of $\mu_r$-torsors
on $Z$. All transition maps preserve the torsor. Pullback over
$\mathcal Q(\tau_{\le0}\OO)$ commutes with the tower limit, so
$\eta_{\mathcal Q}$ is an equivalence on this cover and hence by descent
on $T$. Conversely, an open neighbourhood equivalent to $B\mu_r$
has zero tangent complex. In particular reduction on torsors over
$\R[\epsilon]/(\epsilon^2)$ is an equivalence since the base space is
unchanged. Thus (iv) implies (iii).

For the converse to the continuity assertion we construct one square-zero test that works at every
$x$. The distinction between hypercompleteness and Postnikov convergence
already occurs on products of spheres
\cite[Examples 2.15--2.16]{Haine}. For products of shifted constant
sheaves see also \cite[Remark 7.2]{Scholze}. Here we use disjoint clopen
spheres to compute the discrepancy at a single stalk.

Let $Z$ be the one-point compactification of $\coprod_{m\ge1}S^m$, with
added point $\infty$. Write $j_m\colon S^m\hookrightarrow Z$ for the
inclusions and $\underline{\R}$ for the locally constant real sheaf. Put
\[
 M=\bigoplus_{m\ge1}j_{m!}\underline{\R}[m],\qquad
 A=\underline{\R}_Z\ltimes M
\]
with zero differential and first-order Taylor substitution. The additive
ideal space $D_M$ is the fibre over zero of
$\Phi_{\R}(A)(\R)\to\underline{\R}_Z$. A strict simplicial model before
hypersheafification is $\underline{\R}_Z\ltimes\Gamma_{\rm DK}M$, since
normalization with the shuffle product recovers $A$. Thus $D_M$ is the
hypersheafification of $\Gamma_{\rm DK}M$. Its stalk at $\infty$ is
contractible, since $M_\infty=0$ and hypersheafification preserves stalks.

Write $\widehat D_M=\lim_n\tau_{\le n}D_M$. The $n$th truncation is
the finite product of $j_{m*}K(\R,m)$ for $1\le m\le n$, where
$K(\R,m)$ is the Eilenberg--Mac Lane sheaf on $S^m$. Indeed, truncation
retains just these summands of $M$, and $j_{m!}=j_{m*}$ on modules since
each sphere is clopen. Hence $\widehat D_M$ is the product over all $m$.
The opens $V_N=\{\infty\}\cup\coprod_{m>N}S^m$ for $N\ge0$ are cofinal
among the neighbourhoods of $\infty$, since a compact subset of the
disjoint union meets only finitely many spheres. Taking sections of the
product and then the filtered colimit that deletes initial entries gives
\begin{equation}\label{eq:tail}
\begin{aligned}
 \pi_0\Gamma(V_N,\widehat D_M)
    &\simeq\prod_{m>N}H^m(S^m;\R),\\
 \pi_0\big((\widehat D_M)_\infty\big)
    &\simeq\left(\prod_{m\ge1}\R\right)\big/\left(\bigoplus_{m\ge1}\R\right).
\end{aligned}
\end{equation}
For $i>0$ and $N\ge i$ we have
\[
 \pi_i\Gamma(V_N,\widehat D_M)
     \simeq\prod_{m>N}H^{m-i}(S^m;\R)=0 .
\]
Translation gives the same calculation at any base point. Thus the
completed ideal has discrete stalk at $\infty$.

Fix the constant solution $x$ over $\underline{\R}_Z$. Mark a lift by
specifying an identification of its reduction with $x$. In hypersheaves
on $Z$ the space of such lifts is
\begin{equation}\label{eq:markedlinear}
 \hofib_x\bigl(\mathcal Q(\Phi_{\R}A)\longrightarrow
               \mathcal Q(\Phi_{\R}\underline{\R}_Z)\bigr)
   \simeq D_M^{\,d_x}\times(\Omega D_M)^{d_x},
\end{equation}
where $\Omega$ denotes loops based at zero. Indeed, reduction acts by
the identity on the factor $B\mu_r$ in~\eqref{eq:chart}, so its marked
fibre there is contractible. By~\eqref{eq:open} the lifts of the chart
coordinates form $D_M^{\,d_x}$. On the ideal the equation sends $u$ to
$D\kappa(0)u=0$ in every simplicial degree. Thus a witness is a loop at
zero in each output coordinate. This calculation applies even if
$\kappa$ has nonzero terms of higher order.

The same formula holds at every truncation with $\tau_{\le n}D_M$ in
place of $D_M$, compatibly with the projections. Taking the limit of
these fibres gives~\eqref{eq:markedlinear} for $\mathcal Q^{\mathrm P}$
with $\widehat D_M$ in place of $D_M$. Now take stalks at $\infty$.
The direct marked fibre has contractible stalk. The completed one has
discrete stalk, since the based loop space of a discrete space is
contractible. Its group of components is the product of $d_x$ copies
of the group in~\eqref{eq:tail}. If $d_x>0$, the fibres differ. An equivalence
$\eta_{\mathcal Q}$ would identify them on every open by naturality for
reduction. In fact the discrepancy is visible already on $Z$. In one
coordinate choose a generator of $H^m(S^m;\R)$ for each $m\ge1$, using
$V_0=Z$ in~\eqref{eq:tail}. With the other coordinates zero and the
constant witness, this gives a completed global marked lift with nonzero
germ at infinity. Every direct marked lift has zero germ there. This
proves the converse.
\end{proof}

Whenever some $d_x>0$, the first map of~\eqref{eq:postmapping} fails
to be surjective on components for $F=\mathcal Q$. Indeed, if the
identity extended to $\rho\colon\mathcal Q^{\mathrm P}\to\mathcal Q$,
then $\rho\eta_{\mathcal Q}\simeq\id$. Taking the Postnikov continuous
target $\mathcal Q^{\mathrm P}$ in~\eqref{eq:postmapping} would then give
$\eta_{\mathcal Q}\rho\simeq\id$ as well, contrary to the criterion.

\begin{example}\label{ex:surface}
Take a smooth projective curve $\Sigma$ of genus two,
$S=\Sigma\times\mathbb P^1$ with a product polarization, $f=\id$, $r=2$
and trivial determinant and lifts. Take $G$ trivial. Use the presentation
$\prod_{i=1}^2[a_i,b_i]=1$ of the surface group, with
$[a,b]=aba^{-1}b^{-1}$. Identifying $\mathrm{SU}(2)$ with the unit
quaternions, assign
\[
 (a_1,b_1,a_2,b_2)\longmapsto
   (\mathbf i,\mathbf j,\mathbf j,\mathbf i).
\]
Both commutators are $-1$, and a unit quaternion commuting with both
$\mathbf i$ and $\mathbf j$ is real. Hence the centralizer is $\mu_2$.
Write $A$ for the resulting flat connection and its pullback to $S$. With
trivial time transport and $B=0$ both entries of~\eqref{eq:hw} vanish,
giving an irreducible solution $x$.

Let $\mathcal L$ be its rank-three real adjoint local system. On $\Sigma$
irreducibility and duality give $H^0=H^2=0$. The Euler characteristic
with coefficients is $3(2-2\cdot2)=-6$. The product formula therefore gives
\[
 \dim_{\R}H^1(S,\mathcal L)=6,\qquad H^2(S,\mathcal L)=0.
\]
To identify the tangent kernel directly, write $d_A^+$ for self-dual
projection after the spatial covariant derivative. In temporal gauge on
the cut write $w=(a,b)$ for a spatial connection and self-dual form
variation. By~\eqref{eq:hw} the evolution operator is
$J(a,b)=(d_A^*b,2d_A^+a)$, symmetric for the weighted spatial metric.
Varying the end identification gives $w(L)-w(0)=(d_A\xi,0)$ for a
trace-free skew-Hermitian gauge parameter $\xi$. Flatness gives
$J(d_A\xi,0)=0$. The derivative of the quadratic potential
$\tfrac12\langle Jw,w\rangle$ along $\partial_t w=Jw$ is $\|Jw\|^2$,
and the potential takes equal values at the ends since $J$ kills
infinitesimal gauge vectors. Thus $w$ is stationary. The remaining
infinitesimal end gauge is parallel and hence zero. Modulo
time-independent gauges impose $d_A^*a=0$. Now $d_Aa$ is closed,
anti-self-dual and exact, so is zero. The self-dual $b$ with $d_A^*b=0$
is harmonic and hence zero. Thus $V_x\simeq H^1(S,\mathcal L)$ and
$d_x=6$. Applying~\eqref{eq:markedlinear} with $\widehat D_M$ gives the
sixth power of the group in~\eqref{eq:tail} as the group of components
of the completed marked stalk.

In fact the minimal $\kappa$ here vanishes near the origin. On the curve
the differential at zero of $\alpha\mapsto(d_A^*\alpha,F_{A+\alpha})$
on adjoint-valued one-forms is $(d_A^*,d_A)$. It is onto by Hodge
decomposition and $H^0=H^2=0$. The implicit function theorem gives a
six-dimensional family of flat connections in the curve slice. Its
pullback to the gauge chart projects isomorphically on tangent spaces
to the kernel coordinates just calculated. Its image therefore covers
an open neighbourhood of the origin in those coordinates, on which
$\kappa$ must vanish. Thus the ordinary zero locus is smooth
while all six degree $-1$ generators in~\eqref{eq:chart} survive.
\end{example}

\section{A local field theory and its global symplectic comparison}\label{sec:bv}

We prove Theorem~\ref{thm:bv} by comparing the five-dimensional equation with a first-order variational system in two ways. A pointwise map rotates the field of type $(2,0)$. A second map preserves the fields of degree zero and the distinguished real shifted symplectic form. We show that its linear action in degree one necessarily uses the entire time circle. Throughout this section the stacks are evaluated by the Postnikov prescription of Theorem~\ref{thm:post}.

\subsection{Variation and the gauge identity}

Keep the closed mapping torus, fixed determinant and right gauge action of Section~\ref{sec:intro}. We first work with smooth fields. In a cut frame with determinant parallel in time write $A=A_S+c\,\dd t$. Let $\dagger$ combine Hermitian adjunction on endomorphisms with conjugation of the form coefficients. Use real coordinates
\begin{equation*}
 z=(y,x,c),\qquad y=(\bp_{A_S},\Phi),\qquad
 x=\tfrac12\Lambda_\omega B,\qquad
 B=x\omega+\sqrt2(\Phi-\Phi^\dagger).
\end{equation*}
Thus $\Phi=B^{2,0}/\sqrt2$ and $x,c$ are skew-Hermitian. We omit $x$ from the variational system and write $v=(y,c)$. Put $\nabla_t=\partial_t+[c,-]$ on endomorphism tensors. Write $\mathfrak g=\Omega^0(M_f,\su(\mathcal E))$ and let $\mathcal V$ be the real space of variations $(w,b)$ of $v$, where $b\in\mathfrak g$ and
\[
 w=(\alpha,\psi)\in
 \big(\Omega^{0,1}_h\oplus\Omega^{2,0}_h\big)(M_f,\End_0\mathcal E),
 \qquad \dot A_S=\alpha-\alpha^\dagger,\quad\dot\Phi=\psi .
\]
Here $\End_0$ means trace-free endomorphisms. Subscripts $j$ on $\mathfrak g,\mathcal V$ denote $H^j$ completion. On each fibre $S$ use the direct sum Hermitian $L^2$ product $\langle w,w'\rangle$, linear in $w$, with fibre metric $\tr(XY^\dagger)$. Write $\Phi=p_\Phi\vartheta$ in a local unit frame of $K_S$. The symbol $\dd$ on fields denotes variation at fixed time and spatial position. Define
\begin{align*}
 W_S(y)&=\int_S\tr(\Phi\wedge F_{A_S}^{0,2}),&
 M(y)&=i\Lambda_\omega F_{A_S}+[p_\Phi,p_\Phi^\dagger],\\
 R_y\xi&=(\bp_{A_S}\xi,[\Phi,\xi]),&
 T&=\partial_t y-R_yc,\\
 D_v\xi&=(R_y\xi,\nabla_t\xi),&
 \langle w,g_y\rangle&=\dd W_S(w).
\end{align*}
Here $R_y$ acts on trace-free complex endomorphisms on $S$ and $D_v:\mathfrak g\to\mathcal V$ on real gauge parameters. The last identity defines $g_y$ by the nondegenerate pairing. In fact, integration by parts gives
\[
 \dd W_S(w)=\int_S\tr\big(\psi\wedge F_{A_S}^{0,2}
                              -\bp_{A_S}\Phi\wedge\alpha\big).
\]
It identifies $g_y$ pointwise and antilinearly with $(F_{A_S}^{0,2},\bp_{A_S}\Phi)$. The velocity $T$ has components $(\partial_t A_S-\dd_{A_S}c)^{0,1}$ and $\nabla_t\Phi$, where $\dd_{A_S}$ is the covariant exterior derivative. The potential and moment map are closely related to the gauged mechanics on a K\"ahler surface in~\cite[\S8.2, (27)--(29), Theorem~8.6]{SW}. We use the metric normalization of~\cite[(2.2)]{I}. With $(b,b')_{\mathfrak k}=-\int_S\tr(bb')\,\vol_S$ on skew-Hermitian parameters, set
\begin{equation*}
 (( (w,b),(w',b') ))=
 \int_0^L\big(2\operatorname{Re}\langle w,w'\rangle+(b,b')_{\mathfrak k}\big)\,\dd t.
\end{equation*}
Double parentheses on gauge parameters alone denote the integral of $(\ ,\ )_{\mathfrak k}$. Use $D_v^*$ for this real adjoint and $R_y^*$ for the unweighted Hermitian adjoint.

For a phase $a\in U(1)=\{z\in\C:|z|=1\}$ put $C_L=(2\sqrt2 L)^{-1}$ and define the section with values in $\mathcal V$ by
\begin{equation}\label{eq:bvfield}
 E_a(v)=\big(iT+\sqrt2\,\bar a g_y,-iM(y)\big).
\end{equation}
Orient the mapping torus by $\dd t\wedge\vol_S$. For a fixed unitary reference connection $A_*$ with the prescribed determinant put $A_\tau=A_*+\tau(A-A_*)$ and define
\begin{equation}\label{eq:bvaction}
\begin{aligned}
 C_L^{-1} S_a(v)
 &= -\int_0^1\dd\tau\int_{M_f}
  \omega\wedge\tr\big((A-A_*)\wedge F_{A_\tau}\big)\\
 &\quad+\int_0^L\left(\operatorname{Re}\langle\Phi,i\nabla_t\Phi\rangle
          +2\sqrt2\,\operatorname{Re}(a W_S(y))\right)\dd t .
\end{aligned}
\end{equation}
The first integral is a relative K\"ahler--Chern--Simons term, cf.~\cite[(3)]{Nair}. Integration in $\tau$ evaluates a polynomial at a single spacetime point. The kinetic term of $\Phi$ contributes to the moment equation.

\begin{prop}\label{prop:bvvariation}
For every smooth $v$ and fixed $a\in U(1)$ the action and the linearization $H_a=\dd E_a(v):\mathcal V\to\mathcal V$ satisfy
\begin{equation*}
 \dd S_a=C_L((E_a,\dd v)),\qquad
 D_v^*E_a=0,\qquad H_a=
 \begin{pmatrix}
 i\nabla_t+\sqrt2\,\bar a\,\dd g_y&-iR_y\\
 -i\,\dd M_y&0
 \end{pmatrix}=H_a^* .
\end{equation*}
The differential of $S_a$ is gauge basic. The action on the affine space may change by a constant under a fixed gauge transformation.
\end{prop}

\begin{proof}
In the first line of~\eqref{eq:bvaction}, $\dot F_{A_\tau}=\tau\dd_{A_\tau}\dot A$. Integrate by parts using $\dd\omega=0$ on spacetime. Since $\dd_{A_\tau}(A-A_*)=\partial_\tau F_{A_\tau}$, the result is
\[
 -\int_0^1\dd\tau\int_{M_f}\omega\wedge
      \tr\big(\dot A\wedge\partial_\tau(\tau F_{A_\tau})\big)
 =-\int_{M_f}\omega\wedge\tr(\dot A\wedge F_A).
\] If $Y=\partial_t A_S-\dd_{A_S}c$, then $F_A=F_{A_S}+\dd t\wedge Y$. In a unitary coframe one has
\begin{equation*}
 \int_S\omega\wedge\tr(\dot A_S\wedge Y)
   =2\operatorname{Re}\langle\dot A_S^{0,1},iY^{0,1}\rangle .
\end{equation*}
The time component contributes $(\dot c,\Lambda_\omega F_{A_S})_{\mathfrak k}$. Integrating by parts in the kinetic term gives $2\operatorname{Re}\langle\dot\Phi,i\nabla_t\Phi\rangle$ and $i\int_S\tr([p_\Phi,p_\Phi^\dagger]\dot c)\,\vol_S$. All endpoint terms cancel by unitary isometric gluing. The remaining variation follows from $\dd W_S(w)=\langle w,g_y\rangle$. This proves the first identity and formal self-adjointness of the displayed Hessian.

If $q_w=R_y^*w$, equation~(2.2) of~\cite{I} gives $\dd M_y(w)=-q_w-q_w^\dagger$. With the factor two in the pair metric the real adjoints are
\[
 R_y^\flat w=q_w-q_w^\dagger,\qquad
 D_v^*(w,b)=R_y^\flat w-\nabla_t b,\qquad
 R_y^\flat(iw)=-i\,\dd M_y(w).
\]
Complex gauges conjugate both $\Phi$ and $\bp_{A_S}^2$, so $\dd W_S(R_y\xi)=0$ for every complex parameter $\xi$. Hence $R_y^*g_y=0$. Unitary equivariance gives $\dd M_y(R_yc)=[M,c]$, whence $\dd M_y(T)=\nabla_t M$. We obtain
\[
 D_v^*E_a=-i\,\dd M_y(T)+i\nabla_t M=0,\qquad
 \dd S_a(D_v\xi)=0 .
\]
For a fixed unitary gauge $g$, $E_a(v\cdot g)=g^{-1}E_a(v)g$. The metric is invariant, so $\dd S_a$ is invariant as well as horizontal. The difference $S_a(v\cdot g)-S_a(v)$ is therefore constant on the affine space.
\end{proof}

For example, on $S^1\times\Sigma\times\mathbb P^1$, where $\Sigma$ is a closed Riemann surface, take product metrics, the trivial $SU(2)$ bundle, $A_*=0$ and $\Phi=0$. Let $h$ be pulled back from a degree-one map $S^1\times\Sigma\to SU(2)$, obtained by collapsing the complement of a ball and smoothing. Orient the unit three-sphere $SU(2)$ so that $\tr((h^{-1}\dd h)^3)$ integrates to $24\pi^2$ on the three-dimensional domain. Indeed the alternating trace on $i$ times the three Pauli matrices is $12$, and the unit sphere has volume $2\pi^2$. With $A=h^{-1}\dd h$ one has $F_{\tau A}=(\tau^2-\tau)A^2$. The change of action is $4\pi^2 C_L\operatorname{Area}(\mathbb P^1)$. Its independence of the fields makes the same period visible at irreducible configurations.

Write the two components of an equation output $(Y_A,Y_B)$ as $Y_1=(Y_A^{0,1},Y_B^{2,0}/\sqrt2)$ and $Y_2=\Lambda_\omega Y_B/2$. In these coordinates the full section is, by~\cite[\S2.1]{I},
\begin{equation*}
 s(y,x,c)=(T+\sqrt2\,g_y+iR_yx,\ iM+\nabla_t x).
\end{equation*}
Let $U_u$ act by $\Phi\mapsto u\Phi$ for $u\in U(1)$, fixing the connection, and also denote its tangent map by $U_u$. Put $B_u(Y_1,Y_2)=(-iU_uY_1,-Y_2)$.

\begin{lem}\label{lem:bvsplit}
For $u=ia$ one has the identity of nonlinear sections
\begin{equation}\label{eq:bvsplit}
 s(U_u y,x,c)=B_u\big(E_a(v)-D_vx\big).
\end{equation}
The ordinary zeros of $E_a$ are precisely the configurations with $T=g_y=M=0$, independently of $a$. Adjoining $x=0$ identifies their irreducible locus with the ordinary irreducible Haydys--Witten solutions.
\end{lem}
\begin{proof}
Since $W_S(U_u y)=uW_S(y)$ and $U_u$ is unitary, $g_{U_u y}=\bar u U_u g_y$. Substitution with $\bar u=-i\bar a$, $M(U_u y)=M(y)$ and $R_{U_u y}=U_uR_y$ proves the section identity. As $\langle T,g_y\rangle=\partial_t W_S(y)$ by gauge invariance, the cross term in the squared norm of $E_a$ is $4\sqrt2\,\operatorname{Re}(ia\,\partial_t W_S)$ before time integration. Its integral vanishes because $W_S$ matches at the ends. Thus
\begin{equation*}
 \norm{E_a}^2=\int_0^L\big(2\norm{T}^2+4\norm{g_y}^2+\norm{M}^2\big)\,\dd t .
\end{equation*}
We use the Hermitian norm on $M$. Since $B_u$ is an isometry, Proposition~\ref{prop:bvvariation} gives
\[
    \norm{s(U_u y,x,c)}^2=\norm{E_a}^2+\norm{D_vx}^2.
\] At a zero, $D_vx=0$ makes $x$ an infinitesimal stabilizer of $(U_u y,x,c)$, since $[x,x]=0$. Irreducibility therefore gives $x=0$. The converse follows from the section formula.
\end{proof}

\subsection{The classical master equation and the analytic quotient}

We use Batalin--Vilkovisky (BV) fields in the classical sense of a graded space of sections, a cohomological vector field and a Hamiltonian for a degree $-1$ pairing. Here locality means dependence on a finite jet at each spacetime point. For the remainder of this section $\gamma$ denotes the ghost, a coordinate of degree~$1$ with values in $\mathfrak g$. The antifields $p,q$ have degrees $-1,-2$ and take values in the variations of $v$ and the gauge algebra, respectively, using the metric densities above. The coordinate $v$ has degree zero. For an ordinary gauge parameter $\xi$, let $\rho_\xi$ and $\rho_\xi^0$ be the linear right actions on these two spaces, componentwise $X\mapsto[X,\xi]$. Extend to ghost coefficients on the left, so $\rho_{\epsilon\xi}p=\epsilon\rho_\xi p$ for an odd parameter $\epsilon$. For homogeneous scalar coefficients $\epsilon,\epsilon'$ set $[\epsilon\xi,\epsilon'\zeta]=\epsilon\epsilon'[\xi,\zeta]$. We use the gauge signs of~\cite[(4.4)]{I} and define
\begin{equation}\label{eq:bvvector}
\begin{aligned}
 Q\gamma&=\tfrac12[\gamma,\gamma],& Qv&=-D_v\gamma,\\
 Qp&=-E_a-\rho_\gamma p,& Qq&=-D_v^*p-\rho_\gamma^0 q,\\
 \Theta&=C_L\big\{((p,\dd v))+((q,\dd\gamma))\big\},&
 \omega_{\rm BV}&=\dd\Theta .
\end{aligned}
\end{equation}
Here $Q$ denotes the vector field of degree one, and the unshifted variation $\dd$ commutes with the internal differential. When interchanging quantities of bidegrees $(m,j)$ and $(m',j')$, internal degree first, the sign is $(-1)^{mm'+jj'}$. Contraction $\iota_Q$ is the derivation of bidegree $(1,-1)$ with $\iota_Q\dd f=Qf$ on functions and $\iota_Q f=0$.

\begin{prop}\label{prop:bvclassical}
The system~\eqref{eq:bvvector} is local and satisfies $Q^2=0$. The action $S_a^{\rm BV}=S_a+\iota_Q\Theta$ satisfies the classical master equation in the conventions
\begin{equation*}
 \iota_Q\omega_{\rm BV}=-\dd S_a^{\rm BV},\qquad QS_a^{\rm BV}=0.
\end{equation*}
At any smooth ordinary zero of $E_a$ the linear complex in degrees $-1,0,1,2$ is elliptic. In equation coordinates $-p,-q$ for the last two terms the complex and its augmented operator are
\begin{equation}\label{eq:bvaug}
 \mathfrak g\xrightarrow{D_v}\mathcal V
 \xrightarrow{H_a}\mathcal V\xrightarrow{D_v^*}\mathfrak g,\qquad
 \mathcal H_a=
 \begin{pmatrix}H_a&D_v\\D_v^*&0\end{pmatrix}.
\end{equation}
\end{prop}
\begin{proof}
For the pure gauge part use $[D_{(-)}\xi,D_{(-)}\zeta]=D_{(-)}[\xi,\zeta]$ as vector fields and $[\rho_\xi,\rho_\zeta]=-\rho_{[\xi,\zeta]}$ as linear operators, with the same rule for $\rho^0$. These identities and Jacobi give square zero. The remaining part, sending $p$ to $-E_a$ and $q$ to $-D_v^*p$, anticommutes with the gauge part by equivariance. Its square on $q$ is $D_v^*E_a=0$.

Write $\mathcal L_Q=\iota_Q\dd+\dd\iota_Q$. Since $\dd(Qv)=-D_v\dd\gamma-\rho_\gamma\dd v$ and $\dd(Q\gamma)=[\gamma,\dd\gamma]=-\rho_\gamma^0\dd\gamma$, we get
\begin{align*}
 \mathcal L_Q((p,\dd v))
  &=((Qp,\dd v))-((p,\dd(Qv)))
    =-((E_a,\dd v))+((D_v^*p,\dd\gamma)),\\
 \mathcal L_Q((q,\dd\gamma))
  &=((Qq,\dd\gamma))+((q,\dd(Q\gamma)))
    =-((D_v^*p,\dd\gamma)).
\end{align*}
Indeed the linear action terms cancel by skew-adjointness, with an extra minus sign when a ghost coefficient passes $p$. Thus $\mathcal L_Q\Theta=-\dd S_a$. The Hamiltonian identity follows, and $QS_a^{\rm BV}=0$ follows from $QS_a=0$ and $\mathcal L_Q\iota_Q+\iota_Q\mathcal L_Q=0$. The pairing uses pointwise perfect density pairings on smooth fields. It makes no identification of a Sobolev completion with its full continuous dual.

To read the linear differential, pass it across a left coefficient of degree $j$, producing $(-1)^j$ as in~\cite[(4.4)]{I}. On the inputs $\gamma,v,p$ this gives respectively $D_v,-H_a,D_v^*$ before the change $(p,q)\mapsto(-p,-q)$. At a zero, equivariance gives $H_aD_v=0$ and the gauge identity gives $D_v^*H_a=0$. Differentiating~\eqref{eq:bvsplit} at $x=0$ and putting $\dot x=-\xi$ identifies the augmented operator $\mathcal H_a$ with the augmented Haydys--Witten operator up to the input and output isometries $U_u,B_u$ and a permutation of variables. In the gauge row the scalar $x$ contributes nothing at zero. By~\cite[Lemma~2.4, proof of (2.6)]{I} this augmented symbol is invertible at every nonzero covector. The gauge symbol is injective, and the symbol of $H_a$ therefore maps the orthogonal complement of the gauge symbol image isomorphically onto the kernel of the adjoint gauge symbol. This proves ellipticity.
\end{proof}

We specify the integration of the gauge symmetry. On a bounded finite chart with nilpotent $J=\ker(A\to H^0 A)$ use $P_j^m(F)$ and its total differential $\partial$ from Section~\ref{sec:bounded}. For $\ell\ge4$, a constant reference field $v_*$ and a simplex of dimension $j\ge0$, take
\[
 v-v_*\in P_j^0(\mathcal V_\ell),\qquad
 p\in P_j^{-1}(\mathcal V_{\ell-1}),\qquad
 q\in P_j^{-2}(\mathfrak g_{\ell-2}).
\]
We evaluate analytic maps by finite Taylor expansion in $J$. Use $\partial X+QX=0$ for a coordinate $X$. Setting $\gamma=0$ gives
\begin{equation}\label{eq:bvpoints}
 \partial v=0,\qquad \partial p=E_a(v),\qquad \partial q=D_v^*p .
\end{equation}
Take the diagonal nerve of the action groupoid of closed total degree-zero determinant-preserving unitary gauges $g$ of order $\ell+1$, including the finite centre. The action is
\[
 (v,p,q)\cdot g=(v\cdot g,g^{-1}pg,g^{-1}qg),\qquad \partial g=0.
\]
To justify this presentation, first allow $\gamma\in P_j^1(\mathfrak g_{\ell+1})$ with zero reduction modulo $J$ and all total degree-zero gauges reducing to ordinary arrows. The gauge equation and action are
\[
 \partial\gamma+\tfrac12[\gamma,\gamma]=0,\qquad
 \gamma\longmapsto g^{-1}\gamma g+g^{-1}\partial g .
\]
If $\gamma$ has coefficients in $J^m$ for $m\ge1$, its class modulo $J^{m+1}$ is closed. Contraction to a vertex and nonpositivity of $J^m/J^{m+1}$ make this degree-one class exact. Exponentiating a lift of the negative of a primitive kills it modulo $J^{m+1}$. Nilpotence ends the induction. The gauges preserving $\gamma=0$ are exactly the closed gauges. The inclusion of this full subgroupoid is therefore an equivalence in each simplex degree and induces an equivalence on diagonal nerves, as in~\cite[\S4.2 and Proposition~4.7]{I}.

Require smooth irreducible representatives in every residue orbit. Denote by $\mathcal B_a$ the resulting stack, using the same nilpotent towers on finite charts, local extension to bounded tests, descent and Postnikov limit as for $\Sol_I$. The next proof also shows invariance of this prescription under weak equivalence.

\begin{prop}\label{prop:bvlocal}
For $a\in U(1)$ and $u=ia$, a pointwise formula gives an equivalence of stacks on the Postnikov extensions
\begin{equation}\label{eq:bvja}
 j_a:\mathcal B_a\longrightarrow\mathcal Q^{\mathrm P},
 \qquad(v,p,q)\longmapsto (U_u y,0,c,\eta=-B_u p).
\end{equation}
Here $\eta$ is the witness with $\partial\eta=-s$, in the two output coordinates above. The map on gauge arrows is the identity.
\end{prop}
\begin{proof}
First compare with $\Sol_I$, identified with $\mathcal Q^{\mathrm P}$ by the gauge comparison in Section~\ref{sec:bounded} and passage to the limit. The section identity gives $\partial\eta=-B_uE_a(v)=-s(U_uy,0,c)$, and the formula intertwines the gauge actions. To prove equivalence, work near an irreducible ordinary solution. On the entire mapping torus put
\begin{equation*}
 \Delta_v=D_v^*D_v,\qquad L_v=\Delta_v^{-1}D_v^*,\qquad \pi_v=1-D_vL_v .
\end{equation*}
The map $\Delta_v:H^\ell\to H^{\ell-2}$ is invertible at the solution by ellipticity, self-adjointness and irreducibility. It remains so on a neighbourhood by the analytic inverse in bounded operators. Thus $L_v:\mathcal V_{\ell-1}\to\mathfrak g_\ell$ is a bounded left inverse of $D_v$ at this order and $\pi_v$ is the $L^2$-orthogonal projection to $\ker D_v^*$ on $\mathcal V_{\ell-1}$. Multiplication by an $H^\ell$ coefficient is bounded on $H^{\ell-2}$ even for $\ell=4$, by the estimates used in~\cite[Lemma~2.4]{I}. These operators are gauge equivariant and commute with $\partial$ at closed $v$. We need only invert the full gauge Laplacian, allowing individual slices to have stabilizers.

Both sides project to
\begin{equation*}
 \partial v=0,\qquad D_v^*p_h=0,\qquad\partial p_h=E_a(v).
\end{equation*}
On the source set $p_h=\pi_vp$ and $r_p=D_v^*p$. Then $p=p_h+D_v\Delta_v^{-1}r_p$ and $\partial q=r_p$. On the target undo the rotation of $y$, set $\lambda=-B_u^{-1}\eta$ and use~\eqref{eq:bvsplit}. Then
\begin{equation*}
 \partial\lambda=E_a-D_vx,\qquad
 w=-L_v\lambda,\qquad \partial w=x,\qquad
 p_h=\pi_v\lambda,\qquad\lambda=p_h-D_vw .
\end{equation*}
Each projection has an extra pair $(b,d_0)$ with $\partial b=d_0$, namely $(q,r_p)$ or $(w,x)$. A simplicial contraction of the pair is
\begin{equation*}
 (b,d_0)\longmapsto(\tau b,\ \tau d_0+(\dd_\Delta\tau)b),
\end{equation*}
where for each $[j]\to[1]$ the function $\tau$ is the sum of barycentric coordinates over vertices sent to~$1$ and $\dd_\Delta$ is the simplex differential. This preserves the equations and commutes with gauge arrows. Each projection has the section setting the extra pair to zero. The contraction connects that section composed with projection to the identity. It applies also to the degree-zero coordinate $x$, since at every residue $x=0$ by Lemma~\ref{lem:bvsplit}. Both projections are therefore equivalences after taking the diagonal nerve, and~\eqref{eq:bvja} induces the identity after projection since $\lambda=p$ there. The comparison extends by the prescribed limits and descent, since the maps used to define $j_a$ commute with test pullbacks.
\end{proof}

\subsection{Stationary representatives and the phase of the form}

For the comparisons of forms assume~\eqref{eq:action}. By Lemma~\ref{lem:completion} and \eqref{eq:postmapping}, $\omega_5$ extends uniquely up to contractible choice to $\mathcal Q^{\mathrm P}$ in the completed closed-form target. We keep the notation $\omega_5$. Throughout the comparison, nondegeneracy is tested on the perfect cotangent charts of the bounded restriction, as in~\cite[Theorem~E]{I}.

Use a time-parallel frame of a smooth reference solution. Write $\mathcal E_0$ for the bundle at time zero and $h:\mathcal E_0\to f^*\mathcal E_0$ for the end identification. Transport acts on tensors by $\sigma Y=h^{-1}f^*Yh$ and on connections by pullback under $h$. Stationary coefficients are time independent and $\sigma$-fixed. Denote the stationary constraint stack of~\cite[\S4.3]{I} by $\mathfrak C$. Use all such frames, with fixed gluing on each chart. Gauge arrows from a chart with gluing $h$ to one with gluing $h'$ are stationary unitary intertwiners $g$ preserving the determinant, so $h'g=(f^*g)h$. On the simplex tests just used, its equations in addition to $\partial y=0$ are
\begin{equation}\label{eq:bvconstraint}
 x=c=0,\qquad M=0,\qquad
 \eta_2=0,\qquad R_y^*\eta_1=0,\qquad
 \partial\eta_1=-\sqrt2\,g_y.
\end{equation}
The inclusion $k_{\rm st}:\mathfrak C\to\mathcal Q^{\mathrm P}$ is an equivalence. Indeed, \cite[Lemma~4.5, Propositions~4.6 and 4.7]{I} give the stationary presentation on ordinary families and the equivalences on nilpotent lifts, which persist through descent and the two towers. Under~\eqref{eq:action} let $\lambda_{\rm cut}$ be the pullback of the complex Liouville form along the holomorphic comparison of~\cite[Theorems~D and E]{I}. Set $\Omega=\dd\lambda_{\rm cut}$, so $k_{\rm st}^*\omega_5\simeq\operatorname{Re}\Omega$.

\begin{lem}\label{lem:bvstationary}
For $u=ia$ the map
\begin{equation*}
 i_a:\mathfrak C\longrightarrow\mathcal B_a,\qquad
 v=(y,0),\qquad p=(-\bar a\eta_1,0),\qquad q=0
\end{equation*}
is an equivalence. One has $j_ai_a=k_{\rm st}r_u$ with $r_u(y,\eta_1)=(U_uy,\bar u U_u\eta_1)$.
\end{lem}
\begin{proof}
The complex horizontality in~\eqref{eq:bvconstraint} gives $D_v^*p=0$ even after rotation. The equation for $p$ follows from the equation for $\eta_1$. Unitarity of $U_u$ and the transformation of $g_y$ show that $r_u$ preserves the constraints and has inverse $r_{\bar u}$. The composite formula follows from $-i\bar a=\bar u$. The two equivalences $j_a$ and $k_{\rm st}$ now give the assertion.
\end{proof}

\begin{prop}\label{prop:bvphase}
Under~\eqref{eq:action}, for every $a\in U(1)$ the local BV form induces a closed $(-1)$-shifted symplectic form on $\mathcal B_a$, denoted again by $\omega_{\rm BV}$. There are identifications of closed forms
\begin{equation}\label{eq:bvphase}
 i_a^*\omega_{\rm BV}\simeq\operatorname{Re}(a\Omega),
 \qquad i_a^*j_a^*\omega_5\simeq\operatorname{Re}(ia\Omega).
\end{equation}
In particular $F_1=k_{\rm st}i_1^{-1}:\mathcal B_1\to\mathcal Q^{\mathrm P}$ preserves the ordinary solution and satisfies $F_1^*\omega_5\simeq\omega_{\rm BV}$.
\end{prop}
\begin{proof}
We describe the descent on the presentation with $\gamma=0$. Its horizontal potential is $\Theta_h=C_L((\pi_vp,\dd v))$. Variation of a moving gauge contributes a vector in $\operatorname{im}D_v$, killed by the horizontal pairing. Thus $\Theta_h$ is basic. In the unshifted convention,
\begin{equation*}
 \partial\Theta_h=\dd S_a,\qquad
 \Theta|_{\gamma=0}-\Theta_h=\partial\big(C_L((q,L_v\,\dd v))\big).
\end{equation*}
Here $\pi_v E_a=E_a$ gives the first identity. For the second use $p-\pi_vp=D_v\Delta_v^{-1}D_v^*p$ and self-adjointness of $\Delta_v$. Thus $\dd\Theta_h$ is internally closed. If $K=C_L((q,L_v\,\dd v))$, the difference $\dd\Theta|_{\gamma=0}-\dd\Theta_h$ has homotopy $(\dd K,0,\ldots)$ in every window of~\eqref{eq:window}, since the weight-two internal sign is positive and $\dd^2K=0$.

For a moving closed gauge $g$ write $\alpha_g=(\dd g)g^{-1}$. Transporting the variation of $v\cdot g$ back to $v$ gives $\dd v+D_v\alpha_g$. Since $L_vD_v=1$, we have
\[
 K(v\cdot g,g^{-1}qg)-K(v,q)=C_L((q,\alpha_g)),\qquad
 \alpha_{gg'}=\alpha_g+g\alpha_{g'}g^{-1}.
\]
Together with the transformation of $q$, the last formula makes the differences of the homotopies additive on composable arrows. Thus they identify the exterior derivative of the local potential with the basic representative through the gauge nerve. The potential $\Theta_h$ itself need not be internally closed.

It remains to identify this calculation on test variations with a form on the stack. Pull back along the equivalence $i_a$. For each stationary $\eta_1$ let $\theta=(\theta_0,\theta_1)$ be the unique pair of trace-free tensors of types $(0,2),(2,1)$ defined for all pair variations $w$ by
\begin{equation*}
 \ell_\theta(w)=\int_S\tr(\psi\wedge\theta_0-\theta_1\wedge\alpha)
   =\tfrac1{\sqrt2}\langle w,\eta_1\rangle,
 \qquad w=(\alpha,\psi).
\end{equation*}
This is the real-linear identification of~\cite[\S4.3]{I}, extended with test coefficients on the left. The complex conjugation on a scalar multiplying $\eta_1$ comes from the second argument of the Hermitian product. In particular $\partial\eta_1=-\sqrt2\,g_y$ and the variation formula for $W_S$ give
\[
 \partial\theta_0=-F_{A_S}^{0,2},\qquad
 \partial\theta_1=-\bp_{A_S}\Phi.
\]
Since $\pi_vp=p$ on these representatives and $2C_L L=1/\sqrt2$, one obtains
\begin{equation*}
 i_a^*\Theta_h=-\operatorname{Re}\big(a\,\ell_\theta(\dd y)\big).
\end{equation*}
Set $G_\theta=\int_S\tr(\Phi\wedge\theta_0)$. Expansion in spatial form degree, as in~\cite[(6.6)]{I}, gives
\begin{equation*}
 \lambda_{\rm cut}
   =\int_S\tr\big(\Phi\wedge\dd\theta_0+\theta_1\wedge\dd\bp_{A_S}\big)
   =-\ell_\theta(\dd y)+\dd G_\theta,\qquad
 \partial G_\theta=-W_S(y).
\end{equation*}
Indeed $\partial\ell_\theta(\dd y)=-\dd W_S$, so adding $\dd\operatorname{Re}(aG_\theta)$ to $i_a^*\Theta_h$ gives the internally closed one-form $\operatorname{Re}(a\lambda_{\rm cut})$. This calculation can be made with an arbitrary square-zero variation in place of $\dd$. It respects the simplex differential, including the term $\partial G_\theta$. In particular the closed form on $\mathcal B_a$ is defined by descent of $\dd\operatorname{Re}(a\lambda_{\rm cut})$ along $i_a$, which is an equivalence. The two preceding identities identify its representative with the BV exterior derivative. This description uses the natural operation on test variations and its finite weight windows as in~\cite[\S\S6.2--6.4]{I}, so it is independent of a trivialization of the witness bundle.

Exterior differentiation gives the first comparison. Since $\langle U_uw,\bar u U_u\eta_1\rangle=u\langle w,\eta_1\rangle$ and $r_u^*G_\theta=uG_\theta$, one has $r_u^*\lambda_{\rm cut}=u\lambda_{\rm cut}$. This proves the second comparison by Lemma~\ref{lem:bvstationary}. Multiplication by $a$ is invertible, and the real duality following Proposition~\ref{prop:scalars} identifies the induced real pairing with an equivalence on each perfect chart. This proves nondegeneracy. Finally $F_1i_1\simeq k_{\rm st}$, with both maps preserving the stationary fields.
\end{proof}

\subsection{A comparison preserving the fields}

We now give an explicit formula for $F_1$. Its construction changes the phase by acting on antifields. In particular the identity on ordinary fields will hold before taking gauge classes. All operators below are analytic germs along the irreducible ordinary solutions. We retain the orders $\ell\ge4$ and $\ell-1$ for fields and outputs, respectively.

\begin{prop}\label{prop:bvoperator}
Along the irreducible ordinary solutions there is a gauge-equivariant analytic germ of invertible bounded real operators $P_v$ on $\mathcal V_{\ell-1}$ with
\begin{equation}\label{eq:bvP}
 P_vE_{-i}(v)=E_1(v),\qquad D_v^*P_v=D_v^*.
\end{equation}
The isomorphism $\mathcal U:\mathcal B_{-i}\to\mathcal B_1$ given by $(v,p,q)\mapsto(v,P_vp,q)$ satisfies $\mathcal U i_{-i}=i_1$. Consequently one may take
\begin{equation}\label{eq:bvexplicit}
 F_1=j_{-i}\mathcal U^{-1},\qquad
 (v,p,q)\longmapsto (y,0,c,\eta=-B_1P_v^{-1}p).
\end{equation}
The subscript of $B_1$ is the rotation $u=1$.
\end{prop}

\begin{proof}
We first separate the nonstationary variables by an analytic gauge choice. We then change the equation rows so as to correct the phase on those variables. Invertibility will be checked only at ordinary solutions.

\paragraph{The normal coordinates.}
In the parallel frame let $\Pi$ be the $L^2$-orthogonal projection onto stationary sections. With the continuation $w(t+L)=\sigma w(t)$ to the infinite cylinder this is
\begin{equation*}
 \Pi w=\lim_{b\to\infty}b^{-1}\int_0^b w(\,\cdot+t)\,\dd t .
\end{equation*}
As in~\cite[\S2.3]{I}, the translations are isometric in Sobolev norms defined by the stationary reference connection. The averages vanish in the limit on differences of translates, whose span is dense in the perpendicular space. The projections thus agree across Sobolev orders. On pairs use the affine average $y_0+\Pi(y-y_0)$ at a stationary reference $y_0$. No bound on the inverse of time differentiation is needed.

Denote the full infinitesimal gauge action on $z$ by $\mathcal D_z\xi=(R_y\xi,[x,\xi],\nabla_t\xi)$ with the metric on $v$ above and weight one on $x$. For $z$ near the reference solution solve
\begin{equation}\label{eq:bvnormal}
 z'=z\cdot\exp\xi,\quad \Pi\xi=0,\qquad
 \bar z=(\Pi y',0,0),\quad n=z'-\bar z,\qquad \mathcal D_{\bar z}^* n=0.
\end{equation}
With $\bar y=\Pi y'$ the last expression is $R_{\bar y}^{\flat}(y'-\bar y)-\partial_t c'$. It has no stationary component since $R_{\bar y}^{\flat}$ commutes with time translation and $\Pi\partial_t=0$. At the centre its derivative in $\xi$ is $\mathcal D_{\bar z}^*\mathcal D_{\bar z}$, invertible from $(1-\Pi)H^{\ell+1}$ to $(1-\Pi)H^{\ell-1}$ by ellipticity and irreducibility. The analytic inverse function theorem gives a unique small solution.

For $j\ge0$ write $X_j$ for the order-$j$ variations of $z$ and $\mathcal F_j$ for the order-$j$ equation outputs in the coordinates $(Y_1,Y_2)$. Let $\mathfrak h_j=\Pi(\mathfrak g_j\otimes_\R\C)$ be the stationary complex parameters. Put $\Delta_{\bar y}^{S}=R_{\bar y}^*R_{\bar y}:\mathfrak h_\ell\to\mathfrak h_{\ell-2}$. Define a subspace $N_{\bar z}\subset X_\ell$ and two operators $\mathcal R_{\bar z},K_{\bar z,n}$ with common target $(1-\Pi)\mathcal F_{\ell-1}\oplus\mathfrak h_\ell$ by
\begin{align*}
 N_{\bar z}&=\{\dot z\in X_\ell:\Pi\dot y=0,\ \mathcal D_{\bar z}^*\dot z=0\},\\
 \mathcal R_{\bar z}Y
   &=\big((1-\Pi)Y,-(\Delta_{\bar y}^{S})^{-1}R_{\bar y}^*\Pi Y_1\big),\\
 K_{\bar z,n}&=\mathcal R_{\bar z}\int_0^1
       \dd s_{\bar z+\tau n}|_{N_{\bar z}}\,\dd\tau .
\end{align*}
Here $\mathcal R_{\bar z}$ acts on $\mathcal F_{\ell-1}$ and $K_{\bar z,n}$ on $N_{\bar z}$. For the spatial inverse, at the reference solution $\ker R_y$ on $\mathfrak h_\ell$ vanishes by equivariant simplicity. The spatial elliptic Green operator commutes with $\sigma$, so it restricts to an inverse on these stationary spaces, even if the unrestricted kernel is nonzero. Invertibility persists near the reference by bounded perturbation, as in~\cite[Lemma~2.4, proof following (2.7)]{I}. On $(1-\Pi)X_\ell$ the $L^2$ projection
\[
 1-\mathcal D_{\bar z}(\mathcal D_{\bar z}^*\mathcal D_{\bar z})^{-1}
                  \mathcal D_{\bar z}^*
\]
has image $(1-\Pi)N_{\bar z}$ and depends analytically on $\bar z$. Restriction of these nearby projections to the central image trivializes the images analytically. The stationary part of $N_{\bar z}$ consists of arbitrary stationary $(\dot x,\dot c)$. At the centre $K_{\bar z,0}$ maps the nonstationary slice isomorphically to the nonstationary outputs of order $\ell-1$ by the slice calculation preceding~\cite[(2.6)]{I}. For stationary $(\dot x,\dot c)$ the first row of $\dd s$ is $-R_{\bar y}(\dot c-i\dot x)$, so the second component of $K_{\bar z,0}$ is $\dot c-i\dot x$. This identifies the two skew-Hermitian parameters with one complex parameter over $\R$. The other two blocks vanish. Thus $K_{\bar z,n}$ stays invertible after shrinking. Since $\mathcal R_{\bar z}s(\bar z)=0$ by stationarity and $R_{\bar y}^*g_{\bar y}=0$, integration along the segment gives
\begin{equation}\label{eq:bvsegment}
 n=K_{\bar z,n}^{-1}\mathcal R_{\bar z}s(z').
\end{equation}

These constructions are compatible on overlaps. At an ordinary solution~\eqref{eq:bvsegment} gives $n=0$ in either frame. The transition then has zero time derivative and intertwines the end identifications. Identify the two frames first by this fixed transition. Near that solution the change between normalized configurations factors uniquely as $\exp(\xi_\perp)g_{\rm st}$ with $\Pi\xi_\perp=0$ and $g_{\rm st}$ stationary, by the inverse function theorem for group multiplication. The stationary factor preserves~\eqref{eq:bvnormal}. After removing it, uniqueness of the small solution to~\eqref{eq:bvnormal} based at an already normalized configuration forces $\xi_\perp=0$. At each configuration hold this stationary transition fixed. It intertwines the projections, spatial inverses and segment derivatives, since the action on fields is affine and the action on outputs is linear. This argument applies also to a transition induced by any gauge arrow. It yields equality of analytic germs, hence equality after Taylor substitution on nilpotent tests. No single neighbourhood of uniform size is needed.

\paragraph{Changing the rows.}
Let $B'(Y_1,Y_2)=(Y_1,-Y_2)$ and write $G_1(z)=E_1(y,c)-B's(z)$. Then $G_1(\bar z)=0$. In the normalized coordinates let $v'=(y',c')$ and define
\begin{equation*}
 Z_{z'}=\pi_{v'}\left[B'+
   \left(\int_0^1\dd(G_1)_{\bar z+\tau n}|_{N_{\bar z}}\,\dd\tau\right)
                     K_{\bar z,n}^{-1}\mathcal R_{\bar z}\right].
\end{equation*}
If $z'=z\cdot g$, transport $Z_{z'}$ back by
\[
 Z_z:\mathcal F_{\ell-1}\to\mathcal V_{\ell-1},\qquad
 Z_z(Y)=gZ_{z'}(g^{-1}Yg)g^{-1}.
\]
By~\eqref{eq:bvsegment}, the correction to $B's(z')$ before projection is exactly $G_1(z')-G_1(\bar z)=G_1(z')$. Proposition~\ref{prop:bvvariation} gives $\pi_{v'}E_1(v')=E_1(v')$, so
\[
 Z_zs(z)=E_1(v),\qquad D_v^*Z_z=0.
\] On~\eqref{eq:bvconstraint} one has $\mathcal R_{\bar z}\eta=0$, so $Z_z\eta=(\eta_1,0)$. Now put
\begin{equation}\label{eq:bvchange}
 P_v=Z_{(y,0,c)}B_1\pi_v+1-\pi_v.
\end{equation}
Since $s(y,0,c)=B_1E_{-i}(v)$ by~\eqref{eq:bvsplit} and $\pi_vE_{-i}=E_{-i}$, the first identity of~\eqref{eq:bvP} follows. The second follows from $D_v^*Z_z=D_v^*\pi_v=0$.

\paragraph{Invertibility.}
At a solution differentiation gives $P_vH_{-i}=H_1$. We claim that the kernel of $\mathcal H_a$ for every phase consists of zero gauge component and the common field space
\begin{equation}\label{eq:bvstationarykernel}
 V=\{(w,0):\Pi w=w,\ R_y^*w=0,\ \dd g_y(w)=0\}.
\end{equation}
Indeed, apply $D_v^*$ to the first equation and use $D_v^*H_a=0$ and invertibility of $\Delta_v$ to eliminate the gauge component. In a parallel frame the field $(w,b)$ is stationary by the kernel calculation preceding~\cite[(2.6)]{I}, applied after the rotation in~\eqref{eq:bvsplit}. The conditions $R_y^\flat w=0$ and $\dd M_y(w)=0$ give $R_y^*w=0$. Differentiating $R_y^*g_y=0$ at $g_y=0$ yields $R_y^*\dd g_y(w)=0$. Applying $R_y^*$ to the first field row thus gives $\Delta_y^S b=0$, hence $b=0$. The remaining equation is $\dd g_y(w)=0$ and the converse follows by substitution.

Self-adjoint ellipticity now makes $H_a$ an isomorphism from $H^\ell\cap\ker D_v^*\cap V^\perp$ to $H^{\ell-1}\cap\ker D_v^*\cap V^\perp$. For surjectivity solve $\mathcal H_a$ with right side $(Y,0)$ for such a $Y$, choose the solution orthogonal to its kernel, and eliminate the gauge component as above. On this horizontal complement $P_v$ is the ratio $H_1H_{-i}^{-1}$. On $V$ one has $\mathcal R_{\bar z}B_1(w,0)=0$, so~\eqref{eq:bvchange} acts by $-i$. The space $V$ is complex since $\dd g_y$ is antilinear. On $\operatorname{im}D_v$ the operator is the identity. Indeed the three closed summands give the $L^2$-orthogonal decomposition
\[
 \mathcal V_{\ell-1}
  =D_v\mathfrak g_\ell\oplus V
   \oplus(\mathcal V_{\ell-1}\cap\ker D_v^*\cap V^\perp),
\]
by the bounded projections $1-\pi_v$ and the finite-rank projection onto the smooth space $V$. Openness of invertibility on the fixed Banach space gives an analytic inverse near each solution, even where the kernel dimension jumps.

Finally~\eqref{eq:bvP} proves compatibility with~\eqref{eq:bvpoints}. On stationary representatives $B_1(-i\eta_1,0)=(-\eta_1,0)$ gives $\mathcal U i_{-i}=i_1$. Thus $j_{-i}\mathcal U^{-1}i_1=k_{\rm st}$. Proposition~\ref{prop:bvphase} identifies the closed forms under~\eqref{eq:bvexplicit}. This symplectic assertion is made on the derived solution stacks. The change of rows gives an isomorphism of the differential systems. We have imposed no condition that it preserve the local BV density.
\end{proof}

The dependence on distant times can already be seen on a stationary mode. Suppress the zero scalar component of $0\ne w\in V$ in~\eqref{eq:bvstationarykernel}. For a smooth real periodic function $\varphi$ and $\bar\varphi=L^{-1}\int_0^L\varphi(t)\,\dd t$, one has
\begin{equation}\label{eq:bvnonlocal}
 P_v(\varphi w)=(\varphi-\bar\varphi)w-i\bar\varphi w,\qquad
 P_v^{-1}(\varphi w)=(\varphi-\bar\varphi)w+i\bar\varphi w.
\end{equation}
Indeed, the zero-mean part is the image of the same input under both Hessians, by integrating $\varphi-\bar\varphi$ in time and multiplying $w$ by $-i$. On constant modes use the calculation on $V$. Taking $\varphi$ supported in a small interval with nonzero mean proves that the output can be nonzero at every time outside that interval.

There is a stronger obstruction which also applies when $V=0$. Write $(w,d)$ for a variation of $(y,c)$, so $d$ here varies the time component. It is horizontal if $D_v^*(w,d)=0$. For a linear map on smooth outputs with values in sections (possibly of Sobolev class), say it has \emph{full time support} if for any disjoint nonempty open time intervals $I_0,O_0$ there is a smooth section supported over $I_0$ whose image has nonzero restriction over $O_0$.

\begin{prop}\label{prop:bvsupport}
Suppose $r\ge2$ and $a,b\in U(1)$ are distinct. At a smooth ordinary zero of $E_a$ any real-linear map $J:\mathcal V\to\mathcal V_{\ell-1}$ satisfying
\begin{equation*}
 JH_a=H_b
\end{equation*}
on all smooth horizontal variations has full time support. At an irreducible solution the degree-one component of any chain map from the $\mathcal B_1$ complex to the Haydys--Witten complex has full time support whenever its degree-zero map on all field variations is $(w,d)\mapsto(w,0,d)$ modulo infinitesimal gauge.
\end{prop}
\begin{proof}
In a parallel frame let $A_g=\dd g_y$ on a single spatial fibre and set $A_a=-i\bar a A_g$. Since $A_g$ is antilinear and real self-adjoint, $A_a$ is real self-adjoint with $A_a^2=A_g^2$. At a solution $R_y^*A_g=0$, hence $A_g R_y=0$ by the real adjoint identity on complex parameters. The spatial operator $L_{\rm sp}=A_g^2+R_yR_y^*$ is nonnegative, self-adjoint and elliptic. Indeed $g_y$ is identified by the antilinear trace metric with $(F_{A_S}^{0,2},\bp_{A_S}\Phi)$. For a nonzero real covector $\zeta$ the symbol of the derivative of this pair is exterior multiplication by $\zeta^{0,1}$ on each component. Its kernel is the image of the symbol of $R_y$. This also shows $A_a$ has nonzero symbol for $r\ge2$.

Both products of $A_a$ with $R_yR_y^*$ vanish. Since $A_g^2=A_a^2$, the operator $A_a$ commutes with $L_{\rm sp}$. The spectral decomposition of the nonnegative elliptic operator $L_{\rm sp}$ on the closed surface gives finite-dimensional smooth eigenspaces with dense sum in real $L^2$. The operator $A_a$ preserves each such space and acts nontrivially on at least one. Otherwise $A_a u$ would be orthogonal to every eigenfunction for every smooth $u$, by formal self-adjointness, contradicting the nonzero symbol. Take an eigenvector $w$ there with $A_a w=\lambda w$ for $\lambda\in\R\setminus\{0\}$. Then $R_y^*w=0$ and $\dd M_y(w)=0$. Cut the circle inside $I_0$ and take a real smooth cutoff $\chi$ vanishing near both sides of the cut and equal to one off $I_0$. With time measured from the cut, $h(t)=\chi(t)e^{-\sqrt2\lambda t}w$ extends smoothly regardless of the end action on $w$. The variation $(h,0)$ is horizontal since $R_y^*w=0$. Using $\bar a A_gw=i\lambda w$ gives
\begin{equation*}
 H_a(h,0)=(i\chi'e^{-\sqrt2\lambda t}w,0),\qquad
 (H_b-H_a)(h,0)=(\sqrt2(\bar b-\bar a)A_gh,0).
\end{equation*}
The first expression is supported over $I_0$, while the second is nonzero as a spatial section at every time in $O_0$. Thus $J$ sends the input $H_a(h,0)$ supported over $I_0$ to a section nonzero over $O_0$. For the final assertion take the equation coordinates of~\eqref{eq:bvaug}. By~\eqref{eq:bvsplit} the degree-one map followed by $B_1^{-1}$ satisfies the stated identity with $a=1$ and $b=-i$, since the section derivative kills the gauge directions. The hypothesis on the whole degree-zero map is essential to this argument. Agreement only on ordinary solutions would not give the identity of operators.
\end{proof}

\section{Orientations and monodromy}\label{sec:mono}

We now prove Theorem~\ref{thm:transport}. A full rotation of the Higgs field preserves the real Fredholm orientation. On the complex side, the square root of the determinant carries an additional sign. We compute its contribution to the transport of vanishing cycles and use it to express the degree as a trace.

Retain the geometric hypotheses of Section~\ref{sec:intro}. Throughout this section let~$f$ have finite order~$m\ge1$, put~$G=\langle f\rangle$ and fix the second Chern number~$c_2(E)$. For an isomorphism~$h:E\to f^*E$ put~$h^{(1)}=h$ and~$h^{(k+1)}=(f^k)^*h\circ h^{(k)}$ for~$k\ge1$. Apply the same convention to the determinant transport and require~$\delta^{(m)}=\id_D$.

We use the hypotheses of~\cite[Theorem~G]{I}. A pair consists of a rank-$r$ bundle~$E$ with~$\alpha:\det E\xrightarrow{\sim}D$ and~$\Phi\in H^0(S,\End_0 E\otimes K_S)$. Impose stability before choosing a lift. Thus~$\mu(A)<\mu(E)$ for every saturated subsheaf~$A\subset E$ of rank strictly between~$0$ and~$r$ satisfying~$\Phi(A)\subset A\otimes K_S$. Choose an open substack~$\mathcal X$ of these stable pairs invariant under
\begin{equation*}
 f:(E,\Phi,\alpha)\longmapsto(f^*E,f^*\Phi,\delta^{-1}f^*\alpha)\,.
\end{equation*}
Assume that~$\mathcal X$ is a~$\mu_r$-gerbe over a quasi-projective complex scheme~$X$ of finite type. Thus on an \'etale cover~$\{U_i\to X\}$ we have~$\mathcal X\times_X U_i\simeq U_i\times B\mu_r$ with scalar inertia. Write~$f$ also for the induced map of~$X$. Require the scheme equalizer~$i:F=X^f=\operatorname{Eq}(f,\id_X)\hookrightarrow X$ to be projective.

For each complex point~$z\in F$ choose a representative pair. Include all lifts
\begin{equation*}
 h:E\xrightarrow{\sim}f^*E,\qquad
 (h\otimes1)\Phi=(f^*\Phi)h,\qquad (f^*\alpha)\det h=\delta\alpha\,.
\end{equation*}
Such lifts exist since the two pairs lie over the same point of the gerbe. They form a torsor under scalar multiplication by~$\mu_r$. The return~$h^{(m)}$ preserves the pair and is therefore scalar in~$\mu_r$. The possible returns form its coset modulo~$(\mu_r)^m$, since~$(\zeta h)^{(m)}=\zeta^m h^{(m)}$. We impose no further condition on the return.

For~$0\le j\le2$ let~$A^j=H^j(S,\End_0 E)$. The generator acts on~$A^j$ by~$w\mapsto h^{-1}(f^*w)h$. This action is independent of the lift and its~$m$th power is the identity. With~$(A^j)^G$ the fixed subspace put
\begin{equation*}
 \chi_f(z)=\sum_{j=0}^2(-1)^j\dim_\C(A^j)^G,\qquad
 \chi_0=\sum_{j=0}^2(-1)^j\dim_\C A^j\,.
\end{equation*}
The second sum makes sense for any pair. With top classes evaluated on~$S$, Riemann--Roch gives the constant value
\begin{equation*}
 \chi_0=(r^2-1)\chi(S,\OO_S)+(r-1)c_1(D)^2-2rc_2(E)\,.
\end{equation*}

\subsection{Real determinant lines and complex square roots}\label{sec:detlines}

Take the quotient by~$\mathcal G_{\ell+1}/\mu_r$ on the irreducible locus. Let~$Z_{\mathrm{HW}}$ consist of the zeros of~\eqref{eq:hw} corresponding to all lifts of pairs in~$\mathcal X$. By~\cite[Theorem~G and \S11]{I} this set is compact and both open and closed in the irreducible zero set. In the ambient stable pair stack use
\begin{equation*}
 m_a(E,\Phi,\alpha)=(E,a\Phi,\alpha)\qquad(a\in\C^\times)\,.
\end{equation*}
For~$a\in S^1=U(1)$ this rotation in a stationary frame preserves the equations, the lift and the stabilizer by Lemma~\ref{lem:bvsplit}. Each circle orbit meeting~$Z_{\mathrm{HW}}$ stays in it by connectedness. For a complex scheme~$Z$ write~$Z_{\rm red}$ for its reduction, obtained by quotienting~$\OO_Z$ by its nilradical. It has the same underlying topological space as~$Z$. Every point of~$F$ admits a lift, so~$F_{\rm red}$ is invariant under unit phases even if~$X$ is not. We use~$m_a$ on coarse spaces wherever the source and image lie in~$X$. These maps descend from the stack since the projection to~$X$ is locally a gerbe projection and the image in~$X$ is independent of the representative.

For a real Fredholm operator~$P$ use~$\det_\R P=\det_\R\ker P\otimes(\det_\R\operatorname{coker}P)^\vee$, where the determinant of a vector space is its top exterior power. Let~$P$ be the quotient derivative at a zero over~$z\in F$. If~$\mathfrak m_z$ is the maximal ideal of~$\OO_{F,z}$, put~$T_zF=(\mathfrak m_z/\mathfrak m_z^2)^\vee$. By~\cite[\S1, Theorem~G and \S11]{I} variation of the pair identifies~$\ker P$ with the underlying real space of~$T_zF$. Both the kernel and the cokernel have stationary pair representatives in~$V$ of~\eqref{eq:bvstationarykernel}, with the scalar components suppressed. For~$w\in V$ representing a tangent vector and~$Y$ a stationary cokernel representative, the real pairing of~\cite[\S1]{I} in these coordinates is
\begin{equation*}
 ([Y],w)\longmapsto 2 C_L L\operatorname{Re}\langle w,Y\rangle
 =\operatorname{Re}\lambda_Y(w),\qquad
 \lambda_Y(w)=\tfrac1{\sqrt2}\langle w,Y\rangle\,.
\end{equation*}
Orient the two spaces by the complex orientations of~$T_zF$ and~$(T_zF)^\vee$, respectively, using~$[Y]\mapsto\lambda_Y$ on the second. Write~$e$ for this orientation of~$\det_\R P$. For the symbol orientation~$e_I$ of~\cite[\S1]{I} we use the equivalent prescription proved in~\cite[\S11]{I},
\begin{equation*}
 e_I=(-1)^{\chi_f(z)}e\,.
\end{equation*}
Both orientations are continuous along the zero set. For~$o=e,e_I$ let~$\deg_o(s;K)$ on an isolated compact component~$K$ be the sum of signs of a sufficiently small transverse perturbation near~$K$. At a perturbed zero the sign compares the continued orientation with the canonical one of an invertible derivative. Define
\begin{equation*}
 N_{\rm cov}(f;X)=\tfrac1r\sum_K\deg_e(s;K),\qquad
 N_I(f;X)=\tfrac1r\sum_K\deg_{e_I}(s;K)\,,
\end{equation*}
summing over the connected components of~$Z_{\mathrm{HW}}$. The factor~$1/r$ accounts for the scalar stabilizer of each lift.

\begin{prop}\label{prop:phase-real}
For~$a\in S^1$ put~$u=ia$. Take the section~$E_a$ of~\eqref{eq:bvfield} on the effective quotient with target~$\mathcal V_{\ell-1}\cap\ker D_v^*$. Near the selected zeros, the change of fields~$(v,x)\mapsto(U_u y,x,c)$ identifies its stabilization~$(E_a(v),x)$ with the full equation by a bundle isomorphism. For both~$e$ and~$e_I$ the induced orientations give the same component degrees as the full equation and return with sign~$+1$ around the phase circle.
\end{prop}

\begin{proof}
At the chosen zeros $D_v$ is injective by irreducibility and $x=0$.
The inverse of $\Delta_v=D_v^*D_v$ persists on a neighbourhood. Write
$\pi_v=1-D_v\Delta_v^{-1}D_v^*$. Write~$\mathcal V^{\rm hor}_v=\mathcal V_{\ell-1}\cap\ker D_v^*$. The maps from~$\mathcal F_{\ell-1}$ to~$\mathcal V^{\rm hor}_v\oplus\mathfrak g_\ell$ and back,
\begin{equation}\label{eq:orient-row}
 \begin{aligned}
 Y&\longmapsto
 \big(\pi_vB_u^{-1}Y,-\Delta_v^{-1}D_v^* B_u^{-1}Y\big),\\
 (Z,b)&\longmapsto B_u(Z-D_v b),\qquad D_v^*Z=0 ,
 \end{aligned}
\end{equation}
are analytic inverses. Indeed $\pi_vD_v=0$ and
$D_v^*D_v=\Delta_v$. The second output of the first map gains one
Sobolev derivative, as required for the $x$ variable.
The maps are gauge equivariant and the centre acts trivially.
By \eqref{eq:bvsplit} and $D_v^*E_a=0$ the transformed section is
$(E_a(v),x)$. The quotient can be taken in local slices for $v$, with
$x$ in the associated vector bundle. At a zero the derivative of the
change of fibre coordinates times the section vanishes. The linearized
identification therefore induces a continuous determinant isomorphism,
with the identity block canonically oriented. For instance one can add
finitely many columns spanning a complement of the image at a given
point, use the same columns under \eqref{eq:orient-row} nearby, and
cancel their top exterior powers. This construction also works across
jumps of the kernel dimension.

The horizontal Hessian has kernel and cokernel represented by~$V$ by the decomposition following~\eqref{eq:bvstationarykernel}. On these representatives the maps to the full problem are~$w\mapsto U_u w$ and~$Y\mapsto-iU_u Y$, by the field rotation and the second map of~\eqref{eq:orient-row}. In particular
\begin{equation*}
 \lambda_{-iU_u Y}(U_u w)=i\lambda_Y(w)\,.
\end{equation*}
Multiplication by~$i$ preserves complex orientation. The Riesz map~$Y\mapsto\lambda_Y$ is conjugate linear, so giving both representative spaces the complex orientation of~$V$ would change the sign by~$(-1)^{\dim_\C V}$. We transport the continuous orientation~$e$ through~\eqref{eq:orient-row}. The comparison is single valued around the circle and leaves the action on~$A^j$ unchanged, so both orientations return to themselves. Extending a transverse perturbation by
the identity in the added variable preserves the oriented signs at its
zeros, proving the equality of degrees.
\end{proof}

We next consider the complex orientation \emph{before} taking lifts.
For a perfect complex represented by bundles~$C^j$ use the rank~$\sum_j(-1)^j\operatorname{rk} C^j$ and determinant~$\bigotimes_j(\det C^j)^{(-1)^j}$ in increasing degree~$j\in\Z$, with exponent~$-1$ denoting the dual. Let $\mathbf B_0$ be the derived stack of bundles with determinant
identification and no equivariance, and put
\begin{equation*}
 \pi\colon\mathbf Y_0=T^*[-1]\mathbf B_0\to\mathbf B_0,\qquad
 d=\operatorname{rk}\mathbb L_{\mathbf B_0}=-\chi_0,\qquad
 \mathcal L=\pi^*\det\mathbb L_{\mathbf B_0}.
\end{equation*}
In Sections~\ref{sec:mono} and~\ref{sec:enriques}, $d$ denotes this virtual rank, replacing the component group order of Section~\ref{sec:twocomp}. The formula~$\mathbb T_{\mathbf B_0,E}\simeq R\Gamma(S,\End_0 E)[1]$ gives the stated rank. The cotangent triangle
\begin{equation*}
 \pi^*\mathbb L_{\mathbf B_0}\longrightarrow\mathbb L_{\mathbf Y_0}
 \longrightarrow\pi^*\mathbb T_{\mathbf B_0}[1]\longrightarrow\pi^*\mathbb L_{\mathbf B_0}[1]
\end{equation*}
specifies an isomorphism~$\sigma:\mathcal L^{\otimes2}\xrightarrow{\sim}\det\mathbb L_{\mathbf Y_0}$, since both outer terms before the connecting map have determinant~$\mathcal L$. On the stable gerbe the oriented critical structure descends to~$X$ as in~\cite[\S11.4]{I}, since scalar conjugation acts trivially on endomorphisms.

Use~$m_a$ also for fibre scaling on~$\mathbf Y_0$ and write~$D_a:m_a^*\det\mathbb L_{\mathbf Y_0}\to\det\mathbb L_{\mathbf Y_0}$ for the determinant of cotangent pullback. A lift~$\ell_a:m_a^*\mathcal L\to\mathcal L$ is square-compatible if~$\sigma\circ\ell_a^{\otimes2}=D_a\circ m_a^*\sigma$.

\begin{lem}\label{lem:phase-root}
For~$a\in\C^\times$, under the base identification~$m_a^*\mathcal L=\mathcal L$,
\begin{equation*}
 D_a\circ m_a^*\sigma=a^{-d}\sigma\,.
\end{equation*}
A continuous square-compatible lift along~$a=e^{it}$, $0\le t\le2\pi$, starting at the identity ends at~$(-1)^d\id$.
\end{lem}
\begin{proof}
On the horizontal term the action is the identity. On the vertical
cotangent term it is multiplication by $a$ in virtual rank $-d$.
Multiplicativity of the determinant gives $a^{-d}$, whose continuous
square root starting at $1$ is $e^{-idt/2}$. This argument allows
infinitesimal automorphisms of the underlying bundle.
\end{proof}

This sign concerns the square isomorphism. The underlying line is
pulled back from the base. In addition, the complex shifted symplectic
form scales by $a$ since the tautological covector scales by $a$.

\subsection{Transport of the vanishing cycles}

Work with bounded constructible complexes of complex vector spaces on analytifications, suppressing the analytification symbol. On $X$ denote the $d$-critical section by
$s_X$ and its perverse sheaf with orientation $(\mathcal L,\sigma)$ by
$\mathcal P$. In a critical chart $(R,U,W,j)$, $U$ is smooth of
complex dimension $n$ and $j$ identifies an open $R\subset X$ with
the critical scheme of a holomorphic function $W$ on $U$. Write
$J=(\partial W)$ for its gradient ideal. Choose the critical value zero
locally, so $s_X$ is represented by $W\bmod J^2$ with
$W|_{R_{\rm red}}=0$. Let $K_U=\det\Omega^1_U$. Put $Q_W$ equal to the
$\mu_2$-torsor of isomorphisms
$\mathcal L|_{R_{\rm red}}\xrightarrow{\sim}j^*K_U|_{R_{\rm red}}$
whose squares are the critical chart identification on $\mathcal L^2$.
Write~$\C(Q_W)=Q_W\times_{\mu_2}\C_{\rm sgn}$ for the associated local system, where~$-1$ acts on~$\C_{\rm sgn}$ by negation.

For the inclusion~$\iota:W^{-1}(0)\hookrightarrow U$ and a bounded constructible complex~$M$ on~$U$, use the logarithmic cover convention of~\cite[Definition~4.11]{Max}. Put
\begin{equation*}
 \widetilde U_W=\{(w,s)\in U\times\C:e^s=W(w)\},\qquad
 k_W:\widetilde U_W\longrightarrow U,\quad(w,s)\longmapsto w\,.
\end{equation*}
Use unshifted nearby and vanishing cycles
\begin{equation*}
 \psi_W M=\iota^*Rk_{W*}k_W^*M,\qquad
 \phi_W M=\operatorname{Cone}(\iota^*M\longrightarrow\psi_W M)\,,
\end{equation*}
where the arrow comes from the adjunction unit. Write~$M_W$ for ordinary monodromy, positive transport on cohomology around the target. On the cover it is pullback by~$(w,s)\mapsto(w,s+2\pi i)$, with the identity on the first term of the cone. Indeed, evaluation on the sheet one turn higher gives continuation of the initial value around the positive loop. We use the normalized monodromy $\tau$ given locally by
\begin{equation}\label{eq:phase-normalization}
 \mathcal P|_R\simeq j^*\big(\phi_W(\C_U[n])[-1]\big)\otimes\C(Q_W),
 \qquad \tau|_R=(-1)^n M_W\otimes\id .
\end{equation}
Here $j^*$ uses the factorization through the zero fibre on underlying analytic spaces, since $W|_{R_{\rm red}}=0$. These formulas
glue by \cite[(2.7), \S2.6 and Thm.~6.9]{BBDJS}, with the convention for direction
just specified. Reversing transport replaces all monodromies by their
inverses. The action of~$f$ lifts to the orientation by cotangent pullback on the bundle stack. As an oriented isomorphism it induces~$\theta_f:f^*\mathcal P\xrightarrow{\sim}\mathcal P$ with~$\theta_f\circ f^*\tau=\tau\circ\theta_f$ by~\cite[Proposition~4.5]{BBJ}. The composite of its~$m$ pullbacks is the identity by functoriality.

\begin{lem}\label{lem:phase-chart}
Whenever $m_a R$ lies in $X$, a chart on the translated open is
\begin{equation*}
 (m_a R,U,aW,j\circ m_a^{-1}).
\end{equation*}
On pulling back to $R$ and identifying the base lines $\mathcal L$,
the square isomorphism to $j^*K_U^{\otimes2}$ changes by $a^{n-d}$.
\end{lem}
\begin{proof}
The scaling of the shifted form gives $m_a^*s_X=a s_X$. In the
derived critical presentations defining the truncation in
\cite[Thm.~3.18]{BBJ}, multiplication of the degree $-1$ cotangent
coordinates by $a$ pulls the standard form back to $a$ times that
form and changes the potential to $aW$. The resulting identity of
classes modulo the square of the critical ideal is independent of
the presentation, so applies to every critical chart.

There are two changes in the comparison of the derived determinant
with $j^*K_U^{\otimes2}$ when the form is scaled on the same derived
space. At $z\in R$ put $b=\dim_\C T_zX$. Finite inertia removes
infinitesimal stabilizer terms. The first identification is
\begin{equation*}
 \det\mathbb L_{\mathbf Y_0}|_z
 \simeq \det H^0(\mathbb L_{\mathbf Y_0}|_z)\otimes
          \big(\det H^{-1}(\mathbb L_{\mathbf Y_0}|_z)\big)^\vee
 \simeq(\det T_z^*X)^{\otimes2}.
\end{equation*}
We calculate on a lift to the gerbe. The map from $H^{-1}$ to $T_zX$
uses the inverse shifted symplectic identification, so this comparison
on determinants gains a factor $a^b$ by
\cite[(3.26)--(3.28)]{BBJ}. The second identification uses
\begin{equation*}
 0\longrightarrow T_zX\longrightarrow T_{j(z)}U
 \xrightarrow{\operatorname{Hess}W} T^*_{j(z)}U
 \longrightarrow T^*_zX\longrightarrow 0 .
\end{equation*}
The determinant of the nondegenerate normal Hessian gains $a^{n-b}$
by \cite[Thm.~2.28, (2.31)--(2.33)]{Joy}. Combining the two factors with
$a^{-d}$ from Lemma~\ref{lem:phase-root} gives the formula, independent
of jumps of $b$. Pointwise equality suffices for these line maps on
the reduction.
\end{proof}

\begin{prop}\label{prop:phase-transport}
Let $X^\circ$ be an analytic open subset of $X$ invariant under the unit circle,
and let $\mathfrak m\colon S^1\times X^\circ\to X$ denote $(a,z)\mapsto m_a z$.
For each closed arc~$I\subsetneq S^1$ and~$a_0\in I$, write~$\operatorname{pr}_2:I\times X^\circ\to X^\circ$ for projection. The family~$\mathfrak m^*\mathcal P$ is constant along~$I$ in the sense that
\begin{equation*}
 \mathfrak m^*\mathcal P|_{I\times X^\circ}
 \simeq\operatorname{pr}_2^*(m_{a_0}^*\mathcal P|_{X^\circ})\,.
\end{equation*}
Composing the resulting identifications of endpoint fibres counterclockwise from~$1$ gives transport~$\rho$ satisfying
\begin{equation}\label{eq:phase-inverse}
 \rho=(-1)^d\tau^{-1}\quad\text{on }\mathcal P|_{X^\circ}.
\end{equation}
The formula also holds after restriction to any invariant closed
subspace of $X^\circ$.
\end{prop}

\begin{proof}
We first check that the moving chart descriptions compute transport
of the given sheaf. Work near a point in a chart $R\subset X^\circ$,
shrinking $R$ as necessary. A thin complex annulus acts on this
neighbourhood with image in $X$, by compactness of the circle.
For the logarithmic parameter of the scaling action at $1$, lift its
infinitesimal vector field on $R$ to a holomorphic vector field
$\xi$ on $U$ by lifting its values on ambient coordinates. It preserves
$J$. Differentiating the class identity for $s_X$, using pullback of
representatives modulo $J^2$ as in \cite[\S2.1]{Joy}, gives
\begin{equation*}
 \xi W-W\in J^2,\qquad
 \xi W-W=\sum_{\nu=1}^n b_\nu\partial_\nu W,\qquad b_\nu\in J .
\end{equation*}
Indeed the local flow of any such lift restricts to the given
infinitesimal action integrated on $R$, so we may differentiate in
the fixed quotient $\OO_U/J^2$. Replace $\xi$ by
$\xi-\sum_\nu b_\nu\partial_\nu$. Its action on the critical scheme
is unchanged and now $\xi W=W$. Its local complex flow $\varphi_t$
satisfies
\begin{equation*}
 \varphi_t|_R=m_{e^t},\qquad W\circ\varphi_t=e^tW .
\end{equation*}
Thus for $a$ near $a_0$ the ambient map $\varphi_{\log(a/a_0)}$
takes the moving chart to the chart at $a_0$, since
$(a_0 W)\circ\varphi_{\log(a/a_0)}=aW$.

Consider the family~$H(a,w)=aW(w)$ on the annulus times~$U$. Since~$W=\xi W\in J$, its critical ideal is the extension of~$J$. On a small disc about~$a_0$ choose~$\log(a/a_0)$ vanishing at~$a_0$. The map
\begin{equation*}
 (a,w)\longmapsto(a,\varphi_{\log(a/a_0)}w)
\end{equation*}
identifies~$H$ locally with the constant family of functions~$a_0W$. On~$R$ it sends~$j(z)$ to~$j(m_{a/a_0}z)$, exactly the coordinates of~$m_a z$ in the chart at~$a_0$. These assertions hold on smaller open sets about the chosen point. The cover construction and its adjunction unit commute with this isomorphism and with products by discs, as can be checked using contractible product neighbourhoods. The relative Jacobian identifies the square-root torsors by chart functoriality in~\eqref{eq:phase-normalization}. Thus the vanishing cycles of~$H$ with the family of chart twists compute~$\mathfrak m^*\mathcal P$ locally in the parameter. Here we use the shift~$[n-1]$ for unshifted vanishing cycles and the canonical line in the~$U$ direction only, cancelling the parameter line by~$\dd a/a$.

To compare these descriptions over an arc choose a branch~$c(a)=\log a$. The map of covers
\begin{equation*}
 (a,w,s)\longmapsto(a,w,s-c(a)),\qquad e^s=aW(w)\,,
\end{equation*}
identifies the cover of~$H$ with the product of the parameter and~$\widetilde U_W$. It respects specialization. By Lemma~\ref{lem:phase-chart} the corresponding trivialization of the orientation torsors sends a root~$q\in Q_W$ to~$e^{(n-d)c(a)/2}q$. These formulas make the moving chart family constant on the arc.

We justify gluing at the level of complexes. On any closed subarc~$I'$ and open chart intersection~$R'$ the projection~$p:I'\times R'\to R'$ satisfies~$A\simeq Rp_*p^*A$ by proper base change and contractibility of~$I'$. Thus maps between constant families are determined by one fibre. The local comparisons above agree on each common fibre by functoriality of the chart maps for~$\mathcal P$. They therefore agree on overlaps of parameter charts, after restriction to closed subarcs covering those overlaps by their interiors. For a fixed arc, normalize transport to the identity at~$a_0$. The same uniqueness gives agreement on spatial chart intersections. These maps glue uniquely since locally the families are pullbacks of perverse sheaves, whose negative Ext groups on opens vanish. Indeed full faithfulness on subarcs gives the same vanishing for the families, so descent for morphisms has no higher choices. Compactness of the arc allows a finite subdivision and shrinking near each spatial point separately. This yields the asserted isomorphism without a uniform neighbourhood for all points of~$X^\circ$.

With a target value held fixed, the Milnor fibre of $aW$ is computed
at that value divided by $a$ for $W$. Its contribution for one turn is
$M_W^{-1}$. The square-root factor contributes $(-1)^{n-d}$.
The product is $(-1)^d\tau^{-1}$ by \eqref{eq:phase-normalization}.
Restriction of the family proves the last assertion.
\end{proof}

\subsection{Graded monodromy and the degree}

For a constructible complex $\mathcal A$ on $Y$ write
$\HH^j(Y,\mathcal A)=H^j(R\Gamma(Y,\mathcal A))$ and use subscript $c$
for compact supports. For a degree-zero endomorphism $T$ of a complex
$C$ with finite-dimensional total cohomology put
$\operatorname{Str}(T\mid C)=\sum_{j\in\Z}(-1)^j\tr(H^j(T))$.
The geometric pullback used below is the composite
\begin{equation*}
 R\Gamma_c(X,\mathcal P)\xrightarrow{\ f^*\ }R\Gamma_c(X,f^*\mathcal P)
 \xrightarrow{\ R\Gamma_c(\theta_f)\ } R\Gamma_c(X,\mathcal P)\,.
\end{equation*}
Denote this composite by~$f^*$ and set~$L(f,\mathcal P)=\operatorname{Str}(f^*\mid R\Gamma_c(X,\mathcal P))$.

\begin{prop}\label{prop:phase-trace}
Under the assumptions of this section, for every $j\in\Z$,
\begin{equation}\label{eq:phase-fixed}
 \tau\big|_{\HH^j(F,i^*\mathcal P)}=(-1)^{\chi_0}\id.
\end{equation}
If $X$ is invariant under all unit phases, the same formula holds
on $\HH^j(X,\mathcal P)$ and $\HH_c^j(X,\mathcal P)$, compatibly with
the map forgetting supports. Without this extra invariance, for every
$q\in\Z$ we still have
\begin{align}
 \operatorname{Str}\big(f^*\tau^q\mid R\Gamma_c(X,\mathcal P)\big)
  &=(-1)^{q\chi_0}L(f,\mathcal P), \label{eq:phase-powers}\\
 N_I(f;X)&=\operatorname{Str}\big(f^*\tau\mid
                                R\Gamma_c(X,\mathcal P)\big).
 \label{eq:phase-count}
\end{align}
\end{prop}

\begin{proof}
The points whose whole circle orbit lies in $X$ form an invariant
open neighbourhood of $F_{\rm red}$, by compactness of the circle and
the phase invariance proved above. Use Proposition~\ref{prop:phase-transport}
on this open and restrict to $F$, or use it on $X$ itself under the
extra hypothesis. This uses the ordinary restriction of $\mathcal P$
to $F$ and requires no perversity assertion there.

In either case write $Y$ for the invariant space and $\mathcal A$
for the restricted complex. Write~$p_1,p_2$ for the projections of~$S^1\times Y$. The homeomorphism
\begin{equation*}
 b:S^1\times Y\longrightarrow S^1\times Y,\qquad
 (a,z)\longmapsto(a,m_a z)
\end{equation*}
has inverse~$(a,z)\mapsto(a,m_{a^{-1}}z)$, fixes the fibre at~$1$ and satisfies~$p_1b=p_1$. The moving family is~$b^*p_2^*\mathcal A$. Both ordinary direct image and direct image with
proper supports to $S^1$ therefore have trivial transport. Indeed,
on a closed subarc the ordinary sections of the constant family
compute $R\Gamma(Y,\mathcal A)$ by projection to $Y$. At a point of the circle interleave shrinking open arcs with closed subarcs containing the point in their interiors. The two systems give the same germs and on the closed arcs the restriction maps are the identity in this description. This computes the ordinary direct image on stalks. The
proper-support direct image has fibre $R\Gamma_c(Y,\mathcal A)$ by
base change. Since~$b$ is a homeomorphism over the circle, the two identifications respect forgetting supports. On closed arcs the isomorphisms of Proposition~\ref{prop:phase-transport} show that the transports of the direct images are those induced by~$\rho$ on the two cohomologies.
Apply \eqref{eq:phase-inverse} and use $d=-\chi_0$.
Since $F$ is proper, this also computes its compactly supported groups.

For completeness the finite quotient calculation of \cite[\S12]{I}
works with the insertion $\tau^q$. The quotient
$p\colon X_{\rm red}\to X_{\rm red}/G$ is finite by quasi-projectivity.
Proper base change gives the stalks of $Rp_*\mathcal P$ as direct sums
over orbits. The endomorphism $f^*\tau^q$ over the quotient has zero
diagonal blocks on every orbit with more than one element.
Stratify the quotient so that the cohomology sheaves are local systems on each stratum and the singleton orbits form a union of strata. Triangulate a compactification compatibly with these strata and the boundary. Each open simplex of dimension~$k$ contributes~$(-1)^k$ times the stalk supertrace to the compactly supported supertrace, since its compactly supported cohomology is one-dimensional in degree~$k$ and zero otherwise. The contributions add by the open-closed triangles for the skeleta. Only singleton
orbits contribute, and their locus is homeomorphic to $F_{\rm red}$.
Hence
\begin{equation*}
 \operatorname{Str}(f^*\tau^q\mid R\Gamma_c(X,\mathcal P))
  =\operatorname{Str}(f^*\tau^q\mid R\Gamma(F,i^*\mathcal P)).
\end{equation*}
Apply \eqref{eq:phase-fixed} and use the same identity at $q=0$.
Finally \cite[Thm.~G]{I} gives $N_I(f;X)=(-1)^{\chi_0}L(f,\mathcal P)$,
which proves \eqref{eq:phase-count}.
\end{proof}

For~$\lambda\in\C$ choose~$N$ larger than the total cohomology dimension. The virtual representation on the generalized~$\lambda$-eigenspace is
\begin{equation*}
 \sum_{j\in\Z}(-1)^j\big[\ker((\tau-\lambda)^N|_{\HH_c^j(X,\mathcal P)})\big]\,.
\end{equation*}
Its virtual trace is the corresponding alternating sum of traces.

\begin{cor}\label{cor:phase-regular}
For $\lambda\ne(-1)^{\chi_0}$ the virtual trace of $f^*$ on the
generalized $\lambda$-eigenspace of $\tau$ in $\HH_c^\bullet(X,\mathcal P)$
is zero. If $m$ is prime its virtual $G$-representation is an integral
multiple of the regular representation.
\end{cor}
\begin{proof}
The finite order action commutes with $\tau$, so on each eigenspace of
$f^*$ the nilpotent part of $\tau$ contributes zero to the traces of
its powers. Thus the left side of \eqref{eq:phase-powers} is the sum of
$\lambda^q$ times the corresponding virtual traces over the distinct
eigenvalues. Adjoin $(-1)^{\chi_0}$ to this finite index set if necessary.
The Vandermonde matrix for consecutive powers starting at zero is
invertible. This proves the vanishing. For prime order every nonidentity
power is a generator with the same fixed locus. The argument applies to
each one. A virtual character supported at the identity is a multiple of
the regular character, and its multiplicity is the integral virtual
multiplicity of the trivial representation.
\end{proof}

\begin{example}\label{ex:phase-puncture}
The scalar in \eqref{eq:phase-fixed} is a cohomological assertion.
To test a possible stalk version, take the derived zero of $x^2$ on
$\mathbb A^1$ as cotangent base, of virtual dimension zero. The shifted
cotangent chart has potential $W(x,p)=px^2$ and the chart orientation.
The reduced critical locus is the $p$-axis. For $p\ne0$ the normal
function is a square after choosing $\sqrt p$, so $\tau=-1$ and the
local system in degree $-1$ acquires a minus sign around the origin.
At the origin, in the polydisc~$|p|,|x|<\varepsilon$, the fibre~$px^2=t$ for~$0<|t|<\varepsilon^3$ is the annulus~$\sqrt{|t|/\varepsilon}<|x|<\varepsilon$ via~$p=t/x^2$. Rotation of $p$ trivializes it over a target circle,
giving $\tau=+1$. The sign local system on~$\C^\times$ has zero cohomology since its cellular differential on the circle is multiplication by~$-2$. If one retains only $p\ne0,1$, the space retracts onto
two circles joined at a point with monodromies $-1,1$.
The cellular differential $\C\to\C^2$ sends $v$ to $(-2v,0)$.
After the shift by one, $\HH^0$ is one-dimensional with $\tau=-1$.
Thus removing phase invariance from the assertion on the whole open
fails already for a shifted cotangent chart.
\end{example}

\paragraph{The map forgetting supports.}
One can compute this map separately when the entire shifted cotangent
space is available. Let $\mathbf B'$ be a separated quasi-smooth derived scheme
of finite type over $\C$ of constant virtual dimension $d'$. Write
$B'=t_0\mathbf B'$ for its classical truncation, so $B'(R)=\mathbf B'(R)$ on ordinary $\C$-algebras $R$. Assume $\mathbb L_{\mathbf B'}|_{B'}$ has a global
two-term vector bundle resolution in degrees $-1,0$. Write
$\pi'\colon X'=t_0(T^*[-1]\mathbf B')\to B'$ and take the cotangent
orientation for the perverse sheaf $\mathcal P'$ on $X'$.
Kinjo's dimensional reduction and virtual class comparison
\cite[arXiv version, Thms.~5.1--5.2, (5.4)--(5.5)]{KinVir}, after
extension of coefficients to $\C$, give
\begin{equation*}
 R\pi'_!\mathcal P'\simeq\C_{B'}[d'],\qquad
 R\pi'_*\mathcal P'\simeq\omega^\bullet_{B'}[-d'] .
\end{equation*}
Here $\omega^\bullet_{B'}$ is the dualizing complex. In these
identifications the map $\HH_c^j(X',\mathcal P')\to\HH^j(X',\mathcal P')$
is
\begin{equation*}
 H_c^{j+d'}(B',\C)\longrightarrow H^{j+d'}(B',\C)
 \xrightarrow{\ \cap\,(-1)^{d'(d'-1)/2}\operatorname{cl}[\mathbf B']^{\rm vir}\ }
 H^{\rm BM}_{d'-j}(B',\C),
\end{equation*}
where Borel--Moore homology in degree $b$ means
$H^{-b}(B',\omega^\bullet_{B'})$. The first arrow forgets supports on~$B'$. The second is induced by the natural map~$R\pi'_!\mathcal P'\to R\pi'_*\mathcal P'$, which Kinjo identifies with cap product by the indicated signed cycle class of the virtual fundamental class. The formula requires the full shifted cotangent space.

\section{A rank-two example on an Enriques surface}\label{sec:enriques}

We construct the example of Theorem~\ref{thm:enriques}. The Higgs fibres over
eight bundles are affine lines. The fixed scheme of a surface involution
is nevertheless projective, so we can compute the Haydys--Witten degree
of Section~\ref{sec:mono}. At each node of the bundle moduli space,
varying a linear function gives infinite-order transport on iterated
vanishing cycles, although normalized monodromy on global cohomology
is scalar.

Kim \cite[\S2, pp.~88--90]{Kim} describes the singular points of
rank-two bundle moduli on an Enriques surface by direct images of
lines from the covering K3 surface. For suitable polarizations Hauzer
\cite[Theorem~0.1]{Hau} identifies a rank-two moduli space with
a half-pencil, a divisor whose double is a fibre of a genus-one
fibration. Here we use the canonical double cover to enumerate the
obstructed bundles for a specified determinant. This also determines
the involution on the local equations, which is needed for the
fixed scheme and the sign of the degree.

\subsection{A polarization and eight direct images}\label{subsec:kum}

We use the first surface of Mendes Lopes and Pardini
\cite[\S3, Example~1 in the preprint]{MLP}. Take $T=\C/(\Z+i\Z)$ and an elliptic curve
$T'$ not isogenous to $T$. For either curve $A$ put $A[2]=\ker(2\colon A\to A)$.
Choose nonzero points $\alpha\in T[2]$, $\beta\in T'[2]$ with $i\alpha=\alpha$.
Let $K$ be the Kummer K3 surface obtained by resolving the quotient of
$T\times T'$ by simultaneous negation. On the product put
\begin{equation*}
 \sigma(z,w)=(z+\alpha,-w+\beta),\qquad
 g(z,w)=(iz,w),\qquad h=g^2 .
\end{equation*}
These maps commute and induce automorphisms of $K$. The image under
$\sigma$ of a point on the product can equal neither that point nor its
negative, by the two nonzero translations. The sixteen exceptional curves
are exchanged in pairs. Thus $\sigma$ acts freely and
$\pi\colon K\to S=K/\langle\sigma\rangle$ is the canonical double cover
of an Enriques surface. For the two-form $\Omega$ induced by
$\dd z\wedge\dd w$ one has $\sigma^*\Omega=h^*\Omega=-\Omega$.
We write $h$ also for the induced involution on $S$. Thus $f=h$,
and we use $\lambda\colon E\to h^*E$ for a lift, denoted by $h$ in
Section~\ref{sec:mono}. We reserve $H$ for a polarization on $S$ and
write $H_{\rm act}$ for the covering group of Section~\ref{sec:intro}.

Write $R_j,\sigma R_j$ for the eight pairs of exceptional curves and
$C_j\subset S$ for their images, $1\le j\le 8$. The $C_j$ are disjoint
with $C_j^2=-2$. Choose $v\in T[2]\setminus\{0,\alpha\}$ and take
$R_1,R_2,R_3$ over $(v,0),(iv,0),(0,0)$, respectively.
Set
\begin{equation}\label{eq:kum-data}
 D=K_S\otimes\OO_S(C_1+C_2-2C_3),\qquad
 c=c_1(D)_{\rm num},\qquad r=2,\qquad c_2=-2 .
\end{equation}
Here $c_2$ denotes the second Chern number, and numerical classes are
divisors modulo equality of intersections with every curve. We use
the intersection product on these classes. Thus $c^2=-12$ and
$4c_2-c^2=4$. Riemann--Roch with $\chi(S,\OO_S)=1$ and $K_S$
numerically trivial gives $\chi(E)=2+c^2/2-c_2=-2$ and, for a bundle,
$\chi_0=\chi(\End_0E)=-1$. Its Mukai vector in the convention
of \cite[preprint, pp.~1--2]{Yos} is
\begin{equation*}
 v(E)=(2,c,\chi(E)-1)=(2,c,-3),\qquad
 \langle v(E),v(E)\rangle=c^2-2\cdot 2\cdot(-3)=0 .
\end{equation*}
The vector is primitive since $c$ cannot be twice an integral numerical
class. Such a half would have square $-3$, whereas all squares are even
by Riemann--Roch.

We record the algebraic classes upstairs. The rational N\'eron--Severi
space of $T\times T'$ is spanned by the two fibre classes. Indeed a
line bundle trivialized along the coordinate axes gives a morphism
$T\to\operatorname{Pic}^0(T')$ preserving zero, necessarily zero by
nonisogeny, so the bundle is trivial by the see-saw principle.
Blowing up the sixteen two-torsion points adds their exceptional classes.
Pullback from $K$ to this blowup is rationally injective by the degree-two
formula for pushforward. The two pencils induced by the projections and
the sixteen exceptional curves already give eighteen independent classes
on $K$, as their pullbacks are nonzero multiples of the indicated basis.
Consequently $h$ acts trivially on $\operatorname{Pic}(K)$, since it
fixes each basis element and the Picard group of a K3 surface is
torsion free with trivial identity component. It also acts trivially on
numerical divisor classes on $S$. The $(-1)$-eigenspace of $\sigma^*$
on rational divisor classes on $K$ has orthogonal basis
\begin{equation*}
 \delta_j=R_j-\sigma R_j,\qquad \delta_j^2=-4,\qquad 1\le j\le 8 .
\end{equation*}

For a positive-rank torsion-free sheaf $V$ put
$\mu_H(V)=c_1(V)\cdot H/\operatorname{rk}V$. Slope semistability means
$\mu_H(A)\le\mu_H(V)$ for every saturated subsheaf $A$ of rank
strictly between zero and $\operatorname{rk}V$, with strict inequality
for stability. For pairs we test only $\Phi$-invariant subsheaves as in
Section~\ref{sec:mono}, before choosing a lift. All moduli spaces below
use \eqref{eq:kum-data} and the polarization of the following lemma.

\begin{lem}\label{lem:kum-moduli}
There is an $h$-invariant polarization $H$ perpendicular to $c$ for
which every slope semistable torsion-free sheaf of type
\eqref{eq:kum-data} is a stable bundle. The coarse space $M$ of these
bundles is projective and connected. All stable pairs have stable
underlying bundle. Their coarse space $X$ is affine of finite type over
$M$, and the two stacks with determinant identification are
$\mu_2$-gerbes over $M$ and $X$.
\end{lem}

\begin{proof}
The hyperplane $c^\perp$ meets the ample cone. Pull back an ample class
from the quotient surface with the eight curves contracted, then subtract
a sufficiently small positive rational multiple of $\sum_{j=1}^8 C_j$.
The negative of this sum is relatively ample on the resolution, by its
positive degree on every contracted curve. The resulting class meets all
eight curves equally. We must move it within $c^\perp$. In fact when
$H\cdot C_1=H\cdot C_2$ the sum
$\OO_S(C_1-C_3)\oplus K_S(C_2-C_3)$ is strictly slope semistable
with the specified invariants.

For a saturated rank-one subsheaf of equal slope, let $a$ be its
numerical class and $t$ the sum of the lengths of the point defects
of the subsheaf and quotient in their double duals. Then
\begin{equation*}
 c_2=a\cdot(c-a)+t,\qquad
 \gamma=2a-c\ne0,\qquad \gamma\cdot H=0,\qquad \gamma^2=4t-4 .
\end{equation*}
Since $\gamma\ne0$ and $H$ is ample, the Hodge index theorem gives
$4t-4<0$, hence $t=0$. The walls $\gamma^\perp$ with $\gamma^2=-4$
are locally finite in the ample cone, since the intersection form on
$H^\perp$ is uniformly negative definite as $H$ ranges over a compact
neighbourhood of an ample class. None contains $c^\perp$, since this
would require a rational proportionality factor with square $1/3$.
Choose a rational ample class in $c^\perp$ off the walls and clear
denominators. Taking the tensor product of a representing line bundle
with its $h$-pullback doubles the class and gives an invariant polarization.
This is general in the sense of \cite[preprint, Definition~0.1(2)]{Yos}.
Indeed the wall calculation works for every determinant of numerical
class $c$, and saturation cannot decrease slope. Averaging a K\"ahler
form in $c_1(H)$ over $h$ gives our $\omega$. The invariant divisors and the canonical line in
\eqref{eq:kum-data} give a lift on $D$ with square the identity.
An invariant Hermitian metric with $\Lambda_\omega F_D=0$ exists by
solving the scalar Poisson equation for the logarithm of the metric
relative to an invariant one. The source has mean zero by $H\cdot c=0$,
and the mean-zero solution is invariant.

A slope semistable sheaf $E$ of the given type is now stable, as is its double dual $U$,
since intersecting a subsheaf with $E$ leaves the slope unchanged.
For $\ell=\operatorname{length}(U/E)$ we have
\begin{equation*}
 \chi(\End_0U)=-1+4\ell,\qquad
 H^0(\End_0U)=0,\qquad h^2(\End_0U)\le1.
\end{equation*}
The bound follows by Serre duality since a nonzero map between
the stable bundles $U$ and $U\otimes K_S$ of equal slope is an
isomorphism, unique up to scalar. Thus $-1+4\ell\le1$ and $\ell=0$.
The reflexive sheaf $U$ is locally free on the smooth surface.
For a torsion-free sheaf $V$ of positive rank let
$p_V(n)=\chi(S,V\otimes H^{\otimes n})/\operatorname{rk}V$.
Gieseker semistability means $p_A(n)\le p_V(n)$ for every proper
nonzero subsheaf $A$ and all sufficiently large $n$ depending on $A$,
with strict inequality for stability. By comparing linear coefficients,
Gieseker semistability implies slope semistability, and slope stability
implies Gieseker stability. Hence $M$ is the entire fixed-determinant
fibre of the projective Gieseker moduli space for this Hilbert polynomial
\cite[Theorem~4.3.4]{HL}. As the vector is primitive of even rank and
$H$ is general, Yoshioka's connectedness theorem
\cite[arXiv version, Theorem~4.9]{Yos} applies with determinant $D$.
The construction below gives nonemptiness. The stable quotient is a
principal projective linear group bundle \cite[Corollary~4.3.5]{HL},
so universal bundles exist \'etale locally. Their determinants differ
from $D$ by lines from the base, which can be trivialized locally.
Scalar automorphisms preserving a chosen determinant identification
form $\mu_2$, giving the stated gerbe for bundles.

If the bundle $E$ of a stable pair were unstable, its maximal
destabilizing subsheaf $A$ would have rank one. The composite
$A\to E\otimes K_S\to(E/A)\otimes K_S$ induced by the field
vanishes since $\mu_H(A)>\mu_H(E/A)=\mu_H((E/A)\otimes K_S)$.
This contradicts pair stability. Conversely every field on a
stable bundle gives a stable pair. The trace-free
endomorphisms of the local universal bundles descend to a bundle
$\mathcal A$ on $S\times M$, since scalars act trivially. Write
$q\colon S\times M\to M$ for projection. The perfect complex
$Rq_*(\mathcal A\otimes\operatorname{pr}_S^*K_S)$ commutes with
derived base change and has amplitude in $[0,2]$ by its fibres.
In a local vector bundle representative
$[V^0\xrightarrow{d^0}V^1\to V^2]$, the equations $d^0(v)=0$ on the
total space of $V^0$ represent fields after every ordinary base change,
since there are no boundaries in degree zero. These local schemes glue
by representability, giving $X$ affine of finite type over $M$, hence
quasi-projective. The stack of pairs is the
pullback of the bundle gerbe.
\end{proof}

\begin{prop}\label{prop:kum-eight}
Exactly eight points $E\in M$ satisfy $H^2(S,\End_0E)\ne0$.
Each is $\pi_*L$ for a line bundle $L$ on $K$, unique up to $\sigma^*$.
All eight are fixed by $h$.
\end{prop}

\begin{proof}
By stability, Serre duality and $H^0(K_S)=0$, the condition is
$E\simeq E\otimes K_S$. Fix the trivialization of $K_S^{\otimes 2}$
from the covering algebra $\pi_*\OO_K=\OO_S\oplus K_S$.
The square of such an isomorphism is scalar and can be normalized
to one in exactly two ways. This defines a module over the covering
algebra, hence a line bundle $L$ upstairs. Indeed the module is
locally free on the \'etale cover by the idempotent decomposition,
and has rank one by connectedness and the rank downstairs.
The two normalizations exchange $L$ and $\sigma^*L$.
Conversely $\pi^*\pi_*L=L\oplus\sigma^*L$ has summands of equal
slope for $\pi^*H$, so $\pi_*L$ is semistable and hence stable
whenever it has the prescribed invariants. It is fixed by twisting
by $K_S$, and also by pullback by $h$ since $h^*L\simeq L$.

Set $l=c_1(L)$ and $\Delta=l-\sigma^*l$. For the specified invariants
we have
\begin{equation*}
 l+\sigma^*l=\pi^*c,\qquad l\cdot\sigma^*l=2c_2=-4,\qquad
 \Delta^2=(\pi^*c)^2-4l\cdot\sigma^*l=-8 .
\end{equation*}
In the basis $\delta_j$ every coefficient of $\Delta$ is integral.
Indeed $\Delta=2l-\pi^*c$ has even intersection with $R_j$ since
$c\cdot C_j$ is even, and $\delta_i\cdot R_j$ equals $-2$ for $i=j$
and zero otherwise. If $\Delta=\sum_{j=1}^8 m_j\delta_j$, then
$\sum_{j=1}^8m_j^2=2$. Thus $\Delta=\pm\delta_i\pm\delta_j$
with $1\le i<j\le8$.
Let $N$ be the sum of the two exceptional curves selected by the signs,
choosing $R_i$ for $+\delta_i$ and $\sigma R_i$ for $-\delta_i$, and
likewise for $j$. The line $L(-N)$ is invariant since its class is.
After rescaling a descent isomorphism to square to one, we get
$L=\OO_K(N)\otimes\pi^*B$ for a line bundle $B$ on $S$.
The norm of $\OO_K(N)$ is $\OO_S(\pi_*N)=\OO_S(C_i+C_j)$.
Multiplying by $\det\pi_*\OO_K=K_S$ gives
$\det\pi_*\OO_K(N)=K_S\otimes\OO_S(C_i+C_j)$. Thus the exact
determinant condition is
\begin{equation}\label{eq:kum-root}
 B^{\otimes2}\simeq\OO_S(C_1+C_2-2C_3-C_i-C_j).
\end{equation}
Conversely each such root and sign choice gives the required
determinant, and $\Delta^2=-8$ then gives $c_2=-2$.

The eight curves are partitioned into four pairs by the map
\begin{equation*}
 \big(T[2]\times T'[2]\big)/\langle(\alpha,\beta)\rangle
 \longrightarrow
 (T[2]/\langle\alpha\rangle)\times(T'[2]/\langle\beta\rangle).
\end{equation*}
It sends $[(z,w)]$ to $([z],[w])$. These are the pairs in
\cite[\S3, Example~1]{MLP}. Indeed translating
the origins there by points with doubles $\alpha,\beta$ gives the two
generators $\sigma$ and simultaneous negation composed with $\sigma$.
The labels on the right record the two special fibres through each
contracted point in the two elliptic pencils. By that example, the
sum of the curves in any two distinct pairs is divisible by two in
$\operatorname{Pic}(S)$. Since $v+iv=\alpha$, the curves $C_1,C_2$
form one pair. For that pair the right side of \eqref{eq:kum-root}
is $\OO_S(-2C_3)$. For each other pair the difference
$C_1+C_2-C_i-C_j$ is even because the sum is even. This gives
a root for all four pairs. Any choice outside the list shares exactly
one index with a listed pair. Dividing the two root equations would make the difference
of two disjoint exceptional curves downstairs twice a divisor, whose
square would then be $-1$. This contradicts evenness.

The two square roots for a given pair differ by $K_S$, so give the same
pullback. Indeed a two-torsion line pulls back trivially on the K3
surface and the two descents of the trivial line differ by $K_S$.
Simultaneous reversal of the signs replaces $L$ by $\sigma^*L$.
There are no further identifications by the classification of the two
module structures and the distinct values of $\Delta$ up to sign.
We obtain $4\cdot 2=8$ points.
\end{proof}

\subsection{The eight critical charts}\label{subsec:enr-charts}

Let $\mathcal B$ be the open substack of $\mathbf B_0$ of Section~\ref{sec:mono}
on which the bundle is stable and has the specified Chern classes. Its
truncation is the bundle gerbe over $M$.

\begin{prop}\label{prop:enr-local}
The only singularities of $M$ are ordinary nodes at the eight bundles
of Proposition~\ref{prop:kum-eight}. Elsewhere $M$ is a smooth curve.
The derived stack $\mathcal B$ is classical. The oriented pair space $X$
is $t_0(T^*[-1]M)$ with the cotangent orientation. Over each node it has
an analytic critical chart with potential and involution
\begin{equation}\label{eq:enr-chart}
 W(x,y,p)=pxy,\qquad h(x,y,p)=(x,-y,-p).
\end{equation}
In particular $X$ is obtained from $M$ by attaching an affine line at
each node, with the origin of the line identified with the node.
\end{prop}

\begin{proof}
We first determine the number of equations, then compute the obstruction
to lifting a tangent vector through order two. This will also determine
which branch of each node is fixed.

Put $A^j=H^j(S,\End_0 E)$ for $0\le j\le2$.
By \cite[Proposition~3.2 and \S11.4]{I} the tangent complex of
$\mathcal B$ at $E$ is $R\Gamma(S,\End_0 E)[1]$.
Stability gives $A^0=0$, so the cotangent complex has amplitude $[-1,0]$.
We can use derived schemes \'etale over $\mathcal B$ near every point.
Indeed, in a smooth atlas take functions vanishing at the chosen point
whose relative differentials are a basis. The map to the corresponding
affine space over $\mathcal B$ is \'etale near that point by the relative
Jacobian criterion. Pulling back by its zero section gives the required
chart. Its truncation is \'etale over $M$, as can be checked after
trivializing the $\mu_2$-gerbe and taking the finite \'etale cover
that chooses an isomorphism with the trivial object.

On this quasi-smooth derived scheme a minimal chart
\cite[arXiv version, Proposition~2.3(i)]{Kin} exhibits the derived zero locus of
$\dim A^2$ functions with vanishing first derivatives on a smooth space
of dimension $\dim A^1$. Indeed these two dimensions are the dimensions
of the cokernel and kernel of the differential of the section.
Since $\dim A^1=1+\dim A^2$ and $\dim A^2\le1$ by duality and
stability, the chart is a smooth curve when $A^2=0$. At each of the
eight remaining points it has one equation $s=0$ in a smooth surface.

Write $E=\pi_*L$ at one of these points and set
$P=L\otimes(\sigma^*L)^\vee$. On $K$ the bundle
$\pi^*E=L\oplus\sigma^*L$ has trace-free diagonal endomorphisms
with deck action by the sign character. The off-diagonal summands
$P$ and $\sigma^*P=P^\vee$ are interchanged. Taking invariants gives
\begin{equation*}
 \End_0 E\simeq K_S\oplus\pi_*P,\qquad
 A^1\simeq H^1(K,P),\qquad A^2\simeq H^2(K,\OO_K).
\end{equation*}
Indeed $H^1(S,K_S)=0$ and $P,P^\vee$ are nontrivial of degree zero
for $\pi^*H$, so neither has a nonzero section. The last identification
takes the upper diagonal entry, since $\sigma$ acts by $-1$ on
$H^2(K,\OO_K)$.

For $u\in H^1(K,P)$ the corresponding class in $A^1$ pulls back to
\begin{equation*}
 a_u=\begin{pmatrix}0&u\\\sigma^*u&0\end{pmatrix}.
\end{equation*}
To lift from $\C[t]/(t^2)$ to $\C[t]/(t^3)$, first allow arbitrary
determinant. Choose an ordered affine trivializing cover of $S$ with
transition maps $g_{ij}$ from frame $j$ to frame $i$. Replace them by
$(1+t a_{ij}+t^2 b_{ij})g_{ij}$, where $a$ represents the tangent
class. On each triple overlap with $i<j<k$ transport endomorphisms
to frame $i$ by conjugation. The cocycle equation becomes
\begin{equation*}
 a_{ik}=a_{ij}+a_{jk},\qquad
 b_{ik}-b_{ij}-b_{jk}=a_{ij}a_{jk}.
\end{equation*}
The right side represents the \v Cech cup square, with composition
in the displayed order. The intersections are affine, so the class
vanishes exactly when the second equation has a solution. The trace
component in $H^2(S,\OO_S)$ vanishes on an Enriques surface. A bundle
lift also admits a compatible determinant identification, since the
difference between the two lifts of the determinant with prescribed
reduction lies in $t^2 H^1(S,\OO_S)=0$.
The upper left entry of $a_u\smile a_u$ on $K$ is
$u\smile\sigma^*u$. Pairing with $\Omega$ gives $B(u,u)$, where
\begin{equation}\label{eq:enr-obstruction}
 B(u,v)=\operatorname{Tr}_K\big(\Omega\,(u\smile\sigma^*v)\big)
 \qquad(u,v\in H^1(K,P))
\end{equation}
and $\operatorname{Tr}_K\colon H^2(K,K_K)\to\C$ is the Serre trace.
This is symmetric because the sign of $\sigma^*\Omega$ cancels the
sign from interchanging degree-one classes. It is nonsingular by Serre duality
and the isomorphism $\sigma^*\colon H^1(K,P)\to H^1(K,P^\vee)$.

Marked deformations over these Artin rings are computed by the same
\'etale chart, since the marking fixes the residual lift. Equivalently
one can use the marked deformations of \cite[\S11.4]{I}, with the field
set to zero. In local smooth coordinates the coefficient of $t^2$
in $s(tu+t^2v)$ is $s_2(u)+\dd s(0)v=s_2(u)$, where $s_2$ is the
quadratic part. Hence $s_2$ and $B(u,u)$ have the same zero set.
The latter is a pair of distinct lines in a complex plane by
nondegeneracy. Both linear factors must divide the nonzero quadratic
$s_2$, so the two forms are proportional. The holomorphic Morse lemma
now gives an ordinary node. The local
equation is a non-zero-divisor, so its Koszul complex resolves the
ordinary quotient. This proves classicality on the atlas and hence on
$\mathcal B$.

As $h$ acts trivially on $\operatorname{Pic}(K)$, it fixes each of the
eight bundles. An isomorphism $L\simeq h^*L$ and its deck transform
induce a lift on $E$ preserving the two summands upstairs. Rescale it
to respect the determinant. Conjugation on endomorphisms is unaffected.
The induced action on $A^2$ is $-1$ by $h^*\Omega=-\Omega$.
Naturality of the obstruction thus gives
$B(h^*u,h^*v)=-B(u,v)$, where pullback includes the chosen
identification. The action on $A^1$ is an involution because the square
of the lift is scalar. Each eigenspace is isotropic for $B$, so there
is one line of each sign. The two tangent lines of the node are exactly
these lines and the involution preserves both branches.

Choose coordinates on the two smooth branches with derivatives of signs
$+1,-1$ under pullback. Averaging a parameter $z$ by
$(z\pm h^*z)/2$ with the corresponding sign makes it an eigenfunction.
Extending each parameter by zero on the opposite branch defines functions
on the node, since functions on the two branches agree at the origin
precisely when they descend. Lifts $x,y$ to the smooth chart have
independent differentials and $s$ is a unit times $xy$.

The gerbe map $\mathcal B\to M$ has zero relative cotangent complex.
Consequently its shifted cotangent stack is the base change of
$T^*[-1]M$ and its orientation, including the square isomorphism, is
pulled back from $M$. By \cite[Proposition~3.2 and \S11.4]{I} the
truncation of this stack is the pair gerbe. Every stable pair is included
by Lemma~\ref{lem:kum-moduli}, so descent gives the asserted identification
on the entire coarse space.

For the single equation $s$, the shifted cotangent chart has potential
$ps$ on the dual of the equation line, with the chart orientation
\cite[arXiv version, Lemmas~2.7 and 2.19]{Kin}. Here one may shrink the smooth affine
chart to trivialize that line and to admit \'etale coordinates, then
pass to analytic coordinates and absorb the unit in $s$ into $p$.
The cotangent lift of $(x,y)\mapsto(x,-y)$ has sign $-1$ on the
multiplier, as $xy$ has sign $-1$. This gives \eqref{eq:enr-chart}.
The critical ideal is $(xy,px,py)$, the intersection of the three axis
ideals. The chart is defined over a neighbourhood in the base with
the full multiplier line. Over the smooth locus there is only the
zero section. This proves the description of $X$.
\end{proof}

\subsection{The cycle of components and its Haydys--Witten degree}

\begin{prop}\label{prop:enr-count}
The curve $M$ is a cycle of eight projective lines. The four alternate
components fixed pointwise by $h$ form the entire fixed scheme $F=X^h$.
With all determinant-compatible lifts and the two orientations
and normalization of Section~\ref{sec:mono}, we have
\begin{equation}\label{eq:enr-degree}
 N_{\rm cov}(h;X)=-8,\qquad N_I(h;X)=8,\qquad L(h,\mathcal P)=-8 .
\end{equation}
\end{prop}

\begin{proof}
With $q\colon S\times M\to M$ and the descended trace-free endomorphism
bundle $\mathcal A$, the tangent calculation gives
\begin{equation*}
 \mathbb T_M\simeq (Rq_*\mathcal A)[1],\qquad
 \omega_M\simeq\det\mathbb L_M\simeq\det Rq_*\mathcal A .
\end{equation*}
Indeed the tangent calculation descends along the gerbe, and the
dualizing line of this local complete intersection is the determinant
of its conormal complex by adjunction. Dualizing and shifting each
invert the determinant.

Let $j\colon C\to M$ normalize any irreducible component, put
$\mathcal A_C=(1\times j)^*\mathcal A$ and denote the projection
$S\times C\to C$ by $q_C$. Perfect base change gives
$j^*\omega_M\simeq\det Rq_{C*}\mathcal A_C$. We calculate the degree
on the smooth curve $C$ by numerical Riemann--Roch
\cite[Tag~02UO]{Stacks}. The trace pairing makes $\mathcal A_C$
self-dual, so its odd Chern characters vanish rationally. Likewise
$\operatorname{td}_1(S)=0$ rationally because $K_S$ is torsion. Hence
$\operatorname{ch}(\mathcal A_C)\operatorname{td}(S)$, with the Todd
class pulled back from $S$, has no term of codimension three.
Only its codimension-two term times $\operatorname{td}_1(C)$ contributes
on $S\times C$. The first factor integrates over each surface fibre
to $\chi_0$ by Riemann--Roch and the second integrates over $C$ to
$\chi(C,\OO_C)$. The virtual rank of $Rq_{C*}\mathcal A_C$ is $\chi_0$.
Thus
\begin{equation*}
 \deg j^*\omega_M
 =\chi(S\times C,\mathcal A_C)-\chi_0\,\chi(C,\OO_C)=0 .
\end{equation*}
Here the curve formula for a perfect complex follows by additivity.

Let $b$ count the branches on $C$ over the nodes, counting both
preimages of a self-node. Pullback of the dualizing line gives the
canonical line of $C$ twisted by those $b$ points, as the local
generator at $xy=0$ restricts to $\dd x/x$ and $-\dd y/y$.
Hence $2g(C)-2+b=0$. Connectedness and the existence of nodes
exclude $b=0$. Every normalization is therefore a projective line
with two marked points. In the dual graph the vertices are components
and each node gives an edge joining the components of its two branches.
The graph is connected with valency two at every vertex and eight edges.
It must be a cycle of length eight.

By \eqref{eq:enr-chart}, the involution fixes each node and preserves
each branch. It preserves every component and fixes both of its marked
points. In a coordinate with those points at $0,\infty$ it acts by
$z\mapsto z$ or $z\mapsto -z$. At each node precisely one branch has
positive sign. The pointwise fixed lines therefore alternate around
the cycle. There are no other fixed points on the affine lines, and
the fixed ideal at a node is $(y,p)$ in the critical ring. Thus $F$
is the disjoint union of four smooth projective lines, also as a scheme.

At a point of a fixed line away from the nodes the only nonzero $A^j$ is the
one-dimensional invariant $A^1$. At a node the invariant part of
$A^1$ still has dimension one and that of $A^2$ is zero. Thus
$\chi_h=-1$ on $F$. Its Behrend function $\nu_F$ is $-1$, the sign
of its smooth dimension. The projectivity hypothesis in
Section~\ref{sec:mono} now holds. With all determinant-compatible lifts,
\cite[Theorem~G]{I} gives
\begin{equation*}
 N_{\rm cov}(h;X)=\chi(F,\nu_F),\qquad
 N_I(h;X)=\chi(F,(-1)^{\chi_h}\nu_F)=(-1)^{\chi_0}L(h,\mathcal P),
\end{equation*}
where $\chi(F,\psi)=\sum_{a\in\Z}a\,\chi_c(\psi^{-1}(a))$ for a
constructible integer-valued function $\psi$, with $\chi_c$ the
compactly supported Euler characteristic. Since $\chi_c(F)=4\cdot2$
and $\chi_0=-1$, this proves \eqref{eq:enr-degree}.
\end{proof}

For comparison, take $f=\id$ with trivial determinant transport.
On $S\times S^1$ each point of $X$ admits the identity lift. The
punctured Higgs lines therefore give irreducible stationary solutions
with $B^{2,0}=\sqrt2\,\Phi\ne0$. This is a statement about solutions,
since $X^{\id}=X$ fails the projectivity hypothesis for the degree.
For $f=h$ exactly the points of $F$ admit lifts, so every pair counted
in \eqref{eq:enr-degree} has $\Phi=0$. Both choices satisfy
\eqref{eq:action}, with the trivial group and the order-two group
respectively, and stability before lifting implies stability with any
lift. Thus Theorem~\ref{thm:kh} applies to both. For $f=h$ the two lifts
$\lambda$ and $-\lambda$ of a fixed pair have the same return
$h^*\lambda\circ\lambda\in\mu_2$, which we do not prescribe.
Figure~\ref{fig:enr} shows where the nonzero fields occur.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, line cap=round]
 \foreach \i in {0,...,7}{
  \coordinate (n\i) at ({22.5+45*\i}:1.73);
  \draw[densely dashed,line width=.62pt] (n\i)--({22.5+45*\i}:2.47);
 }
 \foreach \i/\j in {0/1,2/3,4/5,6/7}
  \draw[line width=.66pt] (n\i)--(n\j);
 \foreach \i/\j in {1/2,3/4,5/6,7/0}
  \draw[blue!50!black,line width=2pt] (n\i)--(n\j);
 \foreach \i in {0,...,7}
  \fill (n\i) circle (1.7pt);
 \node at (0,0) {$M$};
 \begin{scope}[xshift=3.15cm,every node/.style={anchor=west,font=\small}]
  \fill (.47,1.2) circle (1.7pt);
  \node at (1.16,1.2) {Node of $M$};
  \draw[blue!50!black,line width=2pt] (0,.4)--(.94,.4);
  \node at (1.16,.4) {Pointwise fixed $\mathbb P^1$};
  \draw[line width=.66pt] (0,-.4)--(.94,-.4);
  \node at (1.16,-.4) {$\mathbb P^1$ with $z\mapsto-z$};
  \draw[densely dashed,line width=.62pt] (0,-1.2)--(.94,-1.2);
  \node at (1.16,-1.2) {Higgs line with $p\mapsto-p$};
 \end{scope}
\end{tikzpicture}
\caption{Incidence of the components of $X$. Each segment represents
a curve. At a node the thick, thin and dashed segments are the
$x$-, $y$- and $p$-axes of \eqref{eq:enr-chart}, respectively.}
\label{fig:enr}
\end{figure}

For a holomorphic map $k\colon U\to\C^m$ on a coordinate ball
$U\subset\C^n$, let $k_\R\colon U_\R\to\R^{2m}$ record the real and
imaginary parts of each component, in that order. Write $Z^{\rm der}(k)$
for the functor $h_{K_{k_\R}}$ of \eqref{eq:chart}. In particular,
on a real test $T=(Z,\OO)$ it is given on the opens of $Z$ by
\begin{equation*}
 Z^{\rm der}(k)(\OO)
   \simeq\hofib_0\big(\OO(U_\R)\xrightarrow{\OO(k_\R)}\OO(\R^{2m})\big).
\end{equation*}

\begin{cor}
Fix a node~$E$\label{cor:enr-germ} and the zero Higgs field. Choose a local section of
the central gerbe on the sheet of the specified lift. At the corresponding
Haydys--Witten solution the quotient $\mathcal Q$ has the following local
presentations on the full site $\mathsf T_\R$.
\begin{align*}
 f=\id,\ \text{identity lift}\quad&
 B\mu_2\times Z^{\rm der}\big((x,y,p)\longmapsto(py,px,xy)\big),\\
 f=h,\ \text{either compatible lift}\quad&
 B\mu_2\times Z^{\rm der}\big(x\longmapsto 0\in\C\big).
\end{align*}
The domains are balls about the origins in $\C^3$ and $\C$,
respectively. In the second chart the ordinary fixed curve is smooth
but its derived chart retains two real Koszul generators of degree
$-1$ with zero differential.
\end{cor}

\begin{proof}
The groups $H_{\rm act}$ are $\Z/2$ for $f=\id$ and $\Z/4$ for $f=h$,
since $G^0$ is trivial and $r=2$. The generator acts by the chosen
lift. In the second case its fourth power is the identity because
$h^*\lambda\circ\lambda$ is a sign. By the tangent formula in the
proof of \cite[Proposition~3.2]{I}, forgetting the linearization
induces the inclusion
\begin{equation*}
 R\Gamma(S,\End_0 E)^{H_{\rm act}}[1]\longrightarrow
 R\Gamma(S,\End_0 E)[1].
\end{equation*}
At the identity lift the action is trivial. The relative cotangent
complex is perfect with zero fibre, so vanishes near this point.
The forgetful map is therefore \'etale there, by local finite
presentation, and the identity linearization supplies its inverse
on this sheet. Shifted cotangents pull back along \'etale maps.
By the chart construction in Proposition~\ref{prop:enr-local} the
shifted cotangent of the node is the derived critical locus of $pxy$,
the derived zero of $\dd(pxy)=py\,\dd x+px\,\dd y+xy\,\dd p$.

For $f=h$ the invariant tangent complex has cohomology only in degree
zero. Indeed taking invariants is exact by averaging, and
$\dim (A^1)^h=1$, $(A^2)^h=0$. Thus a minimal \'etale bundle chart
as in Proposition~\ref{prop:enr-local} is a smooth curve. To identify
the sheet, restrict the gerbe of lifted pairs of \cite[\S11.4]{I}
to the zero section over $M^h$. This is a $\mu_2$-gerbe over the
finite \'etale torsor of lifts. Every lift gives the required
$\Z/4$-linearization by the return calculation above. Locally the
chosen sheet therefore has the coordinate $x$ of the fixed branch.
Its shifted cotangent is the derived zero of the zero one-form
$0\,\dd x$. In both cases a local section identifies the bundle
gerbe with the product by $B\mu_2$. Its relative cotangent complex
vanishes, so the same factor persists on shifted cotangents.

To pass to arbitrary tests, first work in algebraic \'etale coordinates.
On affine space the realization $\mathscr A$ of
Proposition~\ref{prop:analytification} evaluates the coordinate tuple
in $\OO_\C(\C^n)$ by freeness of the polynomial algebra. Restricting
the residues to a ball $U$ gives $\OO(U_\R)$ by \eqref{eq:open}.
For an \'etale chart with a chosen local inverse on residues,
the coordinate projection still gives an equivalence. At a stalk
the implicit function argument of that proposition gives a lift
on $\pi_0$. Two lifts with the same residue have difference killed
by a matrix of divided differences reducing to the invertible
Jacobian, hence coincide. The derived lifts over this ordinary
lift form a contractible space. This proves the assertion on
hypersheaves by testing stalks.

Over $\C$ the group $\mu_2$ is the disjoint union of two points. Applying Proposition~\ref{prop:analytification} to its group nerve shows that the classifying stack realizes to the $B\mu_2$ of Section~\ref{sec:functors}, since finite products and geometric realizations are preserved.

The realization preserves the finite limits defining derived zeros.
The holomorphic coordinate changes of \eqref{eq:enr-chart} act
by analytic substitution on $\OO_\C$. Under $z=\varphi(w)$, the
column of partial derivatives transforms by the invertible matrix
$D\varphi(w)^{\mathsf t}$ after substitution. This preserves the
zero section and identifies the homotopy fibres. We thus obtain
the displayed real charts, which Theorem~\ref{thm:kh} identifies
with the corresponding opens of $\mathcal Q$.
\end{proof}

\paragraph{Rigidity in the two charts.}
Both charts in Corollary~\ref{cor:enr-germ} have zero differential at the
origin. In the first, the deformation $(x,y,p)=(t,t,0)$ over
$\R[t]/(t^2)$ does not lift to $\R[t]/(t^3)$, since $xy=t^2$
for every choice of second-order corrections. In the second, the
equation vanishes identically. Nevertheless neither chart is
Postnikov continuous. At the chosen solution $z$ the real tangent
dimensions are
\[
 d_z=6\quad(f=\id),\qquad d_z=2\quad(f=h).
\]
For each lift specified in Corollary~\ref{cor:enr-germ}, the completed marked stalk
of~\eqref{eq:markedlinear} has one copy of the group in~\eqref{eq:tail}
per real tangent coordinate. The exponents record coordinate
multiplicities. Interleaving sequences identifies the two positive
finite powers as abstract vector spaces. In both cases the direct marked stalk is
contractible. This applies Theorem~\ref{thm:post} at the singularity
and along the smooth fixed curve without any change of test.

\subsection{The two supports and the involution}\label{subsec:enr-support}

Retain the whole pair space $X$ of Proposition~\ref{prop:enr-count},
including the noncompact Higgs lines. Write $\rho\colon X\to M$ for
the projection and
for $j\in\Z$ write
\begin{equation*}
 u_j\colon \HH_c^j(X,\mathcal P)\longrightarrow\HH^j(X,\mathcal P)
\end{equation*}
for the map forgetting supports. The two cohomologies give the same
supertrace for $h$. The map between them detects how the projective
components meet.

\begin{prop}\label{prop:enr-support}
With the cotangent orientation, the only nonzero groups have the
following dimensions over $\C$.
\begin{equation*}
\begin{array}{rccc}
\toprule
 j & \dim\HH_c^j(X,\mathcal P)&\dim\HH^j(X,\mathcal P)&
 \operatorname{rank} u_j\\
\midrule
 -1&1&8&1\\
  0&1&1&0\\
  1&8&1&1\\
\bottomrule
\end{array}
\end{equation*}
On both groups in every degree, $h^*=\id$ and $\tau=-\id$.
In particular the supertrace of $h^*\tau$ on the graded image is $2$,
whereas on compactly supported cohomology it is $8$.
\end{prop}

\begin{proof}
By Proposition~\ref{prop:enr-local} the base $M$ has its classical
local complete intersection structure and $X=t_0(T^*[-1]M)$.
The orientation is the one descending from the fixed-determinant
gerbe. The separated projective curve $M$ has virtual dimension one.
For a projective embedding $M\hookrightarrow\mathbb P^n$ with ideal
$\mathcal I$, the conormal complex
$[\mathcal I/\mathcal I^2\to\Omega^1_{\mathbb P^n}|_M]$ supplies
the required global resolution in degrees $-1,0$. Since the embedding
is regular and $M$ has its classical structure, its virtual class
is the fundamental class. Thus the comparison at the end of
Section~\ref{sec:mono} identifies $u_j$ with
\begin{equation}\label{eq:enr-support}
 H^{j+1}(M,\C)\xrightarrow{\ \cap[M]\ } H_{1-j}(M,\C).
\end{equation}
Here $M$ is proper and the sign of the virtual class is positive.

Index the components by $M_1,\ldots,M_8$ in cyclic order, with
$M_9=M_1$, and let $q_i=M_i\cap M_{i+1}$ for $1\le i\le8$.
Regarding sheaves on closed subsets as extended by zero, the
normalization sequence is
\begin{equation*}
 0\longrightarrow\C_M\longrightarrow\bigoplus_{i=1}^8\C_{M_i}
 \xrightarrow{\ \Delta\ }\bigoplus_{i=1}^8\C_{\{q_i\}}
 \longrightarrow0 .
\end{equation*}
At $q_i$, $\Delta$ subtracts the value on $M_i$ from that on
$M_{i+1}$. Exactness follows on stalks since the two values must agree
to descend. On global sections the difference map is
$(a_i)_{i=1}^8\mapsto(a_{i+1}-a_i)_{i=1}^8$, with $a_9=a_1$.
Its kernel and cokernel have dimension one, and each $M_i$
contributes one class in degree two. For $j=-1$, the unit maps to
$\sum_{i=1}^8[M_i]$. For $j=0$, each degree-one class restricts to zero on
every $M_i$, so its cap product with this sum vanishes. For $j=1$,
the map adds the eight degrees in $H_0(M,\C)=\C$. This proves the table.

To fix the sign of the action, transport the linearization of
$R\rho_!\mathcal P$ along the dimensional reduction isomorphism
$R\rho_!\mathcal P\simeq\C_M[1]$. It differs from the usual pullback
by a scalar, since $M$ is connected and
$\operatorname{End}(\C_M[1])=H^0(M,\C)=\C$ in the derived category.
The usual pullback acts trivially on $H^\bullet(M,\C)$ by the
normalization calculation, as $h$ fixes every component, node and
branch. Its supertrace after shifting by one is $-8$. The equality
$L(h,\mathcal P)=-8$ in \eqref{eq:enr-degree} forces the scalar to
be $1$. The same argument for $R\rho_*\mathcal P\simeq
\omega_M^\bullet[-1]$ uses Verdier duality to identify its endomorphisms
with the scalars. The usual action on homology is trivial, and the
nonzero equivariant map $u_{-1}$ fixes the scalar on this side too.

Here the virtual rank $d=-\chi_0$ equals one. Around the phase
circle the real Fredholm orientation returns with sign $+1$ by
Proposition~\ref{prop:phase-real}, while the square-compatible lift
of the cotangent orientation returns with sign $-1$ by
Lemma~\ref{lem:phase-root}. The entire space $X$ is phase invariant.
Proposition~\ref{prop:phase-trace} gives $\tau=-\id$ in both columns.
The two odd-degree images contribute $1+1=2$ to the supertrace
of $h^*\tau$, and the compactly supported groups give $1-1+8=8$.
\end{proof}

\subsection{Varying a linear function at a node}\label{sec:node-jordan}

Proposition~\ref{prop:enr-support} gives scalar monodromy on the
cohomology of the whole pair space. A second vanishing cycle functor detects how
the three branches meet. Keep the potential fixed and vary the linear
function used in this second functor.

At any of the eight nodes use the chart
$z=(z_1,z_2,z_3)=(p,x,y)$, $W=z_1z_2z_3$, on a small open polydisc $U$
of radius $\varepsilon$. Write $C$ for the union of the three coordinate axes
in $U$. Fix a section of the orientation torsor on the contractible
space $C$. By \eqref{eq:phase-normalization},
$\mathcal P|_C\simeq(\phi_W\C_U)[2]|_C$. For $a,b\in S^1$ put
\begin{equation*}
 \ell_{a,b}=ap+b(x+y),\qquad
 V^j_{a,b}=H^j\big((\phi_{\ell_{a,b}}[-1](\mathcal P|_C))_0\big).
\end{equation*}
Here $j\in\Z$, and the second functor uses $\ell_{a,b}|_C$. Use
the positive real ray in each nearby cycle construction. Positive loops
in $S^1$ are counterclockwise, and matrices act on columns.

\begin{prop}\label{prop:node-jordan}
The groups $V^j_{a,b}$ vanish for $j\ne 0$. In degree zero they form
a rank-two local system on $(S^1)^2$. In a single basis at $(1,1)$,
positive transport around the $a$ and $b$ circles, respectively, has
matrices
\begin{equation}\label{eq:node-jordan}
 \begin{pmatrix}1&0\\-1&1\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0\\-2&1\end{pmatrix}.
\end{equation}
\end{prop}

\begin{proof}
We first describe specialization for $W$ on a space of angles. For
the second specialization we track the three circles lying over the
moving test points. Their swept surfaces compute transport on relative
homology. Use complex coefficients throughout. Let $L=\R/\Z$ and put
\begin{equation*}
 \Theta=\{(\theta_1,\theta_2,\theta_3)\in L^3:
                     \theta_1+\theta_2+\theta_3=0\}.
\end{equation*}
Put $D_0=W^{-1}(0)$ and consider the map
\begin{equation*}
 \rho\colon\{r\in[0,\varepsilon)^3:r_1r_2r_3=0\}\times\Theta
           \longrightarrow D_0,\qquad
 (r,\theta)\longmapsto (r_j e^{2\pi i\theta_j})_{j=1}^3 .
\end{equation*}
It is proper. Above a compact subset of $D_0$ the radii are bounded
by some $\varepsilon'<\varepsilon$ and the preimage is closed in
$[0,\varepsilon']^3\times\Theta$. After forgetting monodromy we claim
$\psi_W\C_U\simeq R\rho_*\C$, with specialization given by the unit.

In the universal cover definition \cite[Definition~4.11]{Max} the
space over $U\setminus D_0$ has all $r_j>0$, angles in $L^3$ and
$s\in\R$ with $s\bmod\Z=\sum_{j=1}^3\theta_j$.
Allow $r_j=0$ while retaining all angles and the lift. The derived
direct image of the constant sheaf under the inclusion of the positive
radii into this larger space is constant, by the local product with
half intervals. Push forward to $U$ and restrict the result to
$D_0$. Restriction of sections to $r_1r_2r_3=0$ and $s=0$ defines a
map to $R\rho_*\C$. At a point with $k$ vanishing coordinates,
take small discs about zero in those coordinates and small sectors
in the others. The preimage in the larger space retracts onto the
fibre of $\rho$ at the point. Indeed the radii and the sector angles
contract, and the angle of one vanishing coordinate is determined by
$s$ and the other angles. Contracting $s$ to zero leaves $L^{k-1}$.
This computes the source stalk on a neighbourhood basis. Proper base
change computes the target stalk on the same fibre, so the restriction
is a quasi-isomorphism compatible with the unit.

Write $C^\bullet(Y)$ for singular cochains of a space $Y$ and
$\widetilde C^\bullet(Y)=\operatorname{Cone}(\C\to C^\bullet(Y))$
for the cone of the constants. The preimage $\rho^{-1}(C)$ retracts
to $\rho^{-1}(0)=\Theta$ by radial contraction. Since $C$ contracts
to $0$, proper base change and the vanishing cycle triangle give
\begin{equation*}
 R\Gamma(C,\mathcal P|_C)\xrightarrow{\sim}\mathcal P_0
             \simeq\widetilde C^\bullet(\Theta)[2].
\end{equation*}
On each punctured axis the map
$\ell_{a,b}$ is multiplication by a unit and $\mathcal P$ is locally
constant. The specialization to the second nearby cycles can therefore
be computed by restriction to the three points over any fixed
$0<\delta<\varepsilon$. Indeed, on each axis the lift of the punctured target
disc to its universal cover is contractible, and evaluation at the lift
of $\delta$ on the chosen ray computes its sections. These evaluations
work simultaneously over the parameter torus.

Write $(a,b,b)=(e^{2\pi i t_j})_{j=1}^3$ with $t_j\in L$. The test
point on axis $j$ has $z_j=\delta e^{-2\pi i t_j}$. Its $\rho$-fibre
maps to the circle $\theta_j=-t_j$ in $\Theta$. In coordinates
$(\theta_1,\theta_2)$ on $\Theta$,
parametrize their disjoint union by the map
\begin{equation*}
 g_t\colon\coprod_{i=1}^3 L_i\longrightarrow\Theta,\qquad
 u\longmapsto
 \begin{cases}
  (-t_1,-u)& i=1,\\
  (u,-t_2)& i=2,\\
  (t_3-u,u)& i=3,
 \end{cases}
\end{equation*}
where each $L_i$ is a copy of $L$ oriented by increasing $u$.
Radial contraction preserves angles, so the second specialization is
restriction along $g_t$, reducing constants separately on each axis.
Taking $\phi_{\ell_{a,b}}[-1]$ means taking its homotopy fibre. Thus
the complex at the origin is
\begin{equation}\label{eq:node-relative}
 \hofib\left(\widetilde C^\bullet(\Theta)
       \xrightarrow{g_t^*}\bigoplus_{i=1}^3\widetilde C^\bullet(L_i)
       \right)[2].
\end{equation}
For a path parametrized by an interval $I$, or a contractible open
parameter neighbourhood $I$, the same restriction uses the map
\begin{equation*}
 I\times\coprod_{i=1}^3 L_i\longrightarrow I\times\Theta,\qquad
 (v,u)\longmapsto (v,g_{t(v)}(u)).
\end{equation*}
Indeed multiplication by the corresponding phase on each punctured
axis identifies the lifted target discs with a fixed cover over $I$.
Evaluation at $\delta$ gives the moving circles above, while the
contraction to $\Theta$ is independent of $v$. Reduction uses
constants on $I$ on each component. Restriction to any parameter
value is a quasi-isomorphism on both terms, hence also on their
homotopy fibre. These restrictions identify the cohomology as a
local system and compute its transport by comparing the endpoints.

The three oriented circle classes map to $(0,-1),(1,0),(-1,1)$ in
$H_1(\Theta,\C)$. Thus $g_t^*$ on $H^1$ is injective with one-dimensional
cokernel. In particular, the original stalk of $\mathcal P$ has dimensions
$2,1$ in degrees $-1,0$ from the reduced cohomology of $\Theta$.
As the reductions kill all constants on each side,
\eqref{eq:node-relative} has cohomology only in degree zero.
Removing the reductions before taking the fibre does not change this
degree, since the fibre of $\C\to\C^3$ has cohomology only in degree one
before shifting. Thus $V^0_{a,b}$ is the dual of $H_2(g_t)$,
the second homology of the mapping cone of the induced map on
singular chains. Its long exact sequence gives
\begin{equation*}
 0\longrightarrow H_2(\Theta,\C)\longrightarrow H_2(g_t)
 \longrightarrow
 \ker\left(\bigoplus_{i=1}^3 H_1(L_i,\C)\longrightarrow H_1(\Theta,\C)\right)
 \longrightarrow0 .
\end{equation*}

Write $C_k(Y)$ for singular chains and orient $\Theta$ by
$(\theta_1,\theta_2)$. Its fundamental class gives $\beta\in H_2(g_t)$.
Let $w$ be the sum of the three positively oriented circle cycles.
Their images sum to zero in homology and the first two are independent,
so $[w]$ generates the kernel. Choose a lift $\gamma$ of $[w]$.
We use the following convention for relative chains in degree $k$.
\begin{equation*}
 (D,w')\in C_k(\Theta)\oplus C_{k-1}\Big(\coprod_{i=1}^3 L_i\Big),\qquad
 \partial_{\rm rel}(D,w')=(\partial D-g_{t*}w',-\partial w').
\end{equation*}
Thus $\gamma$ is represented by $(D,w)$ with $\partial D=g_{t*}w$.
For an interval $I=[0,1]$ project $I\times\Theta$ onto $\Theta$,
a homotopy equivalence. The family map then becomes
$G(v,u)=g_{t(v)}(u)$. In its relative complex,
\begin{equation*}
 \partial_{\rm rel}(0,-I\times w)=(G_*(I\times w),w_1-w_0),
\end{equation*}
where $w_0,w_1$ are the copies of $w$ at the endpoints. Thus
$(D,w_0)$ and $(D+G_*(I\times w),w_1)$ represent the same class in
the family. Transport adds the swept chain with the interval factor
first.

For a loop with winding numbers $(m,n)\in\Z^2$ in $(a,b)$, the three
swept tori map to $\Theta$ with matrices on first homology
\begin{equation*}
 \begin{pmatrix}-m&0\\0&-1\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\-n&0\end{pmatrix},\qquad
 \begin{pmatrix}n&-1\\0&1\end{pmatrix}.
\end{equation*}
Their degrees are the determinants $m,n,n$. Hence transport fixes
$\beta$ and sends $\gamma$ to $\gamma+(m+2n)\beta$. The cohomology
pairing is preserved, so in the basis dual to $(\beta,\gamma)$ the
transport matrix is the inverse transpose. Taking $(m,n)=(1,0)$ and
$(0,1)$ gives \eqref{eq:node-jordan}.
\end{proof}

Each matrix has infinite order. The diagonal parameter loop rotates
the whole linear function, so it is equivalent to a negative turn
in the target of $\ell_{1,1}$. The target of $W$ has remained fixed
throughout this calculation.

\subsection{The monodromy filtration and endomorphisms}\label{sec:node-sheaf}

The local graded pieces at a triple point follow from the
normal crossing calculation of Dimca and Saito \cite[\S1.4, especially
(1.4.1)--(1.4.4) and the final paragraph]{DS}.
For $W=pxy$ the pairwise intersections of the coordinate planes
give the three axis summands in the middle degree of the monodromy
filtration on vanishing cycles. The triple intersection gives one
point summand on either side, after forgetting Tate twists. We
recover these pieces from Proposition~\ref{prop:node-jordan} to
identify the action of the parameter loop and determine how the
local calculations fit together on $X$. For the use of vanishing cycles along a generic linear form
to study the perverse kernel of $\id-M_W$, see
Massey~\cite[Theorem~2.5 and (3.1)]{MasE}. Here $W^{-1}(0)$ is a
surface, the support of the vanishing cycles is the curve $\operatorname{Crit}(W)$,
and $\id-M_W=\id+\tau$ by~\eqref{eq:phase-normalization}.

\begin{proof}[Proof of the sheaf assertions of Theorem~\ref{thm:enriques}]
Take kernels and images in the category of perverse sheaves on $X$.
Put $N=\tau+\id_{\mathcal P}$ and let $j\colon X^\circ\hookrightarrow X$
be the complement of $Z=\{q_1,\ldots,q_8\}$. Each $q_i$ is a node
of the base and a triple point of $X$. Over the smooth part of the
base we have a chart with zero potential on a smooth curve. On each
Higgs line away from its origin the substitution $x'=px$ gives the
transverse function $x'y$ in a chart of dimension three. Its Milnor
fibre is an annulus up to homotopy, with trivial monodromy on
cohomology, as one can rotate $x'$ through a full turn. Thus
$j^*\mathcal P$ is a rank-one local system shifted by one and
$j^*\tau=-\id$ by \eqref{eq:phase-normalization}. Since open
restriction is exact, $\operatorname{im}N$ is supported on $Z$.
Even at $q_i$, $N$ induces zero on ordinary stalk cohomology.
Rotating $p$ trivializes the Milnor fibres of $pxy$ over a target
circle in the polydisc. For another example of a nonzero square-zero
map invisible on stalk cohomology see \cite[Example~3.3 in the preprint]{MasK}.

Fix $q=q_i$ and use the invariant open chart $C$ of
Section~\ref{sec:node-jordan}. Write $\ell=\ell_{1,1}$ and, for a
perverse sheaf $\mathcal A$ on $C$, put
\[
 F_q(\mathcal A)=H^0\big((\phi_\ell[-1]\mathcal A)_q\big).
\]
For sheaves on $X$ we first restrict to $C$.
Since $\ell^{-1}(0)\cap C=\{q\}$, shifted vanishing cycles take
perverse sheaves on $C$ to vector spaces in degree zero by
\cite[Theorem~4.21(ii)]{Max}. Hence $F_q$ is exact. On a perverse
sheaf supported on $Z$ it returns the vector space at $q$, since
the nearby cycles vanish.

Let $A$ be the positive $a$-transport in \eqref{eq:node-jordan}.
On $C$ the phase action is $m_a(p,x,y)=(ap,x,y)$, so that
$\ell_{a,1}=\ell\circ m_a$. The change of variables
$(a,z)\mapsto(a,m_a z)$ makes the test function constant in $a$.
In the new coordinates the coefficient complex is pulled back
from $\mathcal P|_C$ by $(a,z)\mapsto m_{a^{-1}}z$. This comparison
identifies the specialization maps throughout the family. Indeed,
on the logarithmic covers the change of variables leaves the
logarithm of the test value fixed and respects the adjunction unit.
On each closed arc shorter than one turn Proposition~\ref{prop:phase-transport} makes the new
coefficient family constant in the parameter. For these constant
families the cover and specialization are products with the arc,
as is seen on stalks by shrinking to contractible subarcs. Indeed, over
such a subarc the projection from the product with the logarithmic cover
has contractible fibres and is proper when the subarc is closed. Its
direct image of the pulled-back coefficients is therefore the original
complex. Thus the transition maps on vanishing cycles are obtained by applying
$F_q$ to the coefficient transitions.

The coordinate change is the identity at $a=1$. The inverse phase
in the coefficients reverses the transport in \eqref{eq:phase-inverse}.
As $d=1$, we obtain
\begin{equation}\label{eq:node-phase}
 A=F_q\big((-\tau^{-1})^{-1}\big)=F_q(-\tau),\qquad
 F_q(N)=\id-A=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\end{equation}
Thus $\operatorname{im}F_q(N)$ has dimension one and $F_q(N)^2=0$.
Both $\operatorname{im}N$ and $\operatorname{im}(N^2)$ are supported
on $Z$. A perverse sheaf with this support is the direct sum of its
point contributions in degree zero. Exactness at all eight points
therefore gives
\[
 N^2=0,\qquad
 \mathcal P/\ker N\xrightarrow[\sim]{\,N\,}\operatorname{im}N
 \simeq\mathscr S=\bigoplus_{i=1}^8\C_{\{q_i\}} .
\]
The last isomorphism chooses a basis of each image line. Since
$\log(-\tau)=-N$, the filtration
$0\subset\operatorname{im}N\subset\ker N\subset\mathcal P$
is the monodromy filtration centred at zero, with successive graded pieces indexed by $-1,0,1$. Indeed $N$ lowers
the index by two and identifies the outer graded pieces.

For the middle piece $\mathcal K=\ker N/\operatorname{im}N$,
exactness and \eqref{eq:node-phase} give $F_q(\mathcal K)=0$ for
every $q\in Z$. Thus $\mathcal K$ has no nonzero subobject or
quotient supported on $Z$. It is the intermediate extension of
$j^*\mathcal P$ by \cite[\S2.7, p.~31 of the preprint]{dCM}.
Each of the sixteen components of $X^\circ$ is a copy of $\C^\times$,
with fundamental group generated by a small loop about a missing
triple point. Along any punctured axis near that point one can absorb
the nonzero coordinate into a transverse coordinate as above. This
gives a product with the same transverse function around the loop,
and the orientation torsor is trivial on $C$. Thus the rank-one
system has trivial transport on every component.

Write $\nu\colon\widetilde X\to X$ for the normalization. The sheaf
$\nu_*\C_{\widetilde X}[1]$ restricts to $\C_{X^\circ}[1]$.
Near each triple point it is the direct sum of the shifted constant
sheaves on the three discs, extended by zero. These are perverse,
with stalks in degree $-1$ and costalks in degree $1$ at the origin.
This gives the same intermediate extension, so
$\mathcal K\simeq\mathrm{IC}_X=\nu_*\C_{\widetilde X}[1]$.
\end{proof}

\begin{cor}\label{cor:node-end}
In the factorization of $N$ through its image, insert the projector
onto the summand supported at $q_i$ to obtain $N_i$. Then
\[
 \End(\mathcal P)=\C\,\id_{\mathcal P}\oplus
                  \bigoplus_{i=1}^8\C N_i,\qquad
 N=\sum_{i=1}^8N_i,\qquad N_iN_j=0\quad(1\le i,j\le8).
\]
Thus $\dim_{\C}\End(\mathcal P)=9$. The span of the $N_i$ is the Jacobson radical, and $\mathcal P$ is
indecomposable.
\end{cor}
\begin{proof}
An endomorphism acts by a scalar on each component of $X^\circ$.
At a triple point $q$, specialization for $\ell$ induces
\[
 H^{-1}(\mathcal P_q)\longrightarrow
 H^{-1}\big((\psi_\ell(\mathcal P|_C))_q\big)
 \simeq\C^3 .
\]
In the oriented circle bases of Section~\ref{sec:node-jordan} this
is restriction from $H^1(\Theta,\C)$ to the three circles in
\eqref{eq:node-relative}. Their homology classes sum to zero and
span a plane, so the image is $u_1+u_2+u_3=0$. By naturality the
diagonal action of the three branch scalars preserves this plane.
Applying it to $(1,-1,0)$ and $(0,1,-1)$ shows that the three
scalars agree. The cycle of projective lines connects all eight
triple points, and each Higgs line meets the cycle. Hence a single
scalar acts on $X^\circ$.

Subtracting this scalar times the identity leaves an endomorphism
with image supported on $Z$. It factors through a direct sum of
skyscrapers. For $\delta_i=\C_{\{q_i\}}$, adjunction gives
\[
 \Hom(\mathcal P,\delta_i)\simeq H^0(\mathcal P_{q_i})^\vee
 \simeq\C
\]
by the stalk calculation in Proposition~\ref{prop:node-jordan}.
Verdier self-duality of $\mathcal P$ \cite[Theorem~6.9]{BBDJS}
gives the same dimension for $\Hom(\delta_i,\mathcal P)$. Thus
composites through $\delta_i$ span at most one dimension. The
factorization of $N$ through its image gives a nonzero such composite
$N_i$ at every point. These maps are independent since $F_{q_i}$
detects $N_i$ and kills the other seven.

The product $N_iN_j$ vanishes for distinct points by disjoint
support, and $N_i^2=0$ since $N$ kills its image. Their span is a
square-zero ideal with quotient $\C$, hence the Jacobson radical.
For any idempotent $e$, either $e$ or $\id-e$ lies in this ideal
and must vanish. This proves indecomposability.
\end{proof}

\clearpage
\phantomsection
\hypertarget{stack-guide}{}
\section*{Notation and conventions}
\addcontentsline{toc}{section}{Notation and conventions}

The last column links to a definition or formula. On a fixed base $Z$ a map of coefficients points in the opposite direction to the corresponding map of tests. A functor evaluated on the structure $\OO$ gives a hypersheaf on $Z$. Its value on $T=(Z,\OO)$ is the space of sections.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.4}
\newcommand{\nhead}[1]{\par\medskip\phantomsection\addcontentsline{toc}{subsection}{#1}\noindent{\normalsize\bfseries #1}\par\smallskip}
\newcommand{\nrow}[3]{\raggedright $#1$ & \raggedright #2 & #3\\[4pt]}
\newcommand{\nsec}[1]{\S\ref{#1}}
\newcommand{\nthm}[1]{\hyperref[#1]{Thm.~\ref*{#1}}}
\newcommand{\nbar}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\newenvironment{nlist}{\par\noindent\begin{tabular}{@{}p{.213\linewidth}p{.628\linewidth}r@{}}\toprule
\textbf{Symbol}&\textbf{Convention}&\textbf{Location}\\\midrule}{\bottomrule\end{tabular}\par}

\nhead{Parameters and differential forms}
\begin{nlist}
\nrow{\mathsf D_k,\ \mathsf T_k}{Sites of analytic tests over $k=\R,\C$, presented by dg algebras and by structures with values in spaces, respectively.}{\nthm{thm:tests}}
\nrow{\Phi_k,\ N}{Passage to a simplicial resolution and its inverse by normalized chains with shuffle product.}{\eqref{eq:unitzig}}
\nrow{P_L,\ P'(A)}{Free presheaf on marked generators, and free resolution retaining the original open of each label.}{\nsec{sec:structures}, \nsec{sec:cells}}
\nrow{A_{\langle n\rangle},\ T_{\le n}}{Good truncation in degrees $\ge -n$, and truncation of the structure in homotopy degrees $\le n$.}{\nthm{thm:tests}}
\nrow{\mathcal D^p,\ \mathbb L_{\OO}}{Derived analytic $p$-forms. Weight one represents derivations into connective modules.}{\eqref{eq:coend}}
\nrow{\delta,\ \dd,\ E(p)}{Internal and exterior differentials. On $E(p)=\mathcal D^p[p]$ the internal differential is $(-1)^p\delta$.}{\eqref{eq:window}}
\nrow{C_{\le l}(p)}{Weights $p$ through $p+l$. Complete each such complex in cohomological degree, take the limit in $l$, then shift by $[j-p]$ for a closed form of degree $j$.}{\eqref{eq:completed}}
\end{nlist}

\nhead{The correspondence on real tests}
\begin{nlist}
\nrow{E_{\OO}(M)}{Extension of an analytic Banach manifold by finite-dimensional analytic plots.}{\eqref{eq:plots}}
\nrow{\mathcal Q}{Direct quotient of the homotopy fibre of the section $s$ at zero, with irreducible reduction and fixed determinant.}{\eqref{eq:direct}}
\nrow{B\mu_r,\ K_\kappa}{Scalar torsors and the derived zero locus of the finite-dimensional slice equation. Their product presents an open of $\mathcal Q$.}{\eqref{eq:chart}}
\nrow{H,\ b}{Group covering $G$ and element above $a_0$. Evaluation at $b$ gives the transport over $f$.}{\nsec{sec:twocomp}}
\nrow{\mathbf B,\ \mathbf Y}{Derived stack of $H$-linearized bundles with determinant identification, and its shifted cotangent stack $T^*[-1]\mathbf B$.}{\eqref{eq:Y}}
\nrow{R_V,\ R_o}{Complex coefficient algebra on an open $V$ and its filtered colimit over neighbourhoods of $o$. Take sections in spaces with the polynomial operations.}{\nsec{sec:realization}}
\nrow{Y_{\rm dir},\ \gamma}{Stable real analytic realization and equivalence $\gamma\colon\mathcal Q\to Y_{\rm dir}$. Stability uses subsheaves preserved by both $\Phi$ and the transport.}{\nthm{thm:kh}}
\nrow{V_x,\ d_x}{Infinitesimal deformations modulo gauge and their real dimension. Postnikov continuity is equivalent to $d_x=0$ for every $x$.}{\nthm{thm:post}}
\nrow{F^{\mathrm P},\ \eta_F}{Postnikov extension $T\mapsto\lim_n F(T_{\le n})$ and restriction $F\to F^{\mathrm P}$. In dg coordinates the two extensions recover $\Sol_I$ and $Y_I$.}{\nthm{thm:post}}
\end{nlist}

\clearpage
\nhead{Fields and comparison maps}
\begin{nlist}
\nrow{M_f,\ D_f}{Mapping torus of period $L$ and determinant line obtained by the unitary lift $\delta:D\to f^*D$.}{\nsec{sec:equation}}
\nrow{A,\ B,\ Q(B)}{Unitary connection, horizontal self-dual two-form and its quadratic bracket. The second output of $s$ contains $+2Q(B)$.}{\eqref{eq:hw}}
\nrow{\lambda_5,\ \omega_5}{Stationary one-form and its closed differential. The time integral in $\lambda_5$ is divided by $L$.}{\eqref{eq:primitive}}
\nrow{y,\ x,\ c,\ v}{Spatial pair $y=(\bar\partial_{A_S},B^{2,0}/\sqrt2)$, scalar $x=\Lambda_\omega B/2$, time component $c$ and reduced field $v=(y,c)$.}{\nsec{sec:bv}}
\nrow{E_a,\ S_a}{Variational section and action at a unit phase $a$. The comparison with the full equation rotates the field by $u=ia$.}{\eqref{eq:bvfield}, \eqref{eq:bvaction}}
\nrow{\gamma,\ p,\ q,\ Q}{In the BV system, the ghost and two antifields have degrees $1,-1,-2$. The vector field $Q$ has degree $1$.}{\eqref{eq:bvvector}}
\nrow{\mathcal B_a,\ F_1}{BV stack on the Postnikov extension and the symplectic equivalence $F_1\colon\mathcal B_1\to\mathcal Q^{\mathrm P}$ preserving ordinary solutions.}{\eqref{eq:bvexplicit}}
\end{nlist}

\nhead{Orientations, traces and the rank-two example}
\begin{nlist}
\nrow{\mathcal X,\ X,\ F}{Selected stable pairs, their coarse space and the projective fixed scheme $F=X^f$. Here stability is imposed before a lift is chosen.}{\nsec{sec:mono}}
\nrow{\chi_f,\ \chi_0}{Euler characteristics of the invariant part and of the whole of $H^\bullet(S,\End_0 E)$, respectively.}{\nsec{sec:mono}}
\nrow{e,\ e_I}{Orientation from the complex tangent and its dual, and symbol orientation $e_I=(-1)^{\chi_f}e$.}{\nsec{sec:detlines}}
\nrow{N_{\rm cov},\ N_I}{Degrees for $e$ and $e_I$, summed over all lifts with weight $1/r$ for scalar automorphisms.}{\nsec{sec:detlines}}
\nrow{\mathcal P,\ M_W,\ \tau}{Oriented vanishing cycles, positive target monodromy and normalized monodromy $(-1)^{\dim U}M_W$ on a chart in $U$.}{\eqref{eq:phase-normalization}}
\nrow{\rho}{Transport around a positive loop rotating the Higgs field. Its comparison with $\tau$ involves the inverse monodromy.}{\eqref{eq:phase-inverse}}
\nrow{M,\ h,\ W}{The cycle of eight bundle components, the involution and the potential $pxy$ at each node.}{\eqref{eq:enr-chart}}
\nrow{u_j}{Map from compactly supported to ordinary hypercohomology with coefficients in $\mathcal P$.}{\eqref{eq:enr-support}}
\nrow{V^0_{a,b}}{Iterated vanishing cycles for $\ell_{a,b}=ap+b(x+y)$. The two parameter loops act on column vectors in the same basis.}{\eqref{eq:node-jordan}}
\nrow{N,\ \mathscr S}{The square-zero endomorphism $\tau+\id_{\mathcal P}$ and its image, a sum of eight skyscraper sheaves.}{\nthm{thm:enriques}}
\nrow{\nu,\ \mathrm{IC}_X}{Normalization of the pair curve and its perverse intersection complex $\nu_*\C_{\widetilde X}[1]$.}{\nsec{sec:node-sheaf}}
\end{nlist}
\endgroup
\clearpage

\section*{Acknowledgements}
\addcontentsline{toc}{section}{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\begingroup\normalsize\raggedright

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}